\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr,microtype,tikz}
\definecolor{ink}{HTML}{122F41}
\definecolor{greenblue}{HTML}{006B63}
\definecolor{copper}{HTML}{9D4618}
\usepackage[colorlinks=true,linkcolor=greenblue,citecolor=greenblue,urlcolor=greenblue,
pdftitle={Tensor Geometry of Shared Indices: Information, Realizability, and Optimal Representation}]{hyperref}
\hypersetup{pdfauthor={Zhongpai Gao}}
\renewcommand{\headrulewidth}{.3pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}

\newcommand{\op}{\mathrm{op}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\lead}[1]{\par\smallskip\noindent{\color{greenblue}\bfseries #1}\enspace}
\newcommand{\sect}[2]{\section[#1]{\color{ink}#2}}

\hypersetup{pdfsubject={Sharp loss bounds from partial tensor marginals},
            bookmarksopen=true,bookmarksopenlevel=1}
\renewcommand{\thesection}{\Roman{section}}

\begin{document}
\fancypagestyle{seriesfirst}{\fancyhf{}
\fancyhead[L]{\footnotesize\sffamily\bfseries\color{greenblue}T2\quad / \quad SHARED INDICES}
\fancyhead[R]{\footnotesize\sffamily\bfseries\color{greenblue}2 OF 8}
\fancyfoot[R]{\small\sffamily\bfseries\color{ink}\thepage}
\renewcommand{\headrulewidth}{.35pt}}
\thispagestyle{seriesfirst}
\noindent{\LARGE\bfseries\color{ink}Tensor Geometry of Shared Indices\par}
\vspace{3pt}
\noindent{\Large\bfseries\color{ink}Information, Realizability, and Optimal Representation\par}
\vspace{4pt}
\noindent{\large\color{ink}Zhongpai Gao\hfill\small\sffamily\href{https://gaozhongpai.github.io/TensorGeometry/}{gaozhongpai.github.io/TensorGeometry/}\par}
\medskip
\noindent\textbf{Abstract.}
How much can two optimal prediction errors differ when every
order-$r$ input Gram entry agrees? For unit-energy targets on Gaussian inputs
of one Hermite degree $d$, we reduce both the gap and the ratio
to approximation on $d+1$ integers, allowing rank and dimension to grow. The bounds are sharp
for scalar targets if $d\ge\max(3,2r)$, and for unrestricted output
dimension throughout $1\le r<d$. Scalar realizability can improve
the bounds beyond the midpoint. At degree nine and error $1/4$, identical second-order data can require one measurement or $1+\lceil n/4\rceil$ in dimension $n+1$ for $n\ge18$.

\sect{Introduction}{What do low-order interactions determine?}
Can a student model imitate a teacher through an eight-dimensional bottleneck? The student
takes $k$ linear combinations of 101 independent standard normal features. It can learn any
function of those $k$ numbers. Success means explaining at least three quarters of the
teacher's output variance.
\par Consider two polynomial teachers of pure Hermite degree nine. Their variances and
second-order tensor Gram matrices agree. Yet the smallest successful $k$ is \textbf{one} for
the first and \textbf{26} for the second (Corollary~\ref{cor:twoslot}). With eight features
the smallest unexplained fractions are $0.2325$ and $0.31$. Only the first clears the $0.25$
error threshold, even though we optimize the encoder and decoder separately for each teacher.
\lead{Two targets, two separate experiments.}
All coordinates of a response $F$ use the same $k$ measured
directions. For $X\sim N(0,I_n)$ the best squared error is
\[
  \mathcal E_F(k)=\min_{\substack{P=P^\top=P^2\\ \operatorname{tr}P=k}}
              \ \inf_g \E\norm{F(X)-g(PX)}^2 .
\]
We allow any square-integrable decoder $g$ \cite[Appendix~A]{tg}.
For a second target $G$ we choose both $P$ and $g$ afresh.
What can the Gram entries tell us about
$|\mathcal E_F(k)-\mathcal E_G(k)|$?
The price $\Gamma$ in \cite[Eq.~(1)]{tg} would require a third
optimization with one sensor serving both targets.

\lead{What makes the example difficult?}
Matching a few moments can hide the probability of losing a signal.
To turn this observation into a lower bound, we must match every
entry of the prescribed Gram matrix and rule out improvements from
rotating either sensor. These are the two steps in the construction.

\clearpage
\subsection{What the data determine}
A tensor of degree $d$ has $d$ input positions, called slots. Its
order-$r$ Gram matrix records inner products between slices obtained
by fixing $r$ slots. Write $m=d-r$ for the number left out.
Section~\ref{sec:higher} makes this precise.

\lead{Why a counting problem appears.}
Fix a measured subspace. Split each slot into the measured directions
and their orthogonal complement. The squared tensor coefficients sum
to one, so they define a probability distribution. Let $J$ count
how many slots fall outside the subspace. The loss is $\Pr(J>0)$.
The Gram matrix determines the first $r$ moments of $J$. The
\hyperref[sec:countpicture]{two distributions on page~\pageref{sec:countpicture}}
show why those moments can leave the loss uncertain.

For two targets with the same data, let $e\le b$ be their optimal
losses at a common rank. Theorem~\ref{thm:diameter} gives
\[
 \boxed{\quad b-e\le\Delta_{d,r}\, b,\qquad
  \Delta_{d,r}=\frac{2}{1+M_{d,r}}\quad}
 \qquad M_{d,r}=\max_{\substack{\deg f\le r\\ |f(j)|\le1,\ j=1,\ldots,d}}f(0).
\]
Thus $b-e\le\Delta_{d,r}$ and $b/e\le1/(1-\Delta_{d,r})$ when
$e>0$. If $e=0$, both losses vanish. For comparison, the chance
that a random $r$-subset meets the missing slots is common at each
projector and lies between $r/d$ and one conditional on $J>0$.
Evaluating at the better optimizer gives the simpler $b\le de/r$.

\lead{When are the bounds sharp?}
Sharpness allows the dimension and the common rank to grow.
The table concerns scalar responses.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Range & Scalar conclusion & See \\
\midrule
$d\ge\max(3,2r)$ & Both bounds are sharp & \ref{thm:diameter}, \ref{thm:midpoint} \\
$r=d-1$ & The errors agree at every rank & \ref{thm:rigidity} \\
$r+2\le d<2r$ & Exact constants remain open & \ref{sec:fivepicture}, \ref{sec:parity} \\
\bottomrule
\end{tabular}
\end{center}
In the last row both bounds are strictly too large if $2\le m\le9$
or $d\ge15m+1$. For $(d,r)=(5,3)$ the relative bound falls from
$0.2$ to $0.1686$ by a computer-checked certificate. The \hyperref[sec:fivepicture]{interval on
page~\pageref{sec:fivepicture}} shows what is still unknown.

\lead{Which conclusions need a file?}
The two sharp regimes above have analytic proofs. The printed
$0.17683$ certificate is intermediate. The sharper $0.1686$
and the two-window proof for $r=d-2$ at $d=6,8$ use
\texttt{word\_witness.json} and \texttt{verify\_words.py}
(Theorem~\ref{thm:wordbound}, Corollary~\ref{cor:evenwindow}).
The scene and attention examples are independent of these proofs.

\lead{Relation to earlier work.}
Gaussian reduction \cite{gradreduce,bietti} leads to symmetric
approximation \cite{ishteva,sth}. First marginals can hide rank-one
errors \cite{baguette}. The HOSVD comparison in \cite{fahrbach}
uses one tensor. The discrete moment duality and sharing tools
\cite{prekopa,bogdanov,cleve,ogawa} enter our comparison of
\emph{optimized} errors under the same Gaussian law. Feng
\cite[Sections~13.4 and~14]{fengroute} changes a coupling or
restricts transmission. T3 \cite{routing} fixes the full vector
observation curve and varies the cost of routing.

\lead{Reading further.}
Section~\ref{sec:marginals} treats budgets and
Section~\ref{sec:decisions} studies decisions. T1~\cite{multitask}
optimizes with known tensors. T7 asks a related question about
partial data, using small refits in place of Gram entries.
\clearpage
\sect{Higher-order interactions}{From linear measurements to a count}
\label{sec:higher}
\lead{Which budget?}
The two questions in the introduction can be written as
\[
 \mathcal E_F(k)=\min_{\rank P=k}\E\norm{F(X)-\E[F(X)\mid PX]}^2,\qquad
 k_F(\epsilon)=\min\{k:\mathcal E_F(k)\le\epsilon\}.
\]
The first identity uses the squared-loss projection in
\cite[Appendix~A]{tg}. Denote the fixed-$P$ loss by $B(P)$. Our rank
counts real measurements. The next result identifies the tensor
on which the same projection must act in every slot.

\subsection{From Hermite degree to a common subspace}
Use the normalized Hermite polynomials
$e^{tx-t^2/2}=\sum_{j\ge0} h_j(x)t^j/\sqrt{j!}$ and their products
$h_\alpha(x)=\prod_i h_{\alpha_i}(x_i)$. The expectation of two generating
functions at the same standard normal variable is $e^{ts}$, proving
orthonormality by comparison of coefficients. Leading terms give a
basis. Write $F_j$ for the component of $F$ with $|\alpha|=j$ and
$G_j=\E[(DF_j)^*DF_j]$. Identify homogeneous Hermite degree $j$ with symmetric tensors of order $j$ in the input coordinates. For a multi-index $\alpha$ with $|\alpha|=j$, let $S_\alpha$ be the sum of the distinct basis words with those counts, divided by $\sqrt{j!/\alpha!}$. Map $S_\alpha$ to $h_\alpha(X)$. This is an isometry. Write $T_j$ for the tensor of $F_j$ with one additional output index, left untouched by all input projections. In particular a power $v^{\otimes j}$ of a unit vector represents $h_j(v^*X)$.

\begin{prop}[Common-mode projection]\label{prop:mode}
For a polynomial of degree at most $d$, put $Q=I-P$. Then
\[
 B(P)=\sum_{j=1}^d\left(\norm{T_j}_F^2-
             \langle T_j,P^{\otimes j}T_j\rangle\right),\qquad
 \mathcal E_F(k)=\min_{\rank P=k} B(P).
\]
Let $M_j$ be the first input unfolding times its transpose, so
$v^*M_jv=\norm{T_j(v,\cdot)}_F^2$. Then
$G_j=jM_j$. Put $G_-=\sum_{j=1}^d M_j$ and $G_+=\sum_{j=1}^d jM_j$.
\end{prop}
\begin{proof}
The generating function above shows that unit tensor powers have the stated images. They span by polarization, so changing orthonormal coordinates acts by the same rotation in every input slot. In coordinates adapted to $P$, conditioning removes every Hermite product with any positive degree in an unobserved variable and fixes the rest. This is exactly the tensor projection. Orthogonality between degrees proves the loss formula. In the basis $S_\alpha$, contraction by the $i$th basis vector multiplies by $\sqrt{\alpha_i/j}$ and removes one occurrence of $i$. The derivative multiplies by $\sqrt{\alpha_i}$. Taking linear combinations and squared norms proves the Gram identity. Compactness of the projector set and continuity give the minimum.
\end{proof}

The representation connects Gaussian multi-index regression \cite{bietti} to symmetric multilinear-rank approximation \cite{ishteva}. For one scalar homogeneous target the objective is precisely a symmetric Tucker approximation with the same factor space in all modes. We use orthogonal projection error decompositions as in \cite{sth}, and keep track of which contributions cannot be shared.

\subsection{A hierarchy starting with the commutator}
Write $P_i,Q_i$ for projections acting on input slot $i$. For $2\le s\le j$ set
\[
 D_{j,s}(Q)=\tfrac12\norm{(Q_1-Q_2)P_3\cdots P_s T_j}_F^2,\qquad
 \mathcal C(Q)=\sum_{j=2}^d D_{j,2}(Q).
\]
The empty product is the identity. Define $\mathcal L_d$ on symmetric matrices by the quadratic form
$\langle Z,\mathcal L_d Z\rangle_F=\tfrac12\sum_{j=2}^d\norm{(Z_1-Z_2)T_j}_F^2$.
It is positive semidefinite and annihilates the identity. For a quadratic output with Hessian $H_a$, $T_{2,a}=H_a/\sqrt2$. The slot difference is then the commutator $[Z,H_a]/\sqrt2$.

\begin{theorem}[Higher-order incompatibility]\label{thm:hierarchy}
For any common projection,
\[
 \boxed{\quad B(P)=\tr(QG_-)+\sum_{j=2}^d\sum_{s=2}^jD_{j,s}(Q).\quad}
\]
For fixed $j$ the terms are nonnegative and nonincreasing in $s$. The first $l$ slots therefore give computable lower and upper bounds. Retain terms through $s=\min(l,j)$ for the lower bound and add $(j-l)_+D_{j,l}$ for each $j>l$ for the upper bound, $l\ge2$. In particular for $d\ge2$,
\[
 \tr(QG_-)+\mathcal C(Q)\le B(P)
 \le\tr(QG_-)+(d-1)\mathcal C(Q).
\]
The correction vanishes precisely when each tensor is a sum of a tensor on the retained space and a tensor on its orthogonal complement, component by component.
\end{theorem}
\begin{proof}
Split $I-P^{\otimes j}$ into the mutually orthogonal projections
$P_1\cdots P_{s-1}Q_s$ for $1\le s\le j$, with unlisted slots free. The first term costs $\tr(QM_j)$. By symmetry the squared norm of term $s\ge2$ equals that for $Q_1P_2P_3\cdots P_s$. Interchanging slots one and two gives an orthogonal vector of equal norm. Their difference gives the displayed factor $1/2$. Each additional projection is contractive. Finally $\mathcal C(Q)=0$ forces the two mixed blocks for slots one and two to vanish. Permuting slots eliminates every word containing both kinds of index. The converse follows by inspection.
\end{proof}

\subsection{What is matched}
Take a unit tensor $T$ of pure Hermite degree $d$, so the response is centered with total variance one. For vector responses put the output index on the contracted side, with identity action on it. Define the $s$-slot Gram $R_s(T)$ by flattening the first $s$ indices against the remaining $d-s$ and multiplying the matrix by its transpose. Equivalently, for every operator $A$ on $s$ slots,
\[
 \tr(A R_s(T))=\langle T,(A\otimes I^{\otimes(d-s)})T\rangle .
\]
Matching order $r$ means equality of these \emph{matrices in fixed coordinates} at $s=r$. Taking partial traces gives equality at every smaller order. In particular $R_1=M_d$. At order two this fixes the entire operator $\mathcal L_d$ of Section~\ref{sec:higher}, by polarization of
\[
 \langle Z,\mathcal L_d Z\rangle_F
 =\tfrac12\tr\big((Z\otimes I-I\otimes Z)^2 R_2\big)
 \quad (Z=Z^*).
\]
In general $D_{d,s}(Q)$ is determined by $R_s$ for every $Q$. Thus all terms through $r$ in Theorem~\ref{thm:hierarchy} agree simultaneously for every observed subspace.

\clearpage
\subsection{Counting discarded slots}
Fix $P$, and decompose the tensor into orthogonal blocks by which input slots are in $Q=I-P$. Use the squared norms as probabilities and let $J$ count the discarded slots. Then
\[
 B(P)=\Pr(J>0),\qquad
 \E\binom Js=\binom ds\tr(Q^{\otimes s}R_s).
\]
Indeed each set of $s$ discarded positions has the same inclusion probability by symmetry. We know the first $r$ factorial moments but need the probability of at least one loss. Turning two moment-matched count laws into two actual scalar targets requires both a matrix identity and control of all tilted observations.

\subsection{A degree-nine calculation by hand}
\label{sec:countpicture}
Both distributions below have $\E J=9/5$ and $\E J^2=9$.
The first keeps every slot with probability $16/25$. The second always
loses at least one slot.

\begin{center}
\begin{tikzpicture}[x=.47cm,y=2.45cm,font=\small]
\foreach \offset/\tag in {0/p,12/u}{
 \begin{scope}[xshift=\offset * .47cm]
 \draw[ink!60] (-.5,0)--(9.5,0);
 \foreach \j in {0,...,9} \node[below,ink!85] at (\j,0) {\scriptsize\j};
 \ifnum\offset=0
 \node[anchor=west,greenblue] at (-.5,1.21) {Law $p$ \quad Loss $9/25$};
 \else
 \node[anchor=west,copper] at (-.5,1.21) {Law $u$ \quad Loss $1$};
 \fi
 \node[ink!85] at (4.5,-.24) {Discarded slots};
 \end{scope}}
\foreach \j/\h/\num in {0/.64/{16/25},5/.36/{9/25}}{
 \fill[greenblue] (\j-.35,0) rectangle (\j+.35,\h);
 \node[above,greenblue] at (\j,\h) {$\num$};}
\foreach \j/\h/\num in {13/.90/{9/10},21/.10/{1/10}}{
 \fill[copper] (\j-.35,0) rectangle (\j+.35,\h);
 \node[above,copper] at (\j,\h) {$\num$};}
\end{tikzpicture}
\end{center}
To prove that the difference
$16/25$ is the largest possible for this count problem, set
\[
 f(j)=\frac{(j-5)^2}{8}-1,\qquad
 g(j)=\frac{17-8f(j)}{25}.
\]
We have $f(0)=17/8$ and $|f(j)|\le1$ at the nine positive integers.
Thus $g(0)=0$ and $9/25\le g(j)\le1$ for $j>0$. The two expectations
of $g$ agree, and every law satisfies
\[
 \tfrac9{25}\Pr(J>0)\le\E g(J)\le\Pr(J>0).
\]
Consequently the smaller loss is at least $9/25$ times the larger,
and their difference is at most $16/25$. Both inequalities are attained
by the displayed laws.

\lead{What this leaves to prove.}
The count argument holds separately at every projector. To approach
the same difference for optimal predictions, we need two scalar targets
with matching matrices in fixed coordinates and a common rank at which
the harder target loses nearly all its variance. A probability law
by itself does not rule out a better rotated observation.

\clearpage
\sect{Sharp uncertainty at every order}{How much error can the missing orders hide?}
\label{sec:diameter}
The count identity in Section~\ref{sec:higher} gives a bound for every
fixed subspace. The main issue is whether the same bound can be approached
when each of the two targets gets to choose its own subspace.

\subsection{A number computed on the positive integers}
For $1\le r<d$ define
\[
 M_{d,r}=\max_{\deg f\le r}\{ f(0): |f(i)|\le1,\ 1\le i\le d\},
 \quad \Delta_{d,r}=\frac{2}{M_{d,r}+1},
 \quad H_{d,r}=\frac1{1-\Delta_{d,r}}.
\]
The feasible set is compact since values at $r+1$ positive nodes
determine all coefficients by interpolation. The line joining $(1,1)$ to $(d,-1)$ gives $M_{d,r}>1$.

\begin{theorem}[Sharp ambiguity after optimizing the observation]\label{thm:diameter}
For unit real symmetric tensors of degree $d$ with the same $R_r$, let
$E,E'$ be their optimal Gaussian squared losses at a common rank, as in
Proposition~\ref{prop:mode}. Then
\[
 |E-E'|\le\Delta_{d,r},\qquad
 \max(E,E')\le H_{d,r}\min(E,E').
\]
For scalar outputs and $d\ge\max(3,2r)$, both constants are sharp as suprema
over finite dimensions, common ranks and matched pairs. The same sequence
approaches both, and differs already at order $r+1$. With arbitrary finite
output dimension and the output index contracted in $R_r$, both constants
are sharp for every $1\le r<d$, even at rank one.
For scalars with $d=r+1$, the exact constants are instead $0$ and $1$.
\end{theorem}

\begin{center}
\begin{tabular}{@{}rrrrl@{}}
\toprule
$d$ & $r$ & Additive gap $\Delta_{d,r}$ & Ratio $H_{d,r}$ & Positive interpolation nodes\\
\midrule
5 & 2 & $4/9$ & $9/5$ & $1,3,5$\\
9 & 2 & $16/25$ & $25/9$ & $1,5,9$\\
9 & 3 & $32/81$ & $81/49$ & $1,3,7,9$\\
9 & 4 & $7/32$ & $32/25$ & $1,2,5,8,9$\\
\bottomrule
\end{tabular}
\end{center}

\lead{A finite example.}
Apply Steps 3 and 4 below to the two laws in
Section~\ref{sec:countpicture} with $n=100,q=11$. The resulting tasks
have scalar output in $9{,}999$
dimensions. At rank $99$ their respective losses lie in $[0.3564,0.36]$
and $[0.99,1]$. The gap is at least $0.63$ against a ceiling of $0.64$.
The rank here differs from the budget comparison in Section~\ref{sec:marginals}.

\lead{Why the discrete grid matters.}
The Chebyshev test of Proposition~\ref{prop:chebmatch} also bounds the
polynomial between consecutive integers. Removing those constraints can
improve the estimate. For $d=9,r=4$ the continuous test gives $64/289$
whereas the grid gives $7/32$. The distinction matters even with exact data.

\subsection{Lifting extremal laws without increasing degree}
\begin{proof}[Proof of Theorem~\ref{thm:diameter}]
\phantomsection\label{step:countlaw}\textbf{Step 1. The independent count problem.}
Write $M=M_{d,r}$, $\Delta=\Delta_{d,r}$. At any fixed $P$ the discarded
count $J$ has the same moments through $r$ in both tasks. For an extremal $f$,
\[
 (M-1)\Pr(J>0)\le M-\E f(J)\le (M+1)\Pr(J>0).
\]
The middle quantity is common. Minimizing over $P$ yields the ratio,
including simultaneous vanishing. The larger loss is at most one, so the
ratio gives the claimed additive bound.

The upper estimates extend to centered Hermite expansions of degrees
at most $d$ with matching energy and matching marginals through
$\min(r,j)$ separately in each degree $j$. Use this same polynomial
on every count, multiply by that degree's energy and sum before
minimizing. Orthogonality adds the losses. The ratio is unchanged
as a bound and the additive bound scales by the common variance.

The dual linear program minimizes $\sum_{j=1}^d|c_j|$ subject to
$g(0)=\sum_{j=1}^d c_jg(j)$ for every polynomial of degree at most $r$.
Indeed the positive and negative parts are the dual multipliers on the
two inequalities at each grid point. A basic optimum has at most $r+1$
nonzero entries and needs at least that many, by testing the polynomial
vanishing precisely at its support. Hence
\[
 M=\min_{\substack{S\subseteq\{1,\ldots,d\}\\|S|=r+1}}
   \sum_{j\in S}\left|\prod_{i\in S\setminus\{j\}}\frac{i}{i-j}\right|.
\]
For a minimizing set use its interpolation weights $c_j$. The positive and
negative parts of $\delta_0-\sum_j c_j\delta_j$ have equal mass $(1+M)/2$.
Normalize to laws $p,u$. Then $p_0=\Delta$, $u_0=0$. They match through $r$
and differ at $r+1$ by the polynomial vanishing on $S$.

This is discrete moment duality \cite{prekopa,bogdanov,williamson}.
In particular $\Delta$ is twice the least uniform error for approximating
$\mathbf1_{\{j>0\}}$ on $0,\ldots,d$ by degree at most $r$. The polynomial
$(M-f)/(M+1)$ proves the upper bound and the two laws prove the reverse.
The remaining issue is realization under a freely rotated observation.

\lead{Step 2. An unrestricted output index.}
For any law $p$ take a separate output for each pair $(j,i)$ with
$0\le j\le d$, $1\le i\le n$. Put the normalized symmetric word with
$d-j$ copies of $e_0$ and $j$ of $e_i$ there, scaled by $\sqrt{p_j/n}$.
Contracting outputs removes cross terms. Retaining $s$ slots of such a word gives a diagonal mixture of
normalized words, with probability
$\binom ja\binom{d-j}{s-a}/\binom ds$ for $a$ tail occurrences:
the complement distinguishes different $a$. Each probability is a
polynomial of degree at most $s$ in $j$. Averaging over $i,j$ thus
matches the full matrices through $r$. Observing $e_0$ retains $p_0$. Enlarging any line by $e_0$ leaves
at most one tail direction, so projecting even one tail slot retains at
most $1/n$ on average in each positive sector. Thus the optimal loss lies
in $[(1-p_0)(1-1/n),1-p_0]$. Apply this to both laws and let $n$ grow.

\lead{Step 3. Store the label in the same slots for a scalar response.}
Take $d\ge 2r+1$ and an integer $n\ge1$. Choose a prime $q>d$ with
$q^{d-2r}\ge 1+n(2^d-1)$. Give the empty set one label, and give each
nonempty subset $S\subseteq[d]$ and $i\in[n]$ a separate label. Assign
each label a distinct vector of $d-2r$ field symbols. Use these symbols
as the coefficients of degrees $r,\ldots,d-r-1$ of $f$ over $\mathbb F_q$.
Let the lower $r$ coefficients vary freely. This is the polynomial
sharing principle of \cite{cleve,ogawa}. All tensor coefficients are real.

Use orthonormal coordinates $e_{h,a,b}$, with group $h\in[d]$, symbol
$a\in\mathbb F_q$ and color $0\le b\le n$. Color zero spans the core
of dimension $K=dq$. The tail has dimension $nK$. At distinct field
points $x_h$ form a normalized symmetric word on
\[
       e_{h,f(x_h),b_h},\qquad h=1,\ldots,d,\qquad
       b_h=\begin{cases}i&h\in S,\\0&h\notin S.\end{cases}
\]
For the empty set use only zero colors. To specify the squared coefficients
draw $j$ with law $p$, a uniform $j$-subset $S$, an independent uniform $i$
if $j>0$, and uniform lower coefficients. Sum the words with positive
square roots of these probabilities. Any two different polynomials differ
at $r+1$ or more groups. Thus all words are distinct and the tensor is unit.

\lead{What a small marginal sees.}
Removing $s\le r$ slots leaves at least $d-r$ groups, enough to identify
the entire polynomial. Cross terms vanish. For one word the retained
groups form a uniform $s$-subset, with a diagonal mixture in the normalized
symmetric word basis. Their symbols are independent uniform field elements
by the Vandermonde rank of the lower coefficients. For a fixed color pattern
with $b$ positive positions, conditional on $j$ its probability is
\[
 \frac{(j)_{\underline b}(d-j)_{\underline{s-b}}}{(d)_{\underline s}}
 \begin{cases}
 1 & b=0,\\
 1/n & b>0\text{ and all positive colors coincide},\\
 0 & \text{otherwise}.
 \end{cases}
\]
This polynomial in $j$ proves equality of the entire matrices through $r$.
Counting tail slots gives exactly the original law. Its next moment
distinguishes $R_{r+1}$ even if cross terms now survive.

\lead{Step 4. Control every rotation.}
Enlarge any rank-$k$ observation by the core. Its new range is the core
plus a tail space of rank at most $k$. Distinct total tail counts stay
orthogonal under this enlarged projection. Within the normalized sector
of count $j>0$, the one-slot tail block is $(j/d)I_{nK}/(nK)$ by the
preceding calculation. The original sector has exactly $j$ tail slots.
On this sector the projector retaining all slots is bounded above by
$1/j$ times the sum of the $d$ single-slot projectors onto the observed
tail space. Indeed the commuting count on the right equals one after
division on retained words and is nonnegative elsewhere. Consequently
\[
 \mathcal E_p(k)\ge(1-p_0)(1-k/(nK))_+,\qquad
 (1-p_0)(1-1/n)\le\mathcal E_p(K)\le 1-p_0 .
\]
Here the last upper bound uses the core alone. With $p,u$ from Step 1
the two limits at the common rank $K$ are $1-\Delta$ and $1$.
All auxiliary coordinates are charged. The scalar midpoint $d=2r\ge4$
and the case $d=r+1$ follow independently in
Theorems~\ref{thm:midpoint} and~\ref{thm:rigidity} below. \end{proof}

\begin{cor}[A strict hierarchy and an estimation limit]\label{cor:orderprice}
For $1\le r<d$, $\Delta_{d,r}$ decreases strictly with $r$ if we put
$\Delta_{d,d}=0$. For vector outputs of unrestricted size or scalars with $d\ge\max(3,2r)$,
the worst absolute error of the best estimator from $R_r$, dimensions
and rank is $\Delta_{d,r}/2$.
\end{cor}
\begin{proof}
For $r+1<d$, multiply an extremal polynomial by
$(d+1-2x)/(d-1)$. The grid constraints persist and its value at zero
strictly increases. At full order the loss is known. Matched pairs force
at least half their separation. Conversely take the midpoint of the range
of optimal losses consistent with the data. The theorem bounds its radius.
\end{proof}

\lead{Finite size and cost.}
No finite unit scalar example at positive rank has loss one, since pure
powers span the symmetric tensors. Thus the additive supremum cannot be
attained at finite size. For $d\ge2r+1$ and shortfall at most $\eta$ take
$n\ge1/\eta$. If $d\ge3r$, a prime just above
$\max(d,2^3(n+1)^{1/(d-2r)})$ suffices, within a factor two by Bertrand's
postulate. This controls dimension, while the number of words can still be
exponential. The scalar sharpness question for $r+2\le d<2r$ and the
one-direction question in Section~\ref{sec:marginals} remain separate.

\clearpage
\subsection{Computing intervals for the actual data}
\label{sec:actualinterval}
A worst-case diameter need not describe a particular task. For instance
a one-slot Gram supported on a known $k$-plane already gives loss zero.
Here are two ways to use the data in hand.

\begin{prop}[Count relaxation and exact completion]\label{prop:completion}
Given a feasible $R_r$ in fixed dimension, for each rank-$k$ projector $P$
let $l(P),u(P)$ minimize and maximize $1-p_0$ on the probability simplex
on $0,\ldots,d$ subject to
\[
   \sum_j\binom js p_j=\binom ds\tr((I-P)^{\otimes s}R_s),
                 \qquad 1\le s\le r .
\]
Every compatible optimum belongs to
$[\min_P l(P),\min_P u(P)]$. The width is at most $\Delta_{d,r}$.
At $r=d$ this interval is exact. For algebraic data the interval and
the sharp endpoints over compatible tensors can both be computed to
any prescribed accuracy.
\end{prop}
\begin{proof}
The actual count law is feasible at every $P$. Step 1 applies to any two
feasible laws at that $P$, so $u(P)\le l(P)+\Delta_{d,r}$. Both LP
values are continuous on the feasible moment polytope, since the image
of the simplex under moments and loss is a polytope with piecewise affine
lower and upper boundaries. Minimize on the compact projector set.
At full order the triangular system fixes the law.

For the sharp interval let $\mathcal T$ consist of symmetric unit tensors
of the specified input and output sizes satisfying the given matrix
equations. Write $b(T,P)=1-\langle T,P^{\otimes d}T\rangle$ with identity
on outputs. At a threshold $z$ the two tests are
\[
 \begin{array}{ll}
 L_{\rm exact}\le z &\Longleftrightarrow
     \exists T\in\mathcal T\ \exists P:\ b(T,P)\le z,\\
 U_{\rm exact}\ge z &\Longleftrightarrow
     \exists T\in\mathcal T\ \forall P:\ b(T,P)\ge z .
 \end{array}
\]
Here $P=P^\top=P^2$ and $\tr P=k$. Compactness and continuity give
attainment. These are real polynomial tests, as are the count versions
with $T$ replaced by a law feasible for $P$ (for the upper test use
$\forall P\,\exists p$). Real quantifier elimination \cite{basu} and
bisection suffice. The sharp test enforces one tensor across all choices
of $P$. Computational cost can be prohibitive.
\end{proof}

\subsection{What remains unknown with five slots}
\label{sec:fivepicture}
Suppose the order-three Gram matrix is known. For scalar targets let
$A_{5,3}$ be the largest possible gap, understood as a supremum.
The count problem permits a gap of $1/5$. A tensor has to give
consistent answers for all ten choices of the missing pair. This consistency
condition excludes every gap above $0.1686$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[ink!25,line width=3pt] (0,0)--(11.4,0);
\draw[greenblue,line width=4pt] (1.364,0)--(2.451,0);
\fill[greenblue] (1.364,0) circle (2.4pt);
\fill[greenblue] (2.451,0) circle (2.4pt);
\draw[greenblue] (1.364,0)--(1.364,-.42);
\draw[greenblue] (2.451,0)--(2.451,.42);
\node[above,greenblue] at (2.451,.42) {Upper bound $0.1686$};
\node[below,ink,anchor=north west] at (-.16,-.42) {Construction $\approx 0.164786$};
\draw[copper,line width=1pt] (11.4,-.14)--(11.4,.14);
\node[above left,copper] at (11.54,.42) {Count bound $0.2$};
\node[below left,ink!75] at (11.54,-.42) {Excluded by all ten pairs};
\end{tikzpicture}
\end{center}
The green segment contains $A_{5,3}$. The left endpoint comes from
two levels per slot (Theorem~\ref{thm:binaryopt}). The right endpoint
allows any finite number of levels (Theorem~\ref{thm:wordbound}).
For positive losses the supremum of $b/e$ lies between
$1.19771485183$ and $5000/4157$. Its lower bound uses a different
choice of amplitudes.

\clearpage
\sect{Observation budgets}{How many directions does a fixed tolerance require?}
\label{sec:marginals}
The extremal pair in Section~\ref{sec:diameter} uses a growing core.
Here we ask whether a single direction can suffice for the easier
task. We compute the entire loss curve under an explicit spread
condition. A tilt estimate is essential because the decoder can use
any rotated coordinates. The separated counts use ideas from
permutation-invariant codes \cite{gnu,qudit}.

\subsection{From a count law to a scalar target}
\label{sec:liftcounts}
Write $e_0$ for a distinguished input direction and $e_1,\ldots,e_n$ for the remaining directions. Let $p=(p_0,\ldots,p_d)$ be a probability law and let $w_i>0$ sum to one. Define
\[
 F_p(X)=\sqrt{p_0}\,h_d(X_0)
 +\sum_{j=1}^d\sqrt{p_j}\,h_{d-j}(X_0)
                   \sum_{i=1}^n\sqrt{w_i}\,h_j(X_i).
\]
All summands with nonzero coefficients are orthogonal. The tail count $j$ records how many slots use a direction other than $e_0$. Write $T_p$ for the corresponding unit tensor and $\mu_p=\sum_j jp_j$.

\begin{lemma}[Matching entire matrices]\label{lem:countlift}
Suppose the union of the supports of $p,q$, augmented by zero, has successive gaps greater than $r$. With the same weights $w_i$, the matrices $R_r(T_p)$ and $R_r(T_q)$ agree if and only if the count moments through order $r$ agree. If the next moments differ, the matrices $R_{r+1}$ differ.
\end{lemma}
\begin{proof}
For a normalized word sum with $j$ occurrences of $e_i$ and $d-j$ of $e_0$, split off $s\le r$ slots. The component with $a$ occurrences of $e_i$ in those slots is a product of normalized word sums on either side, with squared coefficient
\[
 H_{s,a}(j)=\frac{\binom ja\binom{d-j}{s-a}}{\binom ds}.
\]
This follows by counting subsets. Different $a$ have orthogonal complements. Two different counts cannot leave the same complement after removing $s$ slots by the gap condition. At the same positive count different tail labels remain distinguishable in the complement because $j>s$.

Consequently $R_s$ is diagonal in these normalized symmetric word sums, and zero on their orthogonal complement. Its all-$e_0$ entry is $\sum_j p_j H_{s,0}(j)$. The entry with $a>0$ and label $i$ is $w_i\sum_j p_j H_{s,a}(j)$. These are polynomials in the count averaged against $p$, of degree at most $s$, giving sufficiency. For necessity take $P=e_0e_0^*$ in the counting identity. Then $J$ has law $p$, so the matrix recovers each factorial moment through its order. This argument also distinguishes the next order without any gap assumption there.
\end{proof}

\lead{Why the gap matters.}
Matching scalar counts alone generally leaves off-diagonal entries uncontrolled. For example, with one tail coordinate the two unit tensors $(e_0^{\otimes d}\pm S_{(d-1,1)})/\sqrt2$ have identical count laws. The off-diagonal entry of $R_1$ is $\pm1/(2\sqrt d)$. The support restriction in Lemma~\ref{lem:countlift} prevents such interference.

\subsection{Why a tilted observation cannot improve the fit}
Order the weights as $w_1\ge\cdots\ge w_n$. Let $W_b=\sum_{i=1}^b w_i$, including $W_0=0$.

\begin{theorem}[Exact optimum under a spread condition]\label{thm:tilt}
Suppose the support of $p$ augmented by zero has gaps at least two. Put $v=\mu_p w_1$. If
\[
                         v+2\sqrt v\le p_0 ,
\]
then at every rank $1\le k\le n+1$,
\[
 \boxed{\qquad\mathcal E_{F_p}(k)=(1-p_0)(1-W_{k-1}).\qquad}
\]
An optimal space retains $e_0$ and the $k-1$ heaviest tail coordinates. Under strict inequality every optimal space contains $e_0$.
\end{theorem}
\begin{proof}
For a space containing $e_0$, write $L$ for its tail projector. Different counts stay orthogonal. In each positive count $j\ge2$, project just one of the $j$ tail slots in $\sum_i\sqrt{w_i}e_i^{\otimes j}$. Its retained squared norm is $\sum_i w_i L_{ii}\le W_{k-1}$ since the other $j-1$ slots distinguish the labels. Projecting all tail slots cannot increase this number. The same calculation holds after symmetrizing with the $e_0$ slots because distinct placements remain orthogonal. The stated coordinate space attains equality.

Now take any $k$-space omitting $e_0$. It has the form
$U\oplus\mathrm{span}\{u\}$ with $U$ a $(k-1)$-dimensional tail space,
$u=\sqrt t\,e_0+\sqrt{1-t}\,w$, $0\le t<1$, and $w$ a unit tail vector perpendicular to $U$. Compare it to $U\oplus\mathrm{span}\{e_0\}$. First project to their joint span. Decompose the resulting tensor into orthogonal blocks $A_b$ and $H_{b,l}$ with $b$ slots in $U$, respectively zero and $l\ge1$ slots along $w$, and the rest along $e_0$. Identify each block isometrically with its symmetric $b$-tensor on $U$ by using normalized sums over placements. The total energy of all $H$ blocks is at most $d\,w^*R_1(T_p)w\le v$, by counting occurrences of $w$ and using Lemma~\ref{lem:countlift} at order one.

Under the tilt the output in block $b$ is
\[
 t^{(d-b)/2} A_b + \sum_{l=1}^{d-b}
 \sqrt{\binom{d-b}{l} t^{d-b-l}(1-t)^l}\,H_{b,l}.
\]
Indeed the $l$ copies of $w$ can occupy any $l$ of the $d-b$ positions outside $U$, and the normalized placements give the square root. Powers with exponent zero equal one. Put $z=1-t^d$. The first part loses at least $p_0z$ in squared norm, already in block $b=0$.

For fixed $b$ the squared coefficients on $l\ge1$ sum to at most $z$. Thus the second part adds at most $zv$ in squared norm over all blocks by Cauchy--Schwarz. A cross term with $A_b$ requires both counts $b$ and $b+l$ in the support, so $l\ge2$. The sum of squared coefficients for these $l$ is at most
\[
 \Pr\{\mathrm{Bin}(d,1-t)\ge2\}
 =1-t^d-d(1-t)t^{d-1}\le (1-t^d)^2 .
\]
The first comparison uses $d-b\le d$. The last follows from $t(1-t^d)\le d(1-t)$. Another Cauchy--Schwarz bound gives a total cross term of absolute value at most $2z\sqrt v$, since $\sum_b\norm{A_b}^2\le1$. The change in retained variance is therefore at most $z(v+2\sqrt v-p_0)$. This proves both claims.
\end{proof}

\subsection{A pair invisible to all two-slot tests}
\label{sec:nine}
\begin{cor}[Order two cannot predict the budget]\label{cor:twoslot}
Take $d=9$, uniform $w_i=1/n$ and $n\ge 18$. Use the following count laws, with all unlisted entries zero.
\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
 & $0$ & $3$ & $6$ & $9$ & $\E J$ & $\E J^2$\\
\midrule
$p$ & $3/4$ & $0$ & $1/4$ & $0$ & $3/2$ & $9$\\
$q$ & $2/3$ & $1/4$ & $0$ & $1/12$ & $3/2$ & $9$\\
\bottomrule
\end{tabular}
\end{center}
The two responses have identical $R_2$, hence identical one-slot Grams and identical operators $\mathcal L_9$. Their globally optimal losses at every positive rank and their minimum ranks at tolerance $1/4$ are
\[
 \begin{array}{ll}
 \mathcal E_{F_p}(k)=\tfrac14(1-(k-1)/n),&k_{F_p}(1/4)=1,\\[2pt]
 \mathcal E_{F_q}(k)=\tfrac13(1-(k-1)/n),&k_{F_q}(1/4)=1+\lceil n/4\rceil .
 \end{array}
\]
\end{cor}
\begin{proof}
The gaps are three and the table gives the matching moments. The third moments are $54$ and $135/2$, so $R_3$ separates them. At $n=18$, $v=1/12$ and $v+2\sqrt v<2/3$. Apply Theorem~\ref{thm:tilt}. The zero-rank loss is one.
\end{proof}
For $P=e_0e_0^*$ even the first differing correction is explicit. The probability that the first two slots survive and the third fails is $\E[J(9-J)(8-J)]/(9\cdot8\cdot7)$. Thus $D_{9,3}$ differs by $3/112$. At $n=100$, the first task meets the tolerance at rank one. The second has loss $76/300>1/4$ at rank 25 and $75/300=1/4$ at rank 26. Every fixed tolerance in $[1/4,1/3)$ still separates constant and linear budgets.

\subsection{A strict hierarchy at every fixed order}
\label{sec:strict}
\begin{theorem}[Scalar separation at arbitrary order]\label{thm:margsep}
Fix $r\ge1$. At degree $d=(r+1)^2$ there are two scalar targets in dimension $n+1$ with identical $R_s$ for every $s\le r$ and different $R_{r+1}$. For every $n\ge25d$ their budgets at squared tolerance $1/4$ are
\[
                   1 \qquad\text{and}\qquad 1+\lceil n/2^r\rceil.
\]
Within the count family on these known nodes, $R_{r+1}$ determines the entire optimal error curve under the spread condition of Theorem~\ref{thm:tilt}.
\end{theorem}
\begin{proof}
Put $g=r+1$. On the nodes $j=gi$, $0\le i\le g$, give the even indices mass $\binom gi/2^{g-1}$ in one law and the odd indices the same formula in the other. Each is normalized. Their signed difference integrates every polynomial of degree below $g$ to zero and has nonzero moment at degree $g$, by the $g$th finite difference. The respective zero masses are $2^{-r}$ and zero. Mix each law with the point mass at zero, retaining a fraction
\[
                       \lambda=\frac{1}{4(1-2^{-r})}
\]
of the original law. This preserves the moment agreements and disagreement. Now $p_0=3/4$ and $q_0=1-\lambda\ge1/2$. Use uniform weights. We have $v\le d/n\le1/25$, hence $v+2\sqrt v\le 11/25$. Lemma~\ref{lem:countlift} gives the matrix claims. Theorem~\ref{thm:tilt} gives the two ranks because $1-1/(4\lambda)=2^{-r}$.

With the distinguished axis and the $r+2$ possible count nodes known, moments zero through $r+1$ recover the count law by invertibility of the Vandermonde matrix. For positive mean the tail block of $R_1$ gives the weights after rescaling by $d/\mu_p$. At zero mean the task uses only the distinguished direction. Theorem~\ref{thm:tilt} now recovers the curve.
\end{proof}

\lead{What changes at the next order?}
For the distinguished line, the $s$th term of the first-discard decomposition is
\[
 \frac{\E[J(d-J)_{\underline{s-1}}]}{(d)_{\underline s}},
 \qquad (x)_{\underline b}=x(x-1)\cdots(x-b+1),\quad (x)_{\underline0}=1 .
\]
Indeed we sample the first $s$ positions without replacement. The numerator is the mean of a degree-$s$ polynomial with nonzero leading coefficient. The two tasks first differ exactly at term $r+1$. Recovery here uses the known support family. Other targets can agree through that next order as well.

\subsection{Keeping a fixed fraction of the ambient dimension}
The fraction $2^{-r}$ above becomes small. We can keep a uniform gap by changing the count nodes. The following weights adapt the square support in dual polynomials for the Boolean OR function \cite{spalek,bun}.

\begin{prop}[Uniform separation]\label{prop:uniformsep}
For every $r\ge1$, degree $d=17(r+1)r^2$ suffices for scalar targets matching through order $r$ with minimum ranks $1$ and $1+\lceil n/2\rceil$ at tolerance $1/4$, for $n\ge25d$.
\end{prop}
\begin{proof}
Start with the $r+2$ nodes
$S=\{0,1\}\cup\{17i^2:1\le i\le r\}$. Give each a signed coefficient
\[
 c_x=\frac{(-1)^{r+1}}{\prod_{y\in S,\ y\ne x}(x-y)}.
\]
Then $c_0>0$, the signs alternate, and $\sum_x c_x f(x)=0$ for $\deg f\le r$ by taking the leading coefficient in Lagrange interpolation. The sum is nonzero for $f(x)=x^{r+1}$. Divide the positive and negative parts by their common total to obtain two probability laws. The second has no mass at zero. For the first use
\[
 \frac{|c_{17i^2}|}{c_0}
 =\frac{2}{17i^2-1}\frac{(r!)^2}{(r-i)!(r+i)!}
 \le\frac{1}{8i^2}.
\]
Indeed $\prod_{j\ne i,\ 1\le j\le r}|i^2-j^2|=(r-i)!(r+i)!/(2i^2)$ by splitting the differences and sums. The factorial quotient is at most one. Since $\sum_{i\ge1}i^{-2}\le2$ and $c_1<0$, the positive law assigns at least $4/5$ to zero.

Multiply all nodes by $r+1$ to ensure the required gaps, then mix each law equally with a point mass at zero. The two new zero masses are at least $9/10$ and exactly $1/2$, respectively. Take uniform weights. The same spread estimate as in Theorem~\ref{thm:margsep} applies. The two optimal curves start at losses at most $1/10$ and exactly $1/2$ at rank one and decrease linearly to zero. This proves the claim.
\end{proof}

\lead{Robustness.}
Distinct tail weights between $0.9/n$ and $1.1/n$ summing to one preserve matching. For $n\ge25d$, $v\le1.1/25$ still gives $v+2\sqrt v<1/2$. The harder target must now retain at least $n/2.2$ tail directions. The one-slot spectrum is simple since its distinguished eigenvalue is at least $1/2$ and its tail eigenvalues are distinct and smaller. The separation persists for every squared tolerance strictly between $1/10$ and $1/2$.

\subsection{Degree versus observation dimension}
At fixed tolerance the exact ranks in Theorem~\ref{thm:margsep} differ
even when the margin in loss is small. For a fixed positive loss gap
there is a second constraint. Testing a Chebyshev polynomial on the
count grid forces $d=\Omega(r^2)$ (Proposition~\ref{prop:chebmatch}).
Theorem~\ref{thm:quadgap} attains this order with
$d=34r^2+2r+1$ and a core of $K=O(r^2)$ directions. At rank $K$ its
easier loss is at most $1/5$ and its harder loss at least $1-K/n$.
Appendix~\ref{sec:quadapp} gives the full construction.
Whether the same degree suffices for a fixed margin at rank one
remains open. Appendix~\ref{sec:oneslot} gives the exact one-slot
comparisons, including the sharp factor $d$ at rank two.

\clearpage
\sect{Computation and limits}{From missing information to computation}
\label{sec:decisions}
There are two sources of width in a reported error interval. Even a
perfect optimizer can leave uncertainty when the data describe several
possible problems. A numerical search can then add error at each end.
Proposition~\ref{prop:completion} separated them for tensor Grams.
We now make the distinction for a general finite decision problem.

\subsection{One law for all protocols}
\label{sec:protocolwidth}
For a finite shared-index problem let $x$ range over a finite product of
state alphabets. A legal deterministic protocol $a\in A$ specifies all
observations, decisions and predictions. A fixed internal random seed
distribution can also be integrated into its loss table. Let
\[
 V(p)=E^*_\rho(\mathbf b;p)=\min_{a\in A}\max_{v\in D} p^\top l_{av}.
\]
Here $A,D$ are nonempty finite sets. A weighted average is a single column
per protocol. A maximum of several weighted averages allows several
columns. The budget, tables and feasible protocols must be common to
all candidate laws. Work on classifiers with partial statistics
\cite{eban,mazuelas} motivates the distinction between choosing one robust
rule and allowing a new optimum for each law. Let $\mathcal H_r$ span functions of at most $r$
state coordinates, including constants. Write $p\sim_r q$ if expectations
agree on $\mathcal H_r$. This means equality of the joint marginal tables
through order $r$. These are classical observations on a law, distinct
from tensor Grams. Both give linear information before optimization.

\begin{theorem}[Exact endpoints and worst ambiguity]\label{thm:lawrange}
For a nonempty polytope $C$ of compatible probability vectors, the
sharp lower and upper endpoints of $V$ are
\[
 L=\min_{a\in A}\min_{p\in C,t}\{t:p^\top l_{av}\le t\ \forall v\},
 \quad
 U=\max_{\sigma:A\to D}\max_{q\in C,s}
    \{s:q^\top l_{b,\sigma(b)}\ge s\ \forall b\}.
\]
For the largest width over all order-$r$ tables define
$D_r=\max_{p\sim_r q}(V(q)-V(p))$. Then
\[
 \boxed{\displaystyle
 D_r=\max_{a,\sigma}\min_{\alpha\in\mathcal P(D),\,\beta\in\mathcal P(A),
                         \,h\in\mathcal H_r}
 \left[\max_x\{h(x)-l_{a,\alpha}(x)\}
       +\max_y\{l_{\beta,\sigma}(y)-h(y)\}\right] .}
\]
Here $\mathcal P$ denotes a probability simplex,
$l_{a,\alpha}=\sum_v\alpha_v l_{av}$ and
$l_{\beta,\sigma}=\sum_b\beta_b l_{b,\sigma(b)}$.
These are finite lists of linear programs, possibly exponential in $|A|$. They are exact with rational
data and allow arbitrary dependence among the state coordinates.
\end{theorem}
\begin{proof}
For the lower endpoint choose one protocol and bound every one of its
risks above. For the upper endpoint each protocol must have at least one
risk exceeding or equaling the threshold. Choosing one such index per
protocol gives precisely $\sigma$. A single law must pass all tests.
The attainable values fill the interval by continuity and convexity of $C$.

For the width, fix $a,\sigma$ and maximize $s-t$ subject to both sets
of inequalities with $p\sim_r q$ and no other information. Maximizing
also over $a,\sigma$ gives $D_r$. Dual multipliers on the two blocks
of inequalities sum separately to one because $s,t$ are free. The
moment equalities supply the term $p^\top h-q^\top h$. Maximizing
the remaining linear expressions over the two simplices gives exactly
the two displayed maxima. Finite linear programming duality gives equality.
The multipliers certify a value even when randomizing protocols is
forbidden.
\end{proof}

\lead{A diagnostic for sharing.}
With a single decision and a single loss $l$, the width equals
$2\inf_{h\in\mathcal H_r}\norm{l-h}_\infty$ by shifting the constant.
For several decisions optimizing each loss approximation separately can
overestimate the width. On $m$ bits, let the two actions guess the parity
with zero-one loss. Below order $m$ the fair law and the uniform even
law agree on every test. Each action alone has width one, whereas
$V(p)=\min(p_{\rm even},1-p_{\rm even})$ has width exactly $1/2$.
At order $m$ the width vanishes. Thus there is no uniform rate to zero
based on order alone across all product lengths. For nested information
$D_r$ cannot increase. A necessary and sufficient test for width at most
$\eta$ is that every pair $a,\sigma$ admits the displayed dual certificate
of cost at most $\eta$.

\begin{cor}[Certified approximation of continuous protocols]\label{cor:lawnet}
Suppose a finite legal subset $A_\delta$ approximates every protocol by
one representative with $\max_{x,v}|l_{av}(x)-l_{a'v}(x)|\le\delta$.
If $L_\delta,U_\delta$ are its endpoints, the original endpoints lie in
$[L_\delta-\delta,L_\delta]$ and $[U_\delta-\delta,U_\delta]$ respectively.
The corresponding worst widths differ by at most $\delta$.
\end{cor}
\begin{proof}
For each law, $0\le V_\delta(p)-V(p)\le\delta$ by simultaneous approximation
and feasibility, using infima if necessary. Take extrema, or subtract the
two one-sided errors for a matched pair.
\end{proof}

Effective covers of the attainable loss tables can supply such tables
when the error is controlled per state and task. One can also bound table
rounding by its uniform error. A remaining width at fixed order measures
missing information even with perfect optimization. Applying this result
to an actual renderer or training process requires certified losses and
coverage of its feasible decisions. Neither a trace on a few runs nor an
uncertified sample of protocols supplies that guarantee.

\subsection{What determines the cost of a certificate?}
The selector $\sigma$ in Theorem~\ref{thm:lawrange} can already have
exponential description length. For a tree of shared decisions with
affine expected costs, Appendix~\ref{sec:sparse} preserves two different
parts of those costs. At the lower endpoint only changes in the
\emph{difference between actions} need discretization. At the upper
endpoint the analogous difference is \emph{between tasks}. The unknown
law stays common to all branches in the linear programs. At one task
the upper calculation needs no law grid. This distinction yields
Theorem~\ref{thm:sparseprogram} and the error budget in
Corollary~\ref{cor:sparsecost}.

Two structural questions remain. Can a common set of cases approximate
every legal choice? Can different choices be merged without changing
the optimum appreciably? Appendix~\ref{sec:intrinsic} addresses the
first by polynomial approximation and the second by tracking runs of
processed layers across views or rounded attention sums across a prefix.
Neither guarantee follows from the other. Theorem~\ref{thm:modelhard}
encodes maximum cut even at one known law, with binary colors in a
fixed scene or binary values in a dense attention readout.

\lead{Three open questions.}
For $r+2\le d<2r$, how far apart can two scalar optima be?
In the first case, $(5,3)$, can larger local spaces improve on
two levels per slot? A separate question asks what degree suffices
for a fixed loss gap when one measurement has to serve the easier
target. Finally, which model families permit efficient search once
the target is fully specified?

\lead{Guide to the proofs.}
For the scalar question, start with the reduction to local tests
on page~\pageref{thm:localtest}. Then compare the explicit pair on
page~\pageref{thm:binaryopt} with the upper bound on
page~\pageref{thm:wordbound}. Appendix~\ref{sec:parity} explains
why the count bound fails in a larger range. For finite decisions,
the relevant proofs are in Appendices~\ref{sec:sparse}--\ref{sec:intrinsic}.

\clearpage
\appendix
\renewcommand{\thesection}{S\arabic{section}}
\clearpage
\sect{One-slot data}{Sharp examples and certificates for one-slot data}
\label{sec:oneslot}
Write $\tau_k(A)$ for the sum of all eigenvalues of $A$ except the
largest $k$, and $s_r(A)$ for the sum of its $r$ smallest. For each
degree the energy lost is bounded below by the loss on the first slot
and above by the sum of the individual slot losses, by decomposing
into the mutually orthogonal discarded-position blocks. Minimizing
these bounds separately gives
\begin{equation}\label{eq:onet}
 \tau_k(G_-)\le \mathcal E_F(k)\le\tau_k(G_+)\le d\tau_k(G_-).
\end{equation}
Indeed in an eigenbasis the diagonal entries of a rank-$k$ projector lie
in $[0,1]$ and sum to $k$, with the optimum attained on the leading
eigenspace. The last inequality follows from $G_+\preceq dG_-$.

\lead{A spectral lower bound without choosing an observation.}
With $r=m-k$, let $\gamma$ lower bound the least eigenvalue of $\mathcal L_d$ on traceless symmetric matrices, with $\gamma\ge0$. Put $b(Q)=\tr(QG_-)+\mathcal C(Q)$. For any rank-$r$ trial $Q_0$ put $M_0=G_-+2(\mathcal L_d-\gamma I_{\rm op})Q_0$. Then
\[
 \max\{\tau_k(G_-)+\gamma kr/m,\
 b(Q_0)-\tr(M_0Q_0)+s_r(M_0)\}
 \le\mathcal E_F(k)\le B(I-Q_0).
\]
Indeed $Q-rI/m$ is traceless with squared norm $kr/m$.
The quadratic form annihilates $I$, giving the first bound. On the
trace-$r$ hyperplane $b(Q)-\gamma(\norm Q_F^2-r)$ is convex and
equals $b$ on projectors. Its tangent at $Q_0$ has slope $M_0$.
Minimizing the tangent gives the second bound. Replacing $b(Q_0)$ by the full trial loss on the left would require bounding the missing higher terms globally.

\subsection{A convergent bound using every order}
One can certify a tighter value on finite problems even if the first two slots give a loose lower bound. Let $C(P)=\sum_j\langle T_j,P^{\otimes j}T_j\rangle$ with $j\ge1$. Write $R(P)$ for its symmetric matrix derivative, defined by
\[
 v^*R(P)v=\sum_j j\,
 \langle T_j(v,\cdot),P^{\otimes(j-1)}T_j(v,\cdot)\rangle .
\]
Set $a=\sum_j j\norm{T_j}_F^2$, $b=\sum_j j(j-1)\norm{T_j}_F^2$ and let $t_k$ sum the $k$ largest eigenvalues.

\begin{theorem}[Full-degree bounds for the optimal subspace]\label{thm:fullnet}
For any trial projector $P_0$ put $S_0=R(P_0)-bP_0$. Then
\[
 B(P_0)-\{t_k(S_0)-\tr(S_0P_0)\}
 \le\mathcal E_F(k)\le B(P_0).
\]
For a finite Frobenius $\delta$-net of rank-$k$ projectors with least evaluated loss $V_\delta$,
\[
 \boxed{\qquad V_\delta-\tfrac12(a+b)\delta^2
       \le\mathcal E_F(k)\le V_\delta .\qquad}
\]
Both lower bounds can be intersected with the earlier spectral bounds and zero. With computable coefficients and fixed finite dimensions this gives arbitrary prescribed additive accuracy.
\end{theorem}
\begin{proof}
Differentiate the $j$ factors. Symmetry gives the stated derivative and $0\preceq R(P)\preceq aI$ for $0\preceq P\preceq I$. Differentiating twice along $\Delta$ gives $j(j-1)$ terms with two factors $\Delta$ and all other factors of operator norm at most one. Thus the absolute second derivative is at most $b\norm\Delta_F^2$. For $\Delta=P-P_0$ the identity $\norm\Delta_F^2=-2\tr(P_0\Delta)$ converts the Taylor upper bound on $C$ to
$C(P)\le C(P_0)+\tr(S_0\Delta)$. Maximizing the linear term proves the first claim.

At a maximizer $P_*$ of $C$, differentiation along $e^{tK}P_*e^{-tK}$ for all skew-symmetric $K$ shows that $R(P_*)$ commutes with $P_*$. In these two blocks $P_*-P$ has a positive semidefinite and a negative semidefinite diagonal block, each of absolute trace $\norm{P-P_*}_F^2/2$. Hence the first derivative contribution to $C(P_*)-C(P)$ is at most $a\norm{P-P_*}_F^2/2$. Taylor's bound supplies the rest. Evaluate at a net point near $P_*$.

For $0<k<m$ enumerate full-column-rank rational $m$ by $k$ matrices $A$ from a mesh on $[-1,1]$ with entry error at most $\min(1/2,\delta/\sqrt2)/\sqrt{mk}$. Use the rational projectors $A(A^*A)^{-1}A^*$. Rounding an orthonormal frame $U$ perturbs it in Frobenius norm by at most $1/2$, so rank is preserved. For the corresponding projector $P_A$,
$\norm{UU^*-P_A}_F^2=2\norm{(I-P_A)U}_F^2\le2\norm{U-A}_F^2$. The two endpoint ranks need no mesh. With interval arithmetic use upper bounds on $a,b$, the smallest upper endpoint for $V_\delta$ on the right and the smallest lower endpoint on the left. This uses no exact comparison of equal real values.
\end{proof}
This also localizes all optimizers. Keep precisely net points with loss at most $V_\delta+(a+b)\delta^2/2$. Their closed $\delta$-balls cover every optimum by the same argument. Each kept center is within $(a+b)\delta^2$ of optimal loss. For inexact evaluations, keep a center when its lower endpoint passes the test with the upper estimate of the threshold. The covering conclusion still holds.

The mesh is a fallback with exponential cost. Its purpose is a worst-case accuracy guarantee. Neither monotonicity nor convergence to a stationary point of a numerical solver proves global optimality.

\subsection{The sharp ambiguity at fixed rank}
\label{sec:sharpdegree}
Call two targets matched if they have the same $M_j$ at every positive degree, in the same input coordinates. Both constructions use scalar targets of mean zero and variance one with only degree $d$. Thus even the full matrices $G_-$ and $G_+$ agree. Exact knowledge of the one-slot singular vectors is allowed.

\begin{theorem}[Sharp loss ratio for matched targets]\label{thm:sharpratio}
For matched targets of degree at most $d$, positive optimal squared losses at the same rank differ by a factor at most $d$. For every $d\ge3$ equality is attainable with $m=3$, $k=2$ and simple positive one-slot spectrum. The larger loss can be held fixed as $d$ grows.
\end{theorem}
\begin{proof}
Equation~\eqref{eq:onet} gives the common lower bound $\tau_k(G_-)$ and upper bound $\tau_k(G_+)\le d\tau_k(G_-)$. If the first vanishes both losses vanish.

Set $\delta=1/4096$. With the basis words of Proposition~\ref{prop:mode} define
\[
 A=\tfrac1{\sqrt3}e_1^{\otimes d}+\sqrt{2/3}\,e_2^{\otimes d},
 \quad U=S_{(d-2,1,1)},\quad
 T=\sqrt{1-\delta}\,A+\sqrt\delta\,U .
\]
No two distinct occupied multi-indices become equal after deleting one occurrence from each. Hence the first-mode Gram is diagonal. Counting the fractions of occurrences gives
\[
 (\lambda_1,\lambda_2,\lambda_3)=
 \left(\frac{1-\delta}{3}+\delta\frac{d-2}{d},
 \frac{2(1-\delta)}3+\frac{\delta}{d},
 \frac{\delta}{d}\right).
\]
These entries are distinct with $\lambda_3$ least. The matched tensor
$T_{\rm diag}=\sum_i\sqrt{\lambda_i}e_i^{\otimes d}$ has optimal loss $\delta/d$, by the tail bound and retention of the first two coordinates.

For $T$ the same plane loses $\delta$. To exclude every tilted plane let $P=I-uu^*$ with $\norm u=1$, $s=u_1^2+u_2^2$, $z=\min(ds,1)$ and $D=P^{\otimes d}$. We claim
\[
 1-\norm{DA}^2\ge z/12,\qquad
 \norm{DU}^2\le z,\qquad
 |\langle DA,DU\rangle|\le\sqrt2\,z .
\]
For the first bound, the cross term in the expansion of $\norm{DA}^2$ is bounded in absolute value by $(s/2)^d$, since $|P_{12}|=|u_1u_2|\le s/2$ and $2\sqrt2/3\le1$. The diagonal loss is at least $[1-(1-s)^d]/3$ because
$(1-u_1^2)^d+(1-u_2^2)^d\le1+(1-s)^d$ by convexity at fixed sum. Now $1-(1-s)^d\ge(1-e^{-1})z$, $(s/2)^d\le z/8$ and $(1-e^{-1})/3-1/8>1/12$.

For the second bound write $U$ as $\sqrt d$ times the orthogonal symmetrization of the normalized word sum on the first two coordinates with one additional factor $e_3$. Symmetrization commutes with $D$ and $\norm{Pe_3}^2=s$. Also $\norm{DU}\le1$. For the last bound,
\[
 |\langle D e_i^{\otimes d},U\rangle|
 =\sqrt{d(d-1)}\,|P_{i1}|^{d-2}|P_{i2}P_{i3}|
 \le d s^{3/2}\quad(i=1,2).
\]
Indeed one off-diagonal factor is bounded by $s/2$, another by $\sqrt{s}$. For $ds\le1$ sum with the two coefficients of $A$ whose sum is at most $\sqrt2$. For $ds>1$ use Cauchy--Schwarz.

Consequently
\[
 \norm{DT}^2\le1-\delta-
 \big((1-\delta)/12-\delta-2\sqrt{2\delta(1-\delta)}\big)z .
\]
The bracket is positive, proving optimality and uniqueness of the plane. This gives the exact ratio $d$.
\end{proof}

\lead{Why the ratio is sharp.}
In the optimal plane a discarded word of the diagonal tensor loses all $d$ of its slots. The mixed word loses just one. Their marginal losses agree because the first slot is sampled uniformly, but a single missing slot destroys the entire word. The hierarchy accounts for the difference exactly.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Target & $\tr(QG_-)$ & Each $D_{d,s}$, $2\le s\le d$ & Optimal loss\\
\midrule
Diagonal & $\delta/d$ & $0$ & $\delta/d$\\
Mixed & $\delta/d$ & $\delta/d$ & $\delta$\\
\bottomrule
\end{tabular}
\end{center}

For $d=2$ with a single scalar homogeneous output, the Hessian eigenbasis diagonalizes the whole tensor. The tail is attained by keeping its largest absolute eigenvalues. The scalar construction therefore starts at the first possible degree. The vector case at degree two is covered by Theorem~\ref{thm:diameter}.

\subsection{A fixed tolerance can require linearly more coordinates}
\label{sec:budgetgap}
A loss ratio alone does not tell us how many coordinates are needed at a given tolerance. For a different pair we can solve the whole curve.

\begin{theorem}[Matched spectra with different observation budgets]\label{thm:budgetgap}
Fix $d\ge3$, $n\ge2$ and use coordinates $0,\ldots,n$. Define
\[
 \begin{split}
 F_{\rm rad}&=h_{d-2}(X_0)\,\frac1{\sqrt n}\sum_{i=1}^n h_2(X_i),\\
 F_{\rm diag}&=\sqrt{(d-2)/d}\,h_d(X_0)
             +\sqrt{2/(dn)}\sum_{i=1}^n h_d(X_i).
 \end{split}
\]
Both have variance one and $M_d=\operatorname{diag}((d-2)/d,2/(dn),\ldots,2/(dn))$. Both lose one at rank zero. For $1\le k\le n+1$,
\[
 \mathcal E_{\rm diag}(k)=\frac{2(n+1-k)}{dn},\qquad
 \mathcal E_{\rm rad}(k)=
 \begin{cases}
  1-c_d/n & k=1,\\
  1-(k-1)/n & k\ge2,
 \end{cases}
 \quad c_d=\binom d2\left(\frac{d-2}d\right)^{d-2}\left(\frac2d\right)^2 .
\]
In particular at degree ten and squared tolerance $1/4$ the minimum ranks are $1$ and $1+\lceil 3n/4\rceil$.
\end{theorem}
\begin{proof}
Orthogonality and the deletion rule give the variance and the two identical Grams. Retaining coordinate zero and any $k-1$ others attains the spectral lower bound for the diagonal target.

The radial target is invariant under rotations fixing $e_0$, since the sum of the $h_2$ terms is proportional to $\sum_{i=1}^n X_i^2-n$. For $1\le k\le n$ write $t=\norm{Pe_0}^2$. After such a rotation the observed space has orthonormal basis
\[
 u=\sqrt t\,e_0+\sqrt{1-t}\,e_1,\quad e_2,\ldots,e_k.
\]
When $0<t<1$ take $u=Pe_0/\sqrt t$. The other directions are orthogonal to both $e_0$ and $e_1$. At $t=0$ take any observed unit vector for $e_1$, and at $t=1$ take an omitted one.

The word with two occurrences of $e_1$ projects onto $u^{\otimes d}$ with coefficient $\sqrt{\binom d2}\,t^{(d-2)/2}(1-t)$ before the common normalization. Each word with a pair of $e_i$ for $2\le i\le k$ retains its two occurrences and contributes squared norm $t^{d-2}$. Their images are mutually orthogonal and all other terms vanish. The retained variance is therefore
\[
 R_k(t)=\frac{t^{d-2}}n\left(k-1+\binom d2(1-t)^2\right).
\]
For $k=1$ the maximum occurs at $t=(d-2)/d$, giving $c_d/n$ with $c_d<1$ by the binomial expansion. For $k\ge2$ it suffices to check $R_2(t)\le 1/n$. With $v=1-t$, expand $(t+v)^d-t^{d-2}(t+v)^2$ to obtain
\[
 1-t^{d-2}-\binom d2 t^{d-2}v^2
 \ \ge\ t^{d-3}v\left((d-2)t^2-tv+\binom d3v^2\right)\ge0.
\]
The last quadratic is nonnegative since both squared coefficients are at least one. Thus $t=1$ is optimal. The full space has zero loss, completing the curve. Substitution gives the claimed budgets.
\end{proof}

\lead{Distinct eigenvalues.}
The linear gap persists without rotational degeneracy. At degree ten replace $1/\sqrt n$ in the radial sum by $\sqrt{w_i}$, where the positive distinct weights sum to one and are at most $(1+\eta)/n$ for fixed $\eta>0$. Use matching coefficients $\sqrt{2w_i/d}$ in the diagonal sum. The deletion rule again gives identical matrices with simple spectrum and the diagonal rank-one error stays $1/5$. Enlarge any observed $k$-space by $e_0$. It then sees $X_0$ and a tail projector $L$ of rank at most $k$. By independence and the quadratic projection formula its retained variance is
\[
 \norm{L\operatorname{diag}(\sqrt{w_i})L}_F^2
 \le \tr(L\operatorname{diag}(w_i))\le k(1+\eta)/n.
\]
Enlargement cannot decrease retained variance. The original space thus needs $k\ge3n/(4(1+\eta))$ for the same tolerance.

\subsection{How accurately can ordinary spectra predict complexity?}
For a positive quantity $x$ call an estimate $y>0$ accurate to factor $\rho$ if $x/\rho\le y\le \rho x$. This gives a precise limit for rules that see all one-slot matrices but no higher interactions.

\begin{cor}[Best possible factors from the one-slot data]\label{cor:minimaxgram}
For degree at most $d\ge3$ the smallest uniform factor for estimating positive optimum loss from the Grams and rank is $\sqrt d$, already in dimension three at rank two. For centered unit-variance degree-ten targets in dimension $m\ge3$, the smallest uniform factor for estimating the minimum rank at squared tolerance $1/4$ is between $\sqrt{1+\lceil3(m-1)/4\rceil}$ and $\sqrt m$.
\end{cor}
\begin{proof}
A common prediction for $0<x_1\le x_2$ requires $x_2/\rho\le\rho x_1$. Apply Theorems~\ref{thm:sharpratio} and~\ref{thm:budgetgap}. For the loss use the geometric mean of the two tail bounds in~\eqref{eq:onet}. For the rank use $\sqrt m$, since the optimum is in $[1,m]$. The prediction may be real-valued.
\end{proof}

\lead{What the comparison measures.}
At $n=100$ the equal-weight pair needs one coordinate versus 76. The radial target would need only two statistics if arbitrary nonlinear observations $X_0$ and $\sum_{i=1}^n X_i^2$ were allowed. The restriction on the observation, even with a free decoder, is essential. Matching one-slot Grams does not assert matching higher unfoldings or identical output laws.

There is already a qualitative precedent for the ambiguity at rank one. Baguette, Bastin and Martin \cite{baguette} study symmetric states with maximally mixed one-qubit reductions. In real tensor notation take $(e_1^{\otimes4}+e_2^{\otimes4})/\sqrt2$ and $S_{(2,2)}$. Both have $M_4=I/2$. On a line with squared first coordinate $t$ the retained energies are $(t^2+(1-t)^2)^2/2$ and $6t^2(1-t)^2$. Their maxima are $1/2$ and $3/8$. Thus the mere failure of one-slot data to determine best rank-one error has earlier examples.

Fahrbach and Ghadiri \cite{fahrbach} give a sharp worst-case comparison of a truncated higher-order singular value decomposition with the optimum on one tensor. Their three-dimensional symmetric example also uses a coordinate power and a symmetrized mixed word. Theorem~\ref{thm:sharpratio} compares two global optima. In fact the leading plane of the common Gram is optimal for both tensors there. Theorem~\ref{thm:budgetgap} instead holds the degree fixed and varies the number of input coordinates. Neither comparison requires a particular subspace selection algorithm.

\clearpage
\sect{Quadratic degree}{The degree threshold for a fixed loss gap}
\label{sec:quadapp}
\subsection{What matching does guarantee}
\label{sec:matchedcontrol}
Fixing the degree limits how much can remain hidden. Write $C_r$ for the Chebyshev polynomial of the first kind, so $C_r(\cos\theta)=\cos(r\theta)$.

\begin{prop}[Uniform error control from partial data]\label{prop:chebmatch}
Suppose $d\ge2$, $1\le r<d$, and two unit tensors $T,T'$ have identical $R_r$. At every rank their optimal squared losses $E,E'$ satisfy, with $M=C_r((d+1)/(d-1))>1$,
\[
 |E-E'|\le\frac{2}{M+1},\qquad
 \max(E,E')\le\frac{M+1}{M-1}\min(E,E').
\]
With $R_d$ the loss is determined exactly. At $r=1$ the multiplicative bound is $d$, sharp for $d\ge3$ by Theorem~\ref{thm:sharpratio}.
\end{prop}
\begin{proof}
For each $P$ use $J$ from Section~\ref{sec:higher}. The polynomial
\[
 f(j)=C_r\big((d+1-2j)/(d-1)\big)
\]
has value $M$ at zero and modulus at most one on $1,\ldots,d$. Its expectation agrees for the two tensors at this $P$. The polynomial $(M-f)/(M+1)$ approximates the indicator of $j>0$ to within $1/(M+1)$ everywhere on the grid. Thus their losses differ by at most $2/(M+1)$ pointwise. Also
\[
 (M-1)\Pr(J>0)\le M-\E f(J)\le (M+1)\Pr(J>0).
\]
Apply this with the common middle term. Both comparisons survive minimizing over the same projector family. The full matrix gives $\tr(P^{\otimes d}R_d)$ directly.
\end{proof}

\lead{Scope of the hierarchy.}
Since $M=\cosh(r\log((\sqrt d+1)/(\sqrt d-1)))$, a constant additive gap requires $d$ at least of order $r^2$ as $r$ grows. Proposition~\ref{prop:uniformsep} uses order $r^3$ for a scalar constant gap. We next close this order gap by allowing more than one direction for the easier target. Theorem~\ref{thm:margsep} uses quadratic degree with a shrinking margin. A sharp loss estimate alone need not identify a threshold budget when the error curve is almost flat.

\subsection{A constant gap at quadratic degree}
\label{sec:quadraticlift}
We now remove the factor $r+1$ used to space the nodes in Proposition~\ref{prop:uniformsep}. Two ingredients are needed. First, a tail of small positive degree must still use many directions. Second, nearby counts must not interfere in a low-order test. Auxiliary input coordinates will handle the second requirement. The response remains scalar.

\begin{lemma}[Radial tail moments]\label{lem:radialmom}
In $\R^n$, let $B_m$ be the unit symmetric tensor with polynomial proportional to $(x^*x)^{m/2}$ for even $m\ge0$, with positive coefficient. For each $b$, the matrix
\[
                (m)_{\underline b}\,R_b(B_m)
\]
is a polynomial in $m$ of degree at most $b$ on the nonnegative even integers, with the left side defined as zero for $m<b$. In particular $R_1(B_m)=I/n$ for $m>0$.
\end{lemma}
\begin{proof}
Let $A_m$ be the unnormalized tensor with that polynomial and $\mathsf T$ the trace contracting two slots. Inserting the identity matrix and orthogonally symmetrizing is adjoint to $\mathsf T$. Inserting it into $A_{m-2}$ gives $A_m$. Applying the Laplacian to the polynomial gives
\[
 \mathsf T A_m=\frac{m+n-2}{m-1} A_{m-2},\qquad
 \norm{A_m}^2=\langle\mathsf T A_m,A_{m-2}\rangle .
\]
Hence $\mathsf T B_m=\sqrt{(m+n-2)/(m-1)}\, B_{m-2}$ for $m\ge2$.

As a matrix with $b$ row and $b$ column slots, $R_b(B_m)$ lies in the fixed span of the following tensors $K_l$, $0\le 2l\le b$. Pair $l$ disjoint pairs within the row, $l$ within the column and match the remaining slots across. Place a Kronecker delta on each pair and average over row and column permutations. Indeed $A_m$ is an average of delta pairings. Contracting two copies leaves paths joining free ends and closed loops giving scalar factors. Separate symmetry in the two sets of free slots gives the asserted span.

For $m\ge b$, the inner product of our claimed polynomial matrix with $K_l$ is
\[
 (m)_{\underline b}\norm{\mathsf T^l B_m}^2
 =(m-2l)_{\underline{b-2l}}
   \prod_{a=0}^{l-1}(m-2a)(m+n-2-2a).
\]
This polynomial has degree $b$ and vanishes also at every even $0\le m<b$, by a zero factor in one of the two products. Inner products with a basis chosen from the $K_l$ recover the matrix by a fixed inverse Gram matrix, proving polynomiality. Isotropy and trace one give the last assertion.
\end{proof}

\lead{A label invisible to small subsets.}
Let $L=2r+1$. Choose a prime $q$ between $L$ and $2L$ by Bertrand's postulate. Use $L$ mutually orthogonal groups of $q$ coordinates with basis vectors $e_{i,a}$, $a\in\mathbb F_q$, one group for each of $L$ distinct nonzero field points $x_i$. For each label $z\in\mathbb F_q$ let $C_z$ be the normalized sum of symmetric unit words
\[
              e_{1,f(x_1)},\ e_{2,f(x_2)},\ldots,e_{L,f(x_L)}
\]
over degree-at-most-$r$ polynomials $f$ with $f(0)=z$. Field symbols only index real coordinates. This is a symmetric placement of a polynomial secret-sharing code \cite{cleve}. Any two distinct evaluation words differ in at least $r+1$ positions by the root bound. Thus on retaining at most $r$ slots all cross terms between distinct words disappear, even across labels. Within any fixed subset of at most $r$ groups the values are uniform and independent of $z$, by interpolation with the prescribed constant term. The retained subset of groups is uniform by symmetric placement. Consequently the label tensors are orthonormal with identical marginals through $r$ and zero cross marginals through $r$.

\begin{theorem}[Quadratic degree is sufficient and necessary for a constant loss gap]\label{thm:quadgap}
For each $r\ge1$ put $d=34r^2+2r+1$ and $K=1+Lq$. In dimension $K+n$ there exist two scalar pure-degree-$d$ tasks with identical $R_r$ and different $R_{r+1}$ such that
\[
       \mathcal E_{\rm easy}(K)\le1/5,\qquad
       \mathcal E_{\rm hard}(k)\ge 1-k/n \quad\text{for all }k.
\]
At tolerance $1/4$ their budgets are at most $K=O(r^2)$ and at least $\lceil3n/4\rceil$ respectively. For $n\ge4K$ the loss gap at rank $K$ is at least $11/20$. Conversely any fixed positive gap at a common rank under matching through $r$ requires degree $\Omega(r^2)$.
\end{theorem}
\begin{proof}
Use the two laws on $S$ in Proposition~\ref{prop:uniformsep} before dilation or mixing, so their masses at zero are at least $4/5$ and exactly zero. Assign distinct labels $z_x$ to the $r+2$ nodes. Set $D=34r^2$. For node $x$ take the normalized symmetric product on three orthogonal spaces
\[
                    C_{z_x}\ \odot\ e_0^{\otimes(D-2x)}\ \odot\ B_{2x}.
\]
Here $\odot$ sums the distinct placements of the groups and divides by the square root of their number. Take the sum of these unit products with coefficients equal to the square roots of the node probabilities in the respective law. This gives two unit tensors. The tail tensor is a symmetric product of pairs as in the pair-correlated states of \cite{jiang}.

When $s\le r$ slots are retained, terms between distinct nodes vanish by the label argument. For a single node, the retained counts $a,c,b$ from the label, distinguished and tail spaces give orthogonal blocks, since different counts leave different counts in the contracted complement. The block for $a+c+b=s$ is, up to the same isometric placement for all nodes,
\[
 \frac{\binom La\binom{D-2x}c\binom{2x}b}{\binom ds}
 R_a(C_{z_x})\otimes(e_0e_0^*)^{\otimes c}\otimes R_b(B_{2x}).
\]
Use $R_0=1$ and zero for impossible counts. The label matrix is independent of the node. Lemma~\ref{lem:radialmom} makes the last matrix times its binomial coefficient a polynomial of degree at most $b$ in $x$. The whole block thus has degree at most $b+c\le r$. Averaging gives identical full matrices. Counting tail slots gives the law of $2x$ since the products have different total tail counts. The different moment of order $r+1$ therefore distinguishes the next marginals.

For the easier task, observing all $K$ non-tail coordinates retains the whole zero-node component. For an arbitrary $k$-space enlarge it by those $K$ coordinates. Its remaining tail projection has rank at most $k$. For every positive node, projection on even one tail slot retains at most $k/n$ by isotropy. Projecting all tail slots only reduces the retained energy. Different nodes remain orthogonal because the entire label space is present. There is no zero node in the harder task, hence its retained variance is at most $k/n$. Enlargement can only help. Finally Proposition~\ref{prop:chebmatch} implies necessity since $M\ge\cosh(2r/\sqrt d)$.
\end{proof}

\lead{Three different guarantees.}
The budget counts all auxiliary directions. The last construction gives the optimal order of degree for a fixed positive loss gap when the easier budget may grow with $r$. It leaves the corresponding degree question for a one-dimensional easier fit open.
\begin{center}
\begin{tabular}{@{}llll@{}}
\toprule
Result & Degree & Easier budget & Harder budget at $1/4$\\
\midrule
Theorem~\ref{thm:margsep} & $(r+1)^2$ & $1$ & $1+\lceil n/2^r\rceil$\\
Proposition~\ref{prop:uniformsep} & $17(r+1)r^2$ & $1$ & $1+\lceil n/2\rceil$\\
Theorem~\ref{thm:quadgap} & $34r^2+2r+1$ & $\le K$ & $\ge\lceil3n/4\rceil$\\
\bottomrule
\end{tabular}
\end{center}
The first two rows assume $n\ge25d$. The third uses $K+n$ input coordinates. In all three rows the response is scalar and the lower bound covers every rotated linear observation with arbitrary decoding.

\clearpage
\sect{Sparse shared decisions}{Which interactions make the endpoints expensive?}
\label{sec:sparse}

Theorem~\ref{thm:lawrange} allows a different worst task for every protocol.
Even writing down one such assignment can take exponential space. We give
an alternative that uses two different matrices. The lower endpoint depends
on how uncertainty changes the comparison between \emph{protocols}. The
upper endpoint depends on how it changes the comparison between \emph{tasks}.
An arbitrarily large part of the law can stay continuous in either calculation.

\subsection{Two trees with different roles}
Keep $L=\min_p V(p)$ and $U=\max_p V(p)$ from
Section~\ref{sec:protocolwidth}. The interval $[L,U]$ describes genuine
uncertainty. We seek small computational errors on each end separately.
At a known law the endpoints coincide.

\lead{State probabilities.}
Let $Z$ be a nonempty compact polytope representing exactly the relevant
law coordinates $z$. Each local expected cost is affine in $z$. Extra
linear variables in a description of $Z$ can stay in every linear program.
For example, when a cost reads a few state coordinates, its expectation
only uses their joint table. Form bags covering all such scopes and the
given marginal constraints. Suppose the bags form a tree in which the bags
containing any one coordinate are connected. Use nonnegative normalized
bag tables, equality on overlaps and the supplied linear constraints.

These tests suffice when the constraints concern just those tables. Draw
the root bag, then draw each new part from its child conditional given the
separator. Zero-probability separators may use arbitrary conditionals.
Induction gives all prescribed tables. This standard junction tree
argument \cite{wainwright} imposes no independence on the original law.
For alphabet size $b$ and largest bag size $w_x+1$, the table size per bag
is at most $b^{w_x+1}$. Omitting a nonlocal constraint could change both
endpoints.

\lead{Protocol choices.}
Use a rooted binary tree with $n$ nodes. At node $i$ a transition $t$
lists compatible child states, the parent state and any local choice.
A protocol picks one transition $t_i$ per node, with matching states
and an accepting root. Write $T$ for the total number of listed
transitions. Shared decisions are copied through separators, with exact
agreement, and budget counters travel with the states. A tree decomposition
of the decision scopes gives such lists by recording bag assignments,
assuming the local constraints and counters fit there. The list size can
be exponential in decision bag size. State probabilities and protocol
states have different meanings. No action can consult a hidden state
unless the specified protocol already allows that observation.

\subsection{Two ways to keep the same unknown law}
Let $v=0,\ldots,m-1$ index the tasks. Split the costs among transitions,
with positive $w_i$ summing to one (rescale local costs if necessary):
\[
 R_{av}(z)=\sum_i w_i f_{it_i v}(z),\qquad
 f_{itv}(z)=b_{itv}+g_{itv}^{\top}z,\qquad
 V(z)=\min_a\max_v R_{av}(z).
\]
The feasible tree is nonempty and independent of $z$. Center law
coordinates in their affine hull to remove known directions. Choose
one reference transition $o_i$ at each node, even if the references
together would be illegal. Define two unfoldings by their rows
\[
 (M_L)_{itv}=\sqrt{w_i}(g_{itv}-g_{io_i v})^\top,\qquad
 (M_U)_{itv}=\sqrt{w_i}(g_{itv}-g_{it0})^\top .
\]
Only listed transitions occur. For instance, adding the same arbitrary
law-dependent cost to every protocol for task $v$ does not change $M_L$
when added identically at a fixed node. Adding a protocol-dependent
cost common to all tasks leaves $M_U$ unchanged.

\begin{lemma}[Different directions for the two endpoints]\label{lem:twocenters}
Cover $Z$ by closed polyhedral cells. For a cell with representative $c$
suppose $\norm{M_e(z-c)}\le \tau_e$ throughout, for $e=L$ or $U$.
Write $B_v(z)=\sum_i w_i f_{io_iv}(z)$. In that cell the respective
surrogate risks
\[
 \begin{split}
 R^L_{av}(z)&= R_{av}(c)+ B_v(z)-B_v(c),\\
 R^U_{av}(z)&= R_{a0}(z)+ R_{av}(c)-R_{a0}(c)
 \end{split}
\]
differ from the true risks by at most $\tau_e$, uniformly in $a,v$.
\end{lemma}
\begin{proof}
The difference is the inner product of $M_e(z-c)$ with a vector
selecting the $n$ rows $(i,t_i,v)$ with coefficients $\sqrt{w_i}$.
Its norm is one. Cauchy--Schwarz proves both bounds.
\end{proof}

The two covers may be built separately. For the lower endpoint, all
protocols now share the same vector of affine shifts. For the upper
endpoint each protocol keeps its own affine slope, shared across tasks.
In particular one weighted risk gives $M_U=0$, however complicated the
law dependence of the individual actions.

\subsection{A finite algorithm with endpoint certificates}
At each representative form local task differences in $\R^{m-1}$,
\[
 d_{it}=\big(f_{itv}(c)-f_{it0}(c)\big)_{v>0}.
\]
Take a matrix $Q$ with orthonormal columns, $h$ in total, such that
$\norm{(I-QQ^\top)d_{it}}\le\gamma$ for every listed transition.
Round each coordinate of $w_i Q^\top d_{it}$ to the nearest multiple
of $\lambda>0$. Record integer sums along the tree, in addition to the
exact legality states. For a root sum $j$ reconstruct the task vector
$D(j)=(0,\lambda Qj)$. For $h=0$ keep just the zero record.
Writing $D_a=(R_{av}(c)-R_{a0}(c))_v$, we have
\[
 \norm{D(j)-D_a}_\infty\le \gamma+n\lambda\sqrt h/2=:\kappa
\]
for every protocol producing $j$, by triangle inequality and orthogonality.

\begin{theorem}[Two endpoint programs]\label{thm:sparseprogram}
For each endpoint use its own cover and take worst uniform errors over
its cells. We can compute estimates $\widehat L,\widehat U$ satisfying
\[
 \boxed{\quad |\widehat L-L|\le\tau_L+\kappa_L,\qquad
               |\widehat U-U|\le\tau_U+\kappa_U .\quad}
\]
If $A_j$ bounds $|(Q^\top d_{it})_j|$, the number of sum records per
legality state is at most
\[
 K=\prod_{j=1}^h(1+2\lfloor A_j/\lambda+n/2\rfloor).
\]
Per cell the lower calculation uses $O(TK^2)$ expanded transitions and
at most $K$ linear programs after combining accepting states. The upper
calculation uses one linear program with $O(TK^2)$ additional variables
and inequalities. Neither program enumerates complete protocols or
assignments of worst tasks. The estimates are exact when all defects
vanish. An exact lattice removes the rounding charge.
\end{theorem}
\begin{proof}
A partial coordinate is at most $A_j$ in magnitude before rounding since
the included weights sum to at most one. Rounding costs at most
$n\lambda/2$. This proves the record count. For each legal transition
the two child sums determine the parent sum. Discard unreachable records.
The resulting tree represents precisely the original derivations, each
with a determined root sum. In the upper calculation keep every incoming
transition, including ones tied at the representative.

\lead{Lower calculation.}
At a fixed representative minimize the scalar cost $R_{a0}(c)$ by
tree recursion for each root sum $j$, giving $b_j$. For that sum solve
\[
 \min_{z\ {\rm in\ cell},\,t}\quad b_j+t,\qquad
 t\ge D(j)_v+B_v(z)-B_v(c)\quad\text{for every }v .
\]
Minimize over records and cells. The cost removed from the scalar
recursion is identical for every path to that record. This proves
optimality for the rounded lower surrogate and yields a legal path.

\lead{Upper calculation.}
Introduce a free scalar $y_s$ for each reachable expanded state $s$.
For every incoming transition at node $i$ impose
\[
 y_s\le w_i f_{it0}(z)+\sum_{\text{child states }s'}y_{s'} .
\]
Maximize $u$ over one $z$ in the cell and these variables, subject also
to $u\le y_s+\max_v D(j_s)_v$ for every accepting root record.
The maximum in that constraint is a known constant. At fixed $z$,
induction bounds each $y_s$ above by its least subtree cost. All
these bounds hold with equality simultaneously by assigning the
corresponding minima. Thus the program maximizes the minimum rounded
upper surrogate over the cell. Take the largest answer over cells.
This is a factored linear program \cite{guestrin}. Choosing independent
laws in the subtrees would invalidate the calculation.

\lead{Transfer.}
Pointwise maxima and minima are nonexpansive for uniform perturbations.
Apply Lemma~\ref{lem:twocenters} and the root error estimate, then take
the same extrema over cells. This proves the theorem.
\end{proof}

\lead{Tightening the error on a cell.}
For a small vertex list one can price law and rounding errors together.
For fixed $v$ and a vertex $z$, subtract the rounded surrogate from the
true table. This difference is additive over transitions because $D(j)$
is linear in the sum of local integer records. Maximize each sign of
the difference by ordinary scalar tree recursion on the original states.
The largest answer over tasks, signs and vertices is the exact uniform
table defect on that cell, since each signed path error is affine in $z$.
It can replace $\tau_e+\kappa_e$. Listing vertices can itself be expensive.
A cheaper valid upper bound first maximizes each signed transition error
over the cell by linear programming, then sums along the worst legal path.

\lead{An instance check.}
Each endpoint procedure actually returns an extremum of the same
$V$ up to a known defect. At a proposed law, evaluating a feasible
protocol bounds $V$ from above and hence bounds $L$ from above. A
certified lower bound on $V$ there bounds $U$ from below. To enclose
the entire range use $\widehat L-\tau_L-\kappa_L$ and
$\widehat U+\tau_U+\kappa_U$. At a known law the two procedures can
share a single tree and intersect their intervals. An optimizer for
one law need not work well at another.

\subsection{When is this efficient?}
\begin{cor}[Spectral cost and continuous decisions]\label{cor:sparsecost}
Suppose $Z$ has Euclidean diameter at most $B$. For either $M=M_e$,
retain $r$ right singular vectors, with singular values $\sigma_j$.
For $s>0$ a cover with $\tau_e\le\sqrt{s^2+B^2\sigma_{r+1}^2}$ uses
at most
\[
 N_e=\prod_{j=1}^r\max(1,\lceil B\sigma_j\sqrt r/s\rceil)
\]
cells. Use $\sigma_{r+1}=0$ after the last direction.
For the local differences take the first $h$ left singular vectors
of the matrix with columns $d_{it}$. Its singular values $\xi_j$ allow
$\gamma=\xi_{h+1}$ and $A_j=\xi_j$.

Suppose every legal continuous protocol admits a legal finite
representative within $\delta$ in all task risks uniformly over laws,
the finite family is a subset, and the local surrogate tables differ
from the finite true risks by at most $\rho$. If the numerical solution
error is bounded by $\nu$, each true endpoint $e$ satisfies
\[
 \widehat e-(\tau_e+\kappa_e+\rho+\nu)-\delta
 \ \le e\le\
 \widehat e+(\tau_e+\kappa_e+\rho+\nu).
\]
\end{cor}
\begin{proof}
Find each retained projection range by two linear programs. Subdivide
the range scaled by $\sigma_j$ into intervals of length at most
$s/\sqrt r$ for $r>0$. Retain nonempty intersections with $Z$ and
choose any feasible point inside each. Orthogonality gives the stated
error by adding the squared bounds for the retained and omitted parts.
For $r=0$ take a single cell. Each local column is the matrix applied
to a unit vector, giving both local bounds. Finally use
Corollary~\ref{cor:lawnet} and uniform perturbation of finite risks.
\end{proof}

\lead{Complexity and precision.}
At fixed retained ranks, polynomially bounded scales, polynomial-size
tree lists and law descriptions, these counts are polynomial in input
size and inverse additive tolerance if the tails meet that tolerance.
A sufficient rational implementation uses rational projection and
reconstruction maps with certified residuals, rational cell cuts and
table entries of polynomial bit length. For a nonisometric reconstruction
multiply the rounding term by its operator norm. The spectral formulas
describe exact axes. Approximate axes must be checked, for example by
bounding the residual norm and using the triangle inequality in place
of orthogonality. Even exponential spectral decay can require logarithmic
rank and give only quasipolynomial counts. A small average training
residual supplies no uniform tail certificate.

\subsection{Why sparsity alone cannot suffice}
\begin{prop}[Two obstructions with local tables]\label{prop:sparsehard}
Even with independent local decision lists or a single count constraint,
and a box of law coordinates, exact computation of either endpoint is
NP-hard. For the upper endpoint additive error strictly below $1/4$
already suffices to decide satisfiability.
\end{prop}
\begin{proof}
Use a pair of individually fair state bits at each vertex $i$, with
unknown disagreement probability $z_i$. Every point of the unit cube
is possible by independent pairs. Only these pair marginals are used.

For the lower endpoint take a graph with at least one edge. At each edge
$ij$ independently choose either $z_i+1-z_j$ or $z_j+1-z_i$ as expected
cost. Each is a sum of two local indicator expectations. With the sum
divided by twice the edge count, minimizing over choices gives
\[
 V(z)=\tfrac12-\frac{\sum_{ij}|z_i-z_j|}{2|E|}.
\]
The maximum of the sum of absolute differences occurs at a cube vertex
by convexity. Hence $L$ recovers maximum cut, even with one task.
Here $M_U=0$.

For the upper endpoint let a protocol select one clause of a three-literal
formula. There are three tasks. Task $v$ charges the probability that
literal $v$ in the selected clause is true, using $z_i$ or $1-z_i$.
The selection is a chain of binary choices with exactly one active
position. Thus $U=\max_z\min_{\rm clause}\max_{\rm literal}\Pr(\text{true})$.
A satisfying assignment gives one. If the value exceeds $1/2$, rounding
each $z_i$ at $1/2$ satisfies every clause. Otherwise the all-half point
attains $1/2$. The gap proves the assertion.
\end{proof}

\lead{Which sparsity matters?}
Both examples have small separate descriptions. A variable of the law
can be reused by many decision factors. That interaction survives
small bags on the two sides. Conversely if the law is fixed, neither
law cover costs anything. At one task ordinary scalar tree recursion is
then exact for local tables. A dense legality relation can still encode
a hard problem. The preceding reductions concern the general class of
loss tables. They do not by themselves establish hardness for a particular
renderer or transformer.

\lead{Relation to earlier methods.}
Tree trimming for approximate decision making has precedents in
\cite{maua,knapsack}. Spectral reduction of bilinear payoffs appears in
\cite{petrik}. Our use of these tools separates two orders of optimization
and keeps different affine terms exact in each.

\subsection{From a renderer or a video model to local loss tables}
\label{sec:sparselocal}
A local table may use all decisions and all random inputs in a small
neighborhood of a scored ray or prefix. Score a weighted sum of these
tables per task. Choices shared across neighborhoods must agree. The
following bounds justify deleting dependencies before building the trees.

\begin{prop}[Local approximation with overlap]\label{prop:localcuts}
Consider a finite acyclic computation of a scalar task cost. At gate $i$
let the local replacement have error at most $b_i$ on identical inputs,
and let the replacement be Lipschitz in parent $j$ with modulus $A_{ij}$
on the relevant domains. Give the terminal gate weight one and propagate
weights backwards by $\omega_j=\sum_{i:\,j\to i}\omega_i A_{ij}$.
Then the cost error is at most $\sum_i\omega_i b_i$. The following are
valid local charges.
\begin{enumerate}
\item For front-to-back alpha compositing with colors and background in
$[0,1]^3$, delete any subset $S$ preserving the retained order. In the
channel maximum norm one can charge
$\sum_{i\in S}\alpha_i\prod_{j<i}(1-\alpha_j)$ using the original order.
An adjacent swap costs at most the incoming transmittance times
$\alpha_i\alpha_j\norm{c_i-c_j}_\infty$.
\item For a softmax head keep a nonempty set $K$ and renormalize without
changing retained scores or values. If $m$ is the discarded probability
mass and value diameter is at most $D$, one can charge $mD$.
Given upper bounds $u_i$ on discarded scores and lower bounds $l_i$ on
retained ones, $m\le\sum_{i\notin K} e^{u_i}/
(\sum_{i\notin K}e^{u_i}+\sum_{i\in K}e^{l_i})$.
\end{enumerate}
\end{prop}
\begin{proof}
At gate $i$ the error satisfies $e_i\le b_i+\sum_j A_{ij} e_j$.
Substitution counts each directed path once. For compositing, couple
the first successful opacity trials at each layer in both stacks. The
colors agree unless the original first success was deleted. The displayed
sum is its probability. Expanding the two exchanged terms gives the
swap formula. For attention the original average is the mixture of
the retained and discarded averages with weights $1-m,m$. Their
distance is bounded by the diameter. Monotonicity gives the score bound.
\end{proof}

\lead{Dynamic Gaussian scenes.}
For a candidate projected splat, a uniform bound $o\le\bar o$,
$Q\succeq\mu I$ and screen displacement at least $r$ give
$\alpha\le\bar o e^{-\mu r^2/2}$. A certified front prefix can suppress
the entire remaining cost by its transmittance. Both tests must cover
every legal change in center, covariance, time, view and split count.
Include the depth sort in the local table if all overlapping splats fit
there. Otherwise keep separate order regions or charge every possible
swap along a reordering using valid intermediate transmittances.
An opacity bound at one fitted scene cannot justify removing a splat
that may move onto another ray. For channel-averaged squared error on
$[0,1]$, a change of at most $e$ in each channel costs at most $2e$,
by factoring the difference of squares.

\lead{Video language models.}
Use a separate retained neighborhood at each query and layer. A residual
path contributes its identity coefficient as well as the branch gain.
For concatenated heads one can sum the head errors multiplied by their
output block norms. Section~10 of the T1 technical appendices \cite{multitask} gives local derivatives
for attention and normalization. Cross-entropy in nats is
$2$-Lipschitz in logit maximum norm, since its gradient is a difference
of probability vectors. Autoregressive evaluation with a fixed prefix
is covered directly. Changing the decoding path, token positions or
mask requires the corresponding state and transition costs. A bound
on one cached prefix does not cover future generated prefixes.

\lead{From local defects to a risk bound.}
Take a uniform maximum of the propagated error for each task to get
$\rho$ in Corollary~\ref{cor:sparsecost}. A sharper option is available
if upper bounds on the local charges depend on small state scopes
after maximizing over legal choices. Sum their expectations using the
same bag tables and maximize that affine expression once over $Z$ per
task. This prevents adding mutually incompatible worst cases across states. For
example, two unit charges on complementary events cost one in total,
even if neither event probability is known.

\lead{Continuous parameters.}
For a legal rounding scheme with block displacements $h_i$ and certified
block sensitivities $G_i$, take $\delta\le\sum_i G_i h_i$ by telescoping
on a valid domain. Shared parameters must be rounded consistently.
If intermediate points leave the legal set the sensitivities must hold
on those points too. Neither a learned dictionary nor an observed training
trajectory alone proves coverage. Dense global attention, a shared large
adapter or a freely moving occluder may force large bags or large errors.

\clearpage
\sect{Geometry and effective rank}{What can the model itself certify?}
\label{sec:intrinsic}
The ranks in Corollary~\ref{cor:sparsecost} are useful only if we can
bound them before listing all protocols. We do this for a finite set
of cases with uncertain probabilities, using a common approximation
space for all legal outputs. There are two further questions. Can we
search the actions without expanding every interaction? Can a model
force the required small ranks on every input? The answer to the last
question is negative, even with a single shared attention head.

\subsection{From a family of functions to a small set of cases}
Let $X$ be a finite list of cases, $p$ in a specified rational polytope
of laws on $X$, and $F_{av}(x)$ the loss at case $x$ for protocol $a$
and task $v$. As before, optimize a single protocol for the whole law.
Cases can be rays at different times, or sequences to be scored at a
specified prefix. Suppose a computable matrix $\Phi$ with one row per
case has rank $r>0$ and
\[
 \inf_b \max_{x\in X}|F_{av}(x)-\Phi(x)b|\le e
                    \qquad\text{for every }a,v.
\]
No coefficients $b$ need be known. The columns may include arbitrary
fixed information, such as the target colors.

\begin{theorem}[Shared cases and spectral tails]\label{thm:sharedcases}
One can select $r$ actual cases $I$ and a matrix $W$ with
$\Phi=W\Phi_I$, $\Lambda=\max_x\sum_j|W_{xj}|\le2r$. For every $a,v$,
\[
 \big|p^\top F_{av}-(W^\top p)^\top (F_{av})_I\big|
                  \le(1+\Lambda)e .
\]
For a matrix of differences of two such functions, multiply each row
by $\sqrt{\pi_i}$ and column by $\sqrt{\mu_x}$ for arbitrary probability
weights $\pi,\mu$. Its singular values satisfy
$\sum_{j>r}\sigma_j^2\le4e^2$. Both orientations of
Section~\ref{sec:sparse} are allowed.
\end{theorem}
\begin{proof}
Keep independent columns. Start from any nonsingular set of rows.
Express each row in this basis. If a coefficient exceeds two in modulus,
exchange that basis row for the offending row. The absolute determinant
more than doubles by multilinearity. This terminates, in polynomially
many exchanges for rational data of polynomial bit length by determinant
bounds. This is the maximum-volume row selection principle \cite{maxvol}.

Interpolation cancels $\Phi b$ exactly. The residual at a case costs at
most $e$ and its interpolated residual costs at most $\Lambda e$.
For differences, approximate the two rows before subtracting. The result
has rank at most $r$ and weighted Frobenius error at most $2e$.
Optimal singular truncation proves the claim.
\end{proof}

\lead{Which rank?}
For the local matrices $M_L,M_U$ use the local losses as rows whenever
they have this same approximation space. With original factors
$\sqrt{w_i}$ and unweighted columns the squared tail bound becomes
$4e^2|X|\sum_{itv}w_i$. Restricting to orthonormal coordinates in
the affine hull of the laws cannot increase it. A bound for complete
risks alone does not imply one for an arbitrary local decomposition.
Below we use complete risks at terminal records. The uniform
interpolation bound avoids both row and column count factors. The
coordinates $z=W^\top p$ may be signed and must stay in the projected
polytope. They are never treated as independent probabilities.

\begin{cor}[Solving on terminal records]\label{cor:terminalcases}
Suppose a finite computation on the selected cases produces records
$s$ and tables $b_{sv}\in\R^r$. Every legal protocol reaches a record
and each retained record has a legal witness. For every path to $s$
assume $\norm{b_{sv}-(F_{av})_I}_\infty\le d_0$ and
$\norm{b_{sv}}_\infty\le H$. Put $\beta=(1+\Lambda)e+\Lambda d_0$.
The lower endpoint is within $\beta$ of
$\min_s\min_{p,t}\{t:t\ge p^\top W b_{sv}\ \forall v\}$.
For the upper endpoint take one feasible $p$ per nonempty cell of
$\ell_1$ diameter $h$ in $W^\top p$ and maximize
$\min_s\max_v p^\top W b_{sv}$ over those representatives.
If the result is $u$, then $u-\beta\le U\le u+\beta+Hh$.
For one task, maximizing $t$ subject to $t\le p^\top W b_{s0}$ for
all $s$ needs no grid and has error at most $\beta$.
\end{cor}
\begin{proof}
The pointwise cost defect is at most $\beta$ by the theorem and
$\norm{W^\top p}_1\le\Lambda$. All minima and maxima preserve this
bound. The approximate value is $H$-Lipschitz in the projected
coordinates. A grid of side $h/r$ in $[-\Lambda,\Lambda]^r$ uses at
most $\max(1,\lceil2r\Lambda/h\rceil)^r$ cells. Feasibility and witness
selection use the original law constraints. The one-task formula is
the hypograph of a minimum of affine functions.
\end{proof}

\subsection{An effective rank from local power series}
\label{sec:chart}
Partition the cases into $J$ charts of at most $s$ real coordinates
$u\in[-1,1]^s$. A chart can use local time, pose and pixel coordinates.
For video it could be a low-dimensional family of embedding perturbations.
The chart count and dimension are charged. No dimension reduction of
an arbitrary video collection is implicit.

\begin{lemma}[A common polynomial space]\label{lem:chart}
On each chart suppose the loss is within $\eta$ of
$\sum_{j=1}^b c_j(x) f_{avj}(u(x))$, where the multipliers are shared
across protocols and tasks and $\sum_j|c_j(x)|\le C$.
Suppose each $f$ extends holomorphically to a neighborhood of the
closed complex polydisc of radius $R>1$ about zero with modulus
at most $H_0$. Then one may use
\[
 r\le J b \binom{s+k}{s},\qquad
 e\le\eta+\frac{C H_0 R^{-k}}{R-1},\qquad k\ge0 .
\]
\end{lemma}
\begin{proof}
For fixed real $u$ consider the one-variable map $t\mapsto f(tu)$.
Its coefficient of degree $l$ is a homogeneous polynomial in $u$ of
degree $l$, bounded at this $u$ by $H_0R^{-l}$ by Cauchy's formula.
Summing the tail gives the estimate. Use all monomials through total
degree $k$, multiplied by the $c_j$ and the chart indicators.
\end{proof}

At fixed $s,J,b,R$ and $\eta=0$, the normalized squared singular tail
therefore decays at least as fast as $C_1\exp(-C_2 r^{1/s})$ for positive
constants. This uses standard analytic approximation ideas
\cite{cohenwidth,glau}. The model-specific work is to certify a common
radius and amplitude. In particular a radius shrinking with the number
of primitives or tokens could erase the gain.

\lead{Irregular targets.}
For RGB use $1,y_1,y_2,y_3,\norm y^2/3$. Their coefficients are
$\sum_j C_j^2/3$, $-2C_j/3$ and $1$ for predicted channels $C_j$.
For log loss use the log partition function and the negative logits,
with multipliers one and target probabilities. Include all target
fields across tasks or a basis for them if targets differ. Their number
counts in $b$. Squares in complex extensions use no conjugation.

\subsection{Gaussian geometry without a factor for depth complexity}
Use perspective projection $\pi(X,Y,Z)=(X/Z,Y/Z)$ in normalized camera
coordinates and $S=D\pi\,\Sigma\,D\pi^\top$ for a camera-space
covariance, with any specified footprint floor added to $S$. For
displacement $v$, write $g=v^\top S^{-1}v/2$ and $\alpha=o\exp(-g)$.
This is a projected Gaussian model as in \cite{kerbl}. Fix the order
within a chart for each protocol for now.

\begin{prop}[A transmittance bound on a complex chart]\label{prop:complexgs}
Let the real center opacities be $a_i\in[0,1]$. Throughout the polydisc
suppose the analytic opacities obey $|\alpha_i-a_i|\le\theta a_i$
for some $\theta<1$ and analytic colors and background have channel
modulus at most $C_0$. Each composited channel has modulus at most
$C_0(1+\theta)/(1-\theta)$, independent of the number and order of layers.
\end{prop}
\begin{proof}
Set $b_i=(1-\theta)a_i$. Then $|1-\alpha_i|\le1-b_i$ and
$|\alpha_i|\le b_i(1+\theta)/(1-\theta)$. The real first-hit
weights $b_i\prod_{j<i}(1-b_j)$ plus the background weight sum to one.
Apply the triangle inequality once to the entire composite.
\end{proof}

\lead{Computing the radius.}
Let $\lambda=\lambda_{\min}(S_0)>0$, $V=\norm{v_0}$, and bound
$\norm{S-S_0}\le d<\lambda$, $\norm{v-v_0}\le t$ throughout the
complex chart, with operator norm on matrices. The inverse identity
and the geometric series give
\[
 |g-g_0|\le G=
 \frac{2Vt+t^2}{2(\lambda-d)}
 +\frac{V^2d}{2\lambda(\lambda-d)}.
\]
If $|o/o_0-1|\le b_o$ then $(1+b_o)e^G-1$ is a valid $\theta$
whenever it is below one. A zero center requires identically zero
opacity here. Bounds on $\pi,D\pi$ follow by expanding products and
using $|1/Z-1/Z_0|\le d_Z/(Z_0(Z_0-d_Z))$ when
$|Z-Z_0|\le d_Z<Z_0$. Finite trajectory polynomials can be bounded
by summing absolute nonconstant coefficients times the corresponding
radius powers. Thus a radius test uses individual geometry, with no
joint enumeration for independent local options. Shared continuous
choices require uniform envelopes.

\lead{Real order changes.}
At a different time or view, compare the true order with the frozen
one using the same independent opacity trials for each layer. If the
first successes differ, some inverted pair must both succeed and every
layer preceding both in both orders must fail. Consequently the channel
error for real colors in $[0,1]$ is at most
\[
 \min\left(1,\sum_{\{i,j\}\ {\rm inverted}}
 \alpha_i\alpha_j\norm{c_i-c_j}_\infty
 \prod_{l\in P_{ij}}(1-\alpha_l)\right),
\]
where $P_{ij}$ may contain any subset of these common predecessors.
Indeed sum over possible pairs of distinct winners, bounding each event
by the indicated necessary conditions. Use upper opacity bounds on the
pair and lower bounds on guaranteed predecessors, and include all possible
inversions if their order is uncertain. Twice the resulting bound is a
valid squared-loss charge in $\eta$. A hard crossing with large visible
mass may require separate charts \cite{stopthepop}. Evaluation at the
selected cases can always use their true sorts.

\begin{theorem}[Several depth orders in one search]\label{thm:runs}
At each selected ray sort the union of all candidate layers, with a
deterministic tie rule consistent under restriction. An action fixes a
group of candidates as active or transparent, with all their attributes
known when fixed. Process groups in a common decision order. Let $f$ be
the maximum total number of contiguous runs of processed positions over
all lists at a stage, including intermediate insertions, and $N$ the
largest list size. For $0<\delta\le1$, at most
\[
              (\lceil1/\delta\rceil+1)^{4f}
\]
records per legality state suffice for a channel error at most $N\delta$.
Use $d_0=2N\delta$ for mean squared loss, plus any table evaluation errors.
\end{theorem}
\begin{proof}
A run acts on a suffix color by $x\mapsto c+Tx$ with $c\ge0$,
$T\ge0$ and $c_j+T\le1$. Compose adjacent maps as soon as positions
join, including the newly inserted map. Round $c_j,T$ to the nearest multiple of $1/\lceil1/\delta\rceil$
with ties down. Complementary entries with sum at most one still
sum to at most one, by monotonicity and the tie rule. The map changes
by at most $\delta$ uniformly on the unit cube. Composition on either
side by another admissible map does not increase this distance.

Inductively the error for each run is bounded by its length times
$\delta$, since joining two runs adds their errors and one rounding.
Run locations are determined by the processing schedule. In particular
transparent candidates must count as processed too. Merge equal
lattice tuples with identical legality states, retaining a witness.
The bound compares each original path with its rounded record, so it
continues to hold after merging.
\end{proof}

This bound allows changing geometry and depth if each listed alternative
has its own position in the union. A split can activate several entries.
A global camera or shared deformation must be fixed first or carried in
the state. Fewer records may suffice after discarding uniformly negligible
layers by Proposition~\ref{prop:localcuts}. A single common depth order
costs at most one prefix per ray when groups are contiguous and ordered.
A second view can fragment that prefix into many runs. The quantity $f$
is computed by scanning the lists, without guessing any law or colors.

\subsection{A transformer chart that charges residual paths}
\label{sec:analytichead}
For a fixed mask take center scores $s_i^0$ and center values $v_i^0$
with $\norm{v_i^0}_\infty\le V$. Suppose the analytic extensions on the
polydisc have $|s_i-s_i^0|\le a$ and
$\norm{v_i-v_i^0}_\infty\le b$ uniformly over keys. Put $u=e^a-1$.

\begin{lemma}[Attention and residual radii]\label{lem:analytichead}
If $u<1$ the complex softmax denominator is nonzero and the change
of a head in maximum norm is at most
\[
               \frac{(1+u)b+2Vu}{1-u}.
\]
The bound is independent of prefix length. For residual addition add
the input deviation. A fixed affine operator multiplies deviations by
its induced norm, with the same matrix charged at every use.
\end{lemma}
\begin{proof}
Divide numerator and denominator by the positive center denominator.
The new denominator differs from one by at most $u$. Writing the
numerator as the center numerator plus a perturbation bounds the latter
by $(1+u)b+Vu$. Subtraction of the center quotient costs another $Vu$
before division. Residual and affine rules follow by triangle inequality.
\end{proof}

\lead{How to check a block.}
For a scaled dot product in width $d$, queries and keys with center
maximum norms $Q,K$ and deviations $q,k$ give
$a\le\sqrt d(Qk+Kq+qk)$. For RMS normalization put
$S_0=\epsilon+\sum_j(x_j^0)^2/d$.
A maximum coordinate deviation $t$ gives
$|S-S_0|\le D=2\norm{x^0}_\infty t+t^2$.
If $D<S_0$, the inverse square root series converges and the change
in $x/\sqrt S$ is at most
\[
  t/\sqrt{S_0-D}
  +\norm{x^0}_\infty\big((S_0-D)^{-1/2}-S_0^{-1/2}\big).
\]
Apply the gain afterwards. This follows by taking absolute values in
the binomial series. Centering for layer normalization is another
linear map. For a sigmoid with real center, write it as a two-way
softmax with values one and zero. This also handles a SiLU gate by
multiplication. For a final log partition with logit deviation $a$,
the analytic logarithm changes by at most $-\log(1-u)$ for $u<1$,
by its convergent series. These operations give $H_0$ in
Lemma~\ref{lem:chart} from bounded centers and deviations.

The test requires shared chart coordinates for the inputs, not a
shared prefix of the hidden states. Distinct masks or discrete labels
can be handled by separate charts or fixed multipliers. A discontinuity
in token selection inside a chart needs its own bound. Residual links
can amplify deviations with depth. Small scores in one recorded pass
do not bound all legal histories.

\subsection{A finite search through dense causal attention}
The next construction avoids putting every previous key in a decision
bag. It applies to causal prefix attention using the same fixed
projections at every position. A position-dependent transform can be
applied before storing a key. For one head write the score as
$\beta q^\top k$ with $q,k\in[-1,1]^d$, $A=d|\beta|$ and
$\norm v_\infty\le V$ in value width $b$. Scaling can absorb bounded
norms. Empty prefixes require a prescribed special rule. The construction
uses polynomial features and prefix sums as in \cite{linearattn,alman}.
The issue here is uniform error across merged decision histories.

\begin{theorem}[Prefix records with a length-independent defect]\label{thm:prefix}
For degree $p$ use $D=\binom{d+p}{p}(b+1)$ scalar accumulators per
head and selected sequence. At each position append to the sums the
coordinates
\[
                 k^\alpha(1,v),\qquad |\alpha|\le p ,
\]
each rounded to the nearest multiple of $\lambda>0$. At length at
most $n$ each accumulator has at most
$1+2n\lceil\max(1,V)/\lambda\rceil$ possible values. Define
\[
 E=e^A A^{p+1}/(p+1)!,\qquad
 F=E+e^A\lambda/2,\qquad G=VE+e^A\lambda/2 .
\]
If $F<e^{-A}$, then on identical input histories the approximate
head differs from exact attention by at most
\[
                       b_*=\frac{G+VF}{e^{-A}-F}
\]
in maximum norm at every step, independently of $n$.
\end{theorem}
\begin{proof}
At query time weight the sums by $\beta^{|\alpha|}q^\alpha/\alpha!$.
By the multinomial formula this evaluates the truncated exponential
in each score. The coefficient absolute sum is at most $e^A$.
Taylor's remainder per score is at most $E$. Divide both accumulated
numerator and denominator by prefix length for the analysis.
The resulting errors are at most $G,F$ respectively, including all
roundings. The true average denominator is at least $e^{-A}$ and the
true quotient has norm at most $V$. Subtract the two quotients and
use the denominator lower bound. The count follows by summing
integer multiples without another rounding.
\end{proof}

\lead{Passing through multiple layers.}
For each layer use certified ranges containing both exact and approximate
histories. If the maximum error at its input over all positions is $t$,
and query, key and value maps have maximum-norm Lipschitz constants
$L_q,L_k,L_v$, the exact head changes by at most
\[
              \big[L_v+2VA(L_q+L_k)\big]t .
\]
Indeed the score change is at most $A(L_q+L_k)t$, and along the line
between score vectors the sum of absolute weight derivatives is at most
twice the maximum score speed. Compare exact attention on the two
histories, then apply the theorem to the approximate history. This
order avoids treating the rounding map as differentiable.

For a block with identity skip, multihead output projection $O$ and
a subsequent tokenwise map of Lipschitz constant $L$, the next error is
at most
\[
 t'=L\left(t+\norm O_\infty
     \max_{\rm heads}\{b_*+[L_v+2VA(L_q+L_k)]t\}\right).
\]
Here $\norm O_\infty$ is the induced maximum norm. Pre-normalization
is included in the input maps. A residual feed-forward sublayer has
$L\le1+L_{\rm branch}$. Apply the output head bound and
Proposition~\ref{prop:localcuts} to obtain $d_0$ for a final scored
token. For a mean of prefix losses store the running sum of rounded
losses too, charging their mesh error. Generated tokens must be recorded
if they influence future choices outside the summaries.

\lead{Why merging is legal.}
Store all layers' accumulators and the discrete state of the allowed
choices. Given the next input and position, compute its layers in order
and append each key and value at its own layer. Histories with the same
records have identical approximate continuations. Prefix counts,
positions, any persistent parameter choice and all data needed for
legality must be known or carried. This covers fixed shared weights and
a finite set of tied alternatives selected once. Allowing each occurrence
to choose new weights would enlarge the feasible family. Bidirectional
video encoders require a separate certificate or fixed candidate features.

\begin{cor}[A conditional polynomial search]\label{cor:intrinsicsearch}
For the finite models above, fix the number of selected evaluations
(including any distinct task computations), and assume polynomially many
legal transitions and states before adding the records. For Gaussian
lists with bounded total run count, the search is polynomial in list
size and inverse channel tolerance. For causal attention with bounded
total accumulator dimension and polynomially bounded lattice ranges,
the search is polynomial in sequence length and those ranges.
Corollary~\ref{cor:terminalcases} gives both endpoints to the indicated
accuracy. Continuous legal nets add the one-sided term of
Corollary~\ref{cor:sparsecost}.
\end{cor}
\begin{proof}
Multiply the displayed per-record counts over all evaluations and
layers. Extend each current record once per legal transition, merging
equal results. At fixed projected dimension the law grid and the
terminal programs have polynomial size. For a bit complexity claim use
rational tables, or certified arithmetic with rounding errors charged.
\end{proof}
Even for fixed architecture the polynomial degree can grow with requested
precision. These claims supply no uniform fully polynomial scheme.

\subsection{A geometric obstruction at a known law}
\label{sec:modelhard}
Hard discrete prompts already have computational hardness results
\cite{hardprompt}. Here we fix the projection rules and isolate the
role of a binary choice reused across different views or queries.

\begin{theorem}[Two realizations of a cut]\label{thm:modelhard}
In the projected pinhole model above, even static isotropic splats with
fixed opacity and binary shared colors suffice to encode maximum cut
in the mean squared loss. The same holds for a dense softmax readout
with four-dimensional keys and a choice of one of two values per
position under binary log loss. In either family approximation to
inverse-polynomial additive error is NP-hard. There is one known law
and one averaged objective.
\end{theorem}
\begin{proof}
Let a simple graph have $n\ge2$ vertices and $m\ge1$ edges. Place
centers $P_i=(i,i^2,0)$, $1\le i\le n$. For each edge $i<j$ use a
central ray along $P_j-P_i$ with the camera $4n^2$ units behind $P_i$
along that direction. Every center has positive depth. The two incident
centers project to zero. Every other center is at perpendicular distance
\[
 \frac{|(k-i)(k-j)|}{\sqrt{1+(i+j)^2}}\ge1/(3n)
\]
from the line. Its transverse-to-depth ratio is at most one by the
camera distance. In camera coordinates $(X,Y,Z)$ put $u=(X,Y)/Z$.
For isotropic covariance $\sigma^2 I$ the projected covariance is
$\sigma^2(I+uu^\top)/Z^2$. The central exponent is
$\mathrm{dist}^2/(2\sigma^2(1+\norm u^2))$.
Choose $\sigma=1/(100 n^2)$, peak opacity $1/2$ and no footprint
floor. Algebraic unit camera axes suffice. The sum of off-edge opacities
is below $1/(1000m)$, since it is at most $n e^{-100n^2}$ and $m<n^2$.

Use black background, vertex colors $a_i\in\{0,1\}$ replicated across
channels and target $3/8$. Keeping just the two incident splats gives
$C=a_i/2+a_j/4$. A cut edge costs $1/64$ and an uncut edge $9/64$.
For a cut of size $c$ the ideal mean is $9/64-c/(8m)$.
By Proposition~\ref{prop:localcuts} the full mean differs by at most
$2/(1000m)$ uniformly in the coloring. Thus accuracy $1/(100m)$
recovers the maximum cut size by rounding. This uses one fixed scene
across all views. No per-ray change in a vertex color is allowed.

For the second realization use values $a_t\in\{-1,1\}$ with fixed keys
$(t,t^2,t^3,t^4)$. For edge $ij$ choose a query giving scores
\[
                      -B(t-i)^2(t-j)^2
\]
up to a shared additive constant, by expanding the polynomial. Absorb
any fixed attention scale into the query. All keys remain visible.
With $B=100n$ the discarded mass outside the incident pair is at
most $n e^{-B}/2$. The output logit differs from $(a_i+a_j)/2$ by
at most $n e^{-B}$. Use the fair binary target, so the loss is
$\log 2+\log\cosh(x/2)$ at logit $x$, with derivative bounded by one.
The ideal mean is $\log 2+(1-c/m)\log\cosh(1/2)$.
Since $\log\cosh(1/2)>1/10$, the same accuracy suffices.
The scores use polynomial bit length, and the fixed logarithms can
be evaluated with ample inverse-polynomial precision. The query can
be a readout over a video memory with a zero residual in its output
coordinate. This proves the two reductions.
\end{proof}

\lead{Why low-dimensional keys cannot guarantee low law rank.}
Use $n$ a power of two. Let case $i$ query a single position by the
quadratic score $-B(t-i)^2$, and let the value sequences be the rows
of a Walsh sign matrix $H$. With deterministic positive target the
ideal loss matrix is $c\mathbf1\mathbf1^\top-H/2$ for a constant $c$.
The actual entry error is at most $\epsilon=2n e^{-B}$.
Any rank-$r$ matrix approximating these losses to uniform error $\delta$
would approximate $H$ with rank at most $r+1$ and Frobenius error
at most $2n(\delta+\epsilon)$. Since $HH^\top=nI$,
\[
                  r+1\ge n\big(1-4(\delta+\epsilon)^2\big).
\]
Subtracting a reference row costs at most one more rank. With opposite
labels the ideal task difference is the logit up to sign,
giving the same obstruction for task contrasts. A Gaussian version
uses one ray per vertex parallel to the third coordinate axis through
that vertex, the same small isotropic covariance, black background and
target zero. Binary colors $(1+H_{ai})/2$ give ideal squared losses
$(1+H_{ai})/8$, with arbitrarily small leakage by shrinking the scale.
The same rank argument applies with factor eight in place of two.
These are obstructions to uniform linear compression. Hardness of
optimization itself follows separately from the cut reductions.

\clearpage
\sect{Finite checks}{Finite checks of the computation bounds}
\label{sec:checks}
\subsection{Two reproducible calculations}\label{sec:sparseexamples}
Use $n$ even, $a_i\in\{0,1\}$ for $0\le i<n$, exactly $n/2$ ones,
and $a_{-1}=0$. Each decision enters neighboring tables. Track the last
bit, the count and the exact sum of task differences. Both tests minimize
the worse of two mean losses. They are synthetic checks on the specified
interfaces, with no trained checkpoint.

\lead{Two overlapping Gaussian layers.}
At ray $i$ the two projected opacities are $(1+a_i)/4$ and
$(1+a_{i-1})/4$, obtainable at distances one and zero for
a projected footprint with variance $1/(2\ln 2)$ and peak opacity $1/4$. The front color alternates between
$1/4$ and $3/4$, starting with $1/4$. The second color is its complement,
over gray $1/2$. Write $c_i$ for the composite. A binary target in task
$v=0,1$ has mean $(1+2v)/8+p/2$, with one common unknown $p\in[0,1]$.
Its expected squared error is
\[
 c_i^2+(1-2c_i)((1+2v)/8+p/2).
\]
The task difference is independent of $p$, so $M_U=0$. Each protocol's
worst loss is affine in $p$. The minimum is concave. Its minimum is at
an endpoint, while its maximum can be interior. To certify the latter,
start with minimizing lines from the two ends, maximize their lower
envelope and ask the tree for a cheaper line there. Add any violated
line. Equality closes the bound, since the restricted envelope is an
upper bound. This implementation can require many cuts in general.
The explicit upper program of Theorem~\ref{thm:sparseprogram} avoids
that dependence.

\lead{A residual video head.}
A query mixes values $2a_i-1,2a_{i-1}-1,2a_{(i+3)\bmod n}-1$ with
unnormalized weights $3,1,1/256$. Add $(-1)^i/4$ to obtain a binary
logit. The reference label in task zero is $i\bmod 2$ and task one
uses its complement. Drop the last input only in the local surrogate.
Its mass is $1/1025$. Binary log loss has derivative of magnitude
at most one in this scalar logit. Thus the optimal full loss differs
from the local optimum by at most $2/1025$. The two task losses at
a position differ by a signed logit, a multiple of $1/4$ after pruning.
The exact sum record count grows linearly for both examples since the
differences use fixed bounded lattices.

\lead{Results at forty positions.}
There are $\binom{40}{20}=137{,}846{,}528{,}820$ legal protocols in each
test. The program does not list them. The following counts measure
reachable records, including legality states, and candidate extensions
in one scalar pass. They exclude the work of finding the law.

\begin{center}
\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Problem & Peak records & Extensions & Result\\
\midrule
Gaussian & 1,979 & 64,128 & $L=245/1024,\ U=41339/163840$\\
Video & 294 & 11,442 & $0.71862083\le E^*\le0.72252328$\\
\bottomrule
\end{tabular}
\end{center}

The Gaussian interval is the exact variation across possible laws.
Its upper endpoint occurs at $p=1/2$. Five distinct supporting lines
suffice for the calculation. The video interval encloses one optimum at
a known law. Its width pays for the distant token and numerical rounding.
In particular the two intervals measure different sources of uncertainty.

\lead{Independent small checks.}
At eight positions the script examines all 70 protocols. A separate
back-to-front renderer evaluates both binary outcomes directly. Taking
all pairwise line intersections and the two endpoints gives 598 candidate
law values and recovers $[245/1024,8299/32768]$. Rounding local differences
to multiples of $1/32$ before averaging is checked at 17 laws against
a $1/64$ error budget. Direct full and local attention enumeration gives
approximately $0.738478$ and $0.738171$ nats. The large local video
calculation uses correctly rounded 50-digit decimal exponentials and
logarithms on logits in $[-5/4,5/4]$, followed by rounding the softplus
to 15 decimal places. A $10^{-15}$ allowance covers all three operations
per mean loss. Everything after table construction uses rational sums.

\lead{A separate spectral check.}
Take orthonormal Walsh rows $h_i$ in dimension four, equal weights and
two local choices. Set $g_{iav}=a\,2^{-2i}h_i+v\,2^{i-6}h_{3-i}$
for $i=0,\ldots,3$ and binary $a,v$. At reference choice zero,
$M_L$ has singular values $(1,1/4,1/16,1/64)/\sqrt2$ and $M_U$ has
$(1/8,1/16,1/32,1/64)/\sqrt2$. With two directions retained, direct
enumeration over the vertices of $[-1/2,1/2]^4$, all choices and both
tasks gives worst omitted changes $1/64$ and $1/128$ relative to the
center. These test the residual bounds separately from the two chain
calculations, which use exact lattice records.

\lead{Checking both endpoint programs.}
A second script varies two unknown probabilities and both task slopes.
For three four-decision instances it compares all six legal choices and
all 64 worst-task selectors with the compressed tree programs on four
cells per endpoint. Over 24 cell calculations, optimizing each rounded
surrogate directly agrees with its tree calculation to $10^{-8}$.
The six endpoint discrepancies from the original problems are at most
$0.03565$. Computing the joint defect at vertices reduces the largest
of the six error budgets from $0.18272$ to below $0.08790$.
This last check uses floating-point linear programming.

\subsection{How much compression occurs in small examples?}
\label{sec:intrinsictests}
The checks separate loss interpolation, search through different orders,
prefix rounding and computational hardness. The reported decimal
comparisons are numerical checks, not interval arithmetic.

\lead{Moving splats.}
For $i=0,\ldots,9$ take orthographic unit footprints with lateral
displacements $(-1)^i(1+(i\bmod3))/12+((i\bmod3)-1)t/32$.
Use peak opacity $3/8$, black background, five unit colors and five
zeros, and squared loss to $0.4$. On $|t|\le8$ the change in the
Gaussian exponent is at most $3/32$. Proposition~\ref{prop:complexgs}
gives $\theta=e^{3/32}-1$. With degree four and
$H_0=((1+\theta)/(1-\theta)+0.4)^2$, five of 33 equally spaced
times in $[-1,1]$ give $\Lambda<2.09$. The predicted loss error is
below $0.000283$ for every law. Across all 252 choices the largest
observed error was below $5\cdot10^{-11}$. The analytic estimate is
conservative.

\lead{Three orders.}
A separate rational test uses the forward order, its reverse and the
interleaving $0,5,1,6,2,7,3,8,4,9$. The maximum total run
count is seven. On a mesh of $1/128$, the worst pixel error against
direct back-to-front compositing is $3583/131072<10/128$. There are
244 terminal records for 252 paths. The inversion bound is checked
separately on all 120 orders of five layers using rational arithmetic.

\lead{Two causal layers.}
Ten balanced signs feed two layers with scores $qk/4$, with queries,
keys and values all equal to the incoming scalar. Each layer averages
its head with the residual and clips to $[-1,1]$. Degree three and
mesh $1/128$ give a two-layer logit allowance $125/6862$, using
$e^{1/4}<4/3$. The maximum discrepancy against dense masked attention
over all 252 inputs is below $0.00106$. All 252 terminal records
remain distinct when the last logit is included. A valid error
certificate does not guarantee useful merging on a given input.

\lead{Checking the cut encodings.}
The script constructs the camera matrices, projects the full covariance
and scores all keys by dot products. On a seven-vertex graph with 16
edges it tests all 128 assignments. Both models recover the maximum cut
of 12 edges. With the sharp scales some exponentials underflow in double
precision. The proof bounds them analytically. A second test widens
the splats and reduces score separation to measure nonzero leakage.

\lead{A longer example with an independent optimum.}
Use the four keys $-1,-1/2,1/2,1$ ten times each. Choose twenty
positive and twenty negative values. For each of 41 equally spaced
queries $q$ in $[-1,1]$, use the full memory with scores $qk/4$.
Take the attention output as a binary logit with positive reference
label. Minimize mean log loss in nats. The choices are shared across
all queries. Since keys and values are independent of the query,
one terminal summary suffices for all of them.

\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Value\\
\midrule
Legal sign assignments & $137{,}846{,}528{,}820$\\
Peak records including the count & $3{,}951$\\
Terminal records & $891$\\
Degree-three optimum & $0.691124925$\\
Exact-softmax optimum (numerical evaluation) & $0.691116744$\\
\bottomrule
\end{tabular}
\end{center}

The first four moments of the signed keys distinguish the four signed
counts by Vandermonde invertibility. They are exactly representable
on the chosen mesh. Thus this example already compresses by repeated
keys. Truncating the exponential is unnecessary here and serves as
a check of the prefix certificate. With no rounding charge,
Theorem~\ref{thm:prefix} gives a logit error at most $2/3455$.
The largest observed error across queries and records was below
$0.000075$. The optimum changes by less than $0.000009$.

One can solve the original problem directly. Pair $q$ with $-q$.
Their denominators coincide. By convexity the mean of their losses
is at least the loss at their mean logit. For fixed $|q|$, this
mean logit is a positive multiple of
$\sum_t a_t\cosh(qk_t/4)$, maximized by placing every positive sign
on a key of magnitude one. That choice also makes both logits equal.
Since positive-label loss decreases with the logit, it attains the
bound for every pair simultaneously. The zero query is constant.

\lead{Scope.}
The search counts are for these specified synthetic systems. Real
trajectories may require many order regions. A large causal stack
can require many accumulators, and a few high-gain histories may
dominate a uniform bound. The model tests identify what to measure
before transferring a certificate to a trained system.

\clearpage
\sect{Scalar outputs near full order}{When the missing slots matter}
\label{sec:scalar}
Write $m=d-r$. Let $A_{d,r}$ be the supremum of the absolute optimal
loss gap for real scalar pairs in Theorem~\ref{thm:diameter}, and
$C_{d,r}$ the supremum of the larger loss divided by the smaller over
pairs with positive losses. Both optimizations allow all finite dimensions
and common observation ranks. The distinction between one and two missing
slots is exact.

\subsection{One missing slot fixes the entire optimal curve}
\begin{theorem}[Scalar rigidity]\label{thm:rigidity}
For $d\ge2$, equality of $R_{d-1}$ implies equality of the two optimal
losses at every rank. Thus $A_{d,d-1}=0$ and $C_{d,d-1}=1$.
\end{theorem}
\begin{proof}
Equality of row Grams gives an orthogonal map $U$ on the last slot
taking $T$ to $T'$ by extending the isometry of their row spans.
By symmetry $U_iT=T'$ for every slot $i$. This is the elementary
purification step behind the marginal problem \cite{feng}.
For $d=2$ the best retained energy is the sum of the largest $k$
eigenvalues of $R_1=T^2$. Projecting one slot bounds the energy above,
and eigenvectors of the symmetric matrix $T$ attain the bound.

For $d\ge3$, complexify and decompose into eigenspaces of $U$.
On a tensor product of eigenspaces the equations $(U_i-U_j)T=0$ force
all eigenvalues to coincide on any nonzero component. On each nonreal
eigenspace multiply by a $d$th root of its eigenvalue, choosing conjugate
roots on conjugate spaces. This defines a real orthogonal map there.
Use the identity on real eigenspaces. Applying this common rotation to
$T$ reduces the comparison to $L+N$ and $L-N$, where $N$ lives entirely
on the $-1$ space and $L$ entirely on its orthogonal complement.

\lead{Why real signs do not affect the optimum.}
For any $k$-plane diagonalize the compression of the projection onto the
first block. Its orthonormal basis has the form
$w_i=\sqrt{x_i}\,u_i+\sqrt{1-x_i}\,v_i$, $0\le x_i\le1$, with the
nonzero components orthonormal after normalization within their blocks.
Use zero vectors for missing components. For a tuple of $d$ indices,
allowing repetitions, put $a^2=\prod x_i$, $b^2=\prod(1-x_i)$ over
its occurrences, $s=\min x_i$, $t=1-\max x_i$. If the two block
coefficients on the corresponding tuples are $l,n$, then
\[
             (al\pm bn)^2\le s l^2+t n^2 .
\]
Indeed $a^2/s+b^2/t\le1$ by deleting a minimum and a maximum,
respectively, and bounding the remaining products by $x_j$ and $1-x_j$
at a common third occurrence. Use distinct extremal occurrences in a tie
and omit a zero denominator and its term. Apply Cauchy--Schwarz.

Draw one uniform threshold in $(0,1)$ and take $u_i$ when $x_i$ exceeds
it and $v_i$ otherwise. The right side is the expected squared coefficient
of this split plane, for either sign. Summing gives a split plane at
least as good as the original. The best split value ignores the sign.
\end{proof}

\clearpage
\subsection{From fixed local tests to freely optimized observations}
A local test on a real unit vector $z\in\bigotimes_{i=1}^d V_i$ is a
list of orthogonal projectors $P_i$ with loss
$b_z=1-\|(\bigotimes_i P_i)z\|^2$. Two vectors are matched if their
reduced matrices on every $r$-subset of parties agree. The parties can
have different dimensions. This intermediate problem has no symmetry
constraint and no minimization over subspaces.

\begin{theorem}[Reduction to local tests]\label{thm:localtest}
If $m\ge2$, the suprema defining $A_{d,r}$ and $C_{d,r}$ are unchanged
when optimal losses are replaced by the losses of a common local test on
two matched vectors. In fact every such pair of losses is a simultaneous
limit of scalar optimal losses.
\end{theorem}
\begin{proof}
A scalar pair is a matched pair by symmetry. Use the optimal plane of
the easier target in every slot. The smaller loss stays fixed and the
larger one can only increase.

Conversely, choose bases respecting the local tests. Label a basis symbol
as a pass or a failure. For each basis word introduce a uniform coherent
sum over $y\in[n]^d$, with amplitude $n^{-d/2}$. At party $i$ keep
the symbol, record all $y_j$ for $j\ne i$, and additionally record $y_i$
exactly when the symbol fails. Distinct pairs of words and labels give
orthogonal product vectors. This defines an isometry.

Tracing out at least two parties kills every cross term between distinct
$y$'s, since each label is visible in at least one traced party.
For fixed $y$ the encoding is a product of local isometries. The reduced
matrix is therefore the average of the original reduced matrix embedded
by the surviving local isometries. This proves matching, including all
off-diagonal entries.

Embed the parties as orthogonal groups in one space and replace each
product word by its normalized symmetrization. In a retained $r$-slot
matrix the different group subsets are orthogonal blocks, each the
isometric image of the corresponding reduction with weight
$1/\binom dr$. Indeed the traced group set fixes its complement, and all
orders are equally weighted. The resulting two scalar tensors match.

The pass space has dimension $K=n^{d-1}\sum_i\rank P_i$ and achieves
loss $b_z$. The failure block of the one-slot Gram has operator norm
at most $1/(dn^d)$. Each group has weight $1/d$, and its failure
block is a direct sum over all $n^d$ labels of copies of a positive
matrix of trace at most one, scaled by $n^{-d}$. Here $d\ge3$.

Enlarge any rank-$K$ plane by the pass space. Energy retained beyond
the all-pass component requires at least one slot in the added failure
space of rank at most $K$. Summing the $d$ one-slot bounds gives
\[
            b_z-\frac{\sum_i\rank P_i}{n}
                 \ \le\ \mathcal E_z(K)\ \le\ b_z .
\]
Both targets use the same $K$. Take limits, restricting ratios to
positive denominators. The trivial all-zero test can also be realized
with one unused pass coordinate.
\end{proof}

\clearpage
\subsection{Exactly half the slots}
\begin{theorem}[Scalar realization at the midpoint]\label{thm:midpoint}
For $d=2r\ge4$ the exact scalar constants are
$A_{d,r}=\Delta_{d,r}$ and $C_{d,r}=H_{d,r}$. The same sequence
approaches both, with unequal $(r+1)$-slot Grams.
\end{theorem}
\begin{proof}
Take the two rational laws from \hyperref[step:countlaw]{Step 1 on
p.~\pageref{step:countlaw}}. Only the discrete duality is used here.
Given the count, place its failures uniformly on the $d$ parties. Make
two disjoint equal-size lists of binary words by clearing denominators,
keeping repeated rows distinct. On every $r$-set $S$ the two lists have
identical projected multiplicities by the factorial moments. Choose an
involution $\pi_S$ exchanging lists and preserving the symbols on $S$.
Repeated rows prevent a direct superposition from giving the desired
reduced matrices. We refine the local alphabet.

\lead{A finite group with deletion maps.}
Let $X$ be the union of the lists and $I$ the set of $r$-subsets. In
$\prod_{J\subseteq I}\operatorname{Sym}(X)$ generate $G$ by involutions
$g_S$ whose $J$-component is $\pi_S$ if $S\in J$ and the identity
otherwise. Write $G_D=\langle g_S:S\in D\rangle$. The usual deletion
construction for retractable groups \cite{auinger} gives
\[
                 G_D\cap G_E=G_{D\cap E}.
\]
Indeed replacing component $J$ by component $J\cap D$ is a homomorphism
fixing $G_D$ and mapping $G_E$ onto $G_{D\cap E}$.

\lead{Coordinates and trace.}
Let $H_i=G_{\{S:i\in S\}}$. For each $(x,g)\in X\times G$ give
party $i$ the local symbol $(x,gH_i)$. Its binary flag is that of
row $xg$ at $i$, using the right action of the full component of $g$.
It is well defined because $H_i$ preserves this flag. On each side take
the uniform unit superposition of the tuples for which $xg$ belongs to
that list. Each row has $|G|$ preimages, so the flag laws are unchanged.

On any $r$ parties $D$ the observed tuple determines $x$ and the coset
of $\bigcap_{i\in D}H_i=\langle g_D\rangle$. Its two possible lifts
have opposite sides. Thus within one side even the traced $r$ parties
identify the whole word, removing all cross terms. On the retained
$r$ parties each tuple occurs once per side, with identical weights.
The vectors are unit and matched.

Test for zero flags locally. The losses are $1-\Delta_{d,r}$ and $1$.
Theorem~\ref{thm:localtest} applies because $r\ge2$. The symmetrized
failure count still has the original law, so the next factorial moment
separates the two tensors. The same count inequality gives the reverse bounds.
\end{proof}
The group can be extremely large. With fewer than $r$ traced parties,
the intersection can have several generators, so this argument does
not eliminate within-side coherences.

\clearpage
\subsection{The scale for a fixed number of missing slots}
\begin{theorem}[Fixed deficit]\label{thm:deficit}
Let $m=d-r\ge2$, $t=m-1$, $V_j=\sum_{i=0}^j\binom di$,
$a=\lfloor t/2\rfloor$, $b=t-a$. Then
\[
 2^{1-d}\sqrt{V_a V_b}\ \le A_{d,r}\le\Delta_{d,r}
 \le 2^{1-d}3^t\sqrt{V_t},\qquad
 A_{d,r}\le C_{d,r}-1\le\frac{\Delta_{d,r}}{1-\Delta_{d,r}}.
\]
For fixed $m\ge2$, both $A_{d,d-m}$ and $C_{d,d-m}-1$ are
$\Theta_m(2^{-d}d^{(m-1)/2})$ as $d$ grows.
\end{theorem}
\begin{proof}
Let $u,v$ be uniform unit superpositions on binary words of weights
at most $a$ and at least $d-b$, respectively. The two supports have
distance $d-t=r+1$, so the reductions of $(u\pm v)/\sqrt2$ agree
on every $r$ parties. Testing every bit on $(1,1)/\sqrt2$ gives
pass probabilities $(\sqrt{V_a}\pm\sqrt{V_b})^2/2^{d+1}$.
Apply Theorem~\ref{thm:localtest}. The ratio inequality follows from
the unit loss bound and Theorem~\ref{thm:diameter}.

For the upper estimate put the two optimal count laws uniformly on
layers of the binary cube and let $h$ be the difference of their densities
relative to the uniform measure. Its Fourier coefficients through order
$r$ vanish, since each pattern on at most $r$ bits has common probability.
Multiplication by full parity complements every character. Hence
$f(x)=(-1)^{\sum x_i}h(x)$ has degree at most $t$ and $\|f\|_1\le2$.
Orthonormality of the $V_t$ possible characters and Cauchy--Schwarz give
\[
   2^d\Delta_{d,r}=|f(0)|\le\sqrt{V_t}\|f\|_2
          \le 3^t\sqrt{V_t}\|f\|_1 .
\]
For completeness, the Bonami bound \cite{odonnell} follows by induction
on the bits. Write $f=g+(-1)^{x_d}q$. Averaging fourth powers and using
Cauchy--Schwarz gives $\|f\|_4^2\le\|g\|_4^2+3\|q\|_4^2$. The degrees
are at most $t,t-1$, so induction gives $\|f\|_4^2\le3^t\|f\|_2^2$,
starting with constants. Interpolate
$\|f\|_2^3\le\|f\|_1\|f\|_4^2$. Finally $V_j\sim d^j/j!$ for fixed $j$.
\end{proof}

\lead{First unresolved case.}
At $(d,r)=(5,3)$ one can improve the lower bound by biasing the test.
Take the fifth tensor power of $(\sqrt{3/5},\sqrt{2/5})$ and normalize its
restrictions to the same two balls to obtain $u,v$. Their original
squared masses are $L=243/3125$ and $R=272/3125$. Testing on the
same product gives $2\sqrt{LR}\le A_{5,3}\le1/5$ and
\[
  \frac{2-L-R+2\sqrt{LR}}{2-L-R-2\sqrt{LR}}
       \le C_{5,3}\le 5/4 .
\]
The grid optimum uses nodes $1,2,4,5$. For $r+2\le d<2r$ the
local-test reduction leaves a pure-state realization problem. Matching
classical flag probabilities alone does not settle it.

\clearpage
\subsection{A strict obstruction with two slots missing}
\begin{theorem}[The classical bound is too large at degree five]\label{thm:five}
For real scalar targets, $A_{5,3}\le199/1000<\Delta_{5,3}=1/5$.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:localtest}. Write $A,B$ for matched unit vectors,
$J$ for the sum of the five local failure projections, $p,q$ for its
laws, and $\delta=p_0-q_0\ge0$. The values $(9,1,-1,0,1,-1)$ on
$0,\ldots,5$ interpolate a cubic. Equal expectations give
\[
 s=1-5\delta=p_1+p_4+q_0+q_2+q_5+(p_3+q_3)/2 .
\]
Suppose $\delta\ge .199$, so $s\le .005$. Most of $B$ lies in
one residue class. Write $\Pi_j$ for total count $j$ modulo three,
$A_0=\Pi_0 A$, $\beta^2=\|(I-\Pi_1)B\|^2\le2s$.

\lead{Compatibility of different purifications.}
For each pair $D$, equality on its complement gives an orthogonal
$W_D$ acting on $D$ alone with $W_D B=A$. The vector $C=W_D^*B$
is independent of $D$. Indeed for disjoint $D,E$ it equals
$W_D^*W_E^*A=W_E^*W_D^*A=W_E^*B$, and the disjointness graph is
connected. Put $X_D=W_D^*A_0$. Let $V_E$ be the sum of the blocks
of $W_E$ lowering the local count modulo three by one. It is a
contraction since the blocks have orthogonal domains and ranges.
It also lowers the total count by one. Thus
$A_0-V_EB=(\Pi_0 W_E-V_E)(I-\Pi_1)B$ has norm at most $\sqrt2\beta$:
the two terms on this residual have orthogonal total residues.
For disjoint pairs this yields
$\|X_D-V_E C\|\le\sqrt2\beta$ by commutation.

Average over ordered disjoint pairs. For any vectors $Y_E$,
$\E\|X_D-Y_E\|^2\ge (5/9)\operatorname{Var}(X_D)$.
Indeed the best $Y_E$ is the neighbor average. The adjacency matrix
$M$ on the ten pairs satisfies $M^2=2I-M+\mathbf1\mathbf1^\top$
by counting common neighbors, so $M/3$ has norm at most $2/3$ on
centered functions. Apply this coordinatewise with $Y_E=V_E C$ to get
$\operatorname{Var}(X_D)\le18\beta^2/5$.

\lead{A test on the complementary triple.}
Let $g_D$ have values $(1,-2/3,-2/3,1)$ on its three-slot failure
count outside $D$. Uniform averaging gives
$h(J)=\E_D g_D=(J-1)(J-4)/4$ by counting triples. Also
$\E_D\|g_D B\|^2\le(2+\beta^2)/3$, since the mean square is $2/3$
on counts one and four, and at most one elsewhere. Hence
\[
\begin{aligned}
 p_0-p_3/2 &= \langle A_0,h(J)A\rangle
   =\E_D\langle X_D,g_D B\rangle\\
 &\le \sqrt{p_0+p_3}\,\|h(J)B\|
       +\sqrt{(18/5)\beta^2(2+\beta^2)/3}.
\end{aligned}
\]
Here $g_D$ commutes with $W_D$, and the last line separates the mean
of $X_D$ and applies Cauchy--Schwarz. Now $\|h(J)B\|^2\le s$ and
$p_0+p_3\le .2+3s$. The right side is below $.189$, while the left
is at least $.199-s\ge .194$, a contradiction.
\end{proof}
This argument uses a large additive gap to control $q_0$.
A large ratio alone does not give that control.

\clearpage
\sect{Compatibility across erasures}{One orbit for all missing sets}
\label{sec:orbit}
Theorem~\ref{thm:five} controlled a large absolute gap by assuming small
all-pass mass for one vector. We now retain the scale of the harder
loss, however small. Throughout this appendix use the local formulation
of Theorem~\ref{thm:localtest}, with $m=d-r\ge2$ and $d>2m$.

\subsection{A constraint shared by all degrees above half order}
\begin{theorem}[Common orbit and count matrices]\label{thm:orbit}
Given matched vectors $B,A$, there are unit vectors $X_t$ for all
integers $t$, with $X_0=B$, $X_1=A$, and orthogonal operators $W_D$
supported on each $m$-set $D$ such that
\[
                   W_D X_t=X_{t+1}\qquad\text{for every }D,t.
\]
All $X_t$ have identical reductions through order $r$. Write $p_t(j)$
for their failure count laws. Fix $0\le a\le d-2m$.
For arbitrary finite lists of left and right times, there exists a
positive semidefinite Gram matrix with one group of $m+1$ vectors
at each time on each side. Its block between left time $u$ and right
time $v$ has entries
\[
 G_{u+v}(i,j)=
 \frac{\binom{d-2m}{a}\binom mi\binom mj}
      {\binom d{a+i+j}}\ p_{u+v}(a+i+j)
 \qquad (0\le i,j\le m).
\]
Within a group the vectors are orthogonal, with squared norms given
by the row sums of $G_0$. Their sum is the same vector for every group.
\end{theorem}
\begin{proof}
Choose $W_D B=A$ by equality of complementary Grams. If every $W_D$
takes $X_{t-1}$ to $X_t$, then for disjoint $D,E$,
$W_D X_t=W_DW_E X_{t-1}=W_E X_t$. The disjointness graph is connected:
two sets differing in one position have a common disjoint neighbor,
and single replacements suffice. This gives the forward induction.
Use the inverses starting at $A$ for the backward induction. Each
complementary reduction is unchanged by the corresponding local map.

Fix disjoint $D,E$. Let $H$ project onto $a$ failures outside both
sets, and $P_{D,i}$ onto $i$ failures in $D$. Use the vectors
\[
 W_D^{-u}P_{D,i}W_D^u H B,\qquad
 W_E^{-v}P_{E,j}W_E^v H B .
\]
The two sides commute. Their inner product is the probability of the
three counts in $W_D^uW_E^v B=X_{u+v}$. Each group sums to $HB$.
Average the Grams over ordered disjoint pairs. Conditional on a fixed
pattern of failures, counting placements gives the displayed coefficient.
\end{proof}
This is a necessary matrix test, in the spirit of measurement moment
matrices \cite{npa}. A feasible matrix need not give local operators.

\clearpage
\subsection{A dimension-independent relative bound}
\begin{theorem}[A simultaneous five-slot bound]\label{thm:relativefive}
For $(d,r)=(5,3)$ and losses $e\le b$,
\[
                b-e\le \eta b,\qquad \eta=449/2500=0.1796 .
\]
Consequently $A_{5,3}\le0.1796$ and $C_{5,3}\le2500/2051$.
\end{theorem}
\begin{proof}
It suffices to take $B$ as the harder vector in a common local test.
Write $b=1-p_0(0)$ and $\delta=p_1(0)-p_0(0)$. Take $a=1$ in
Theorem~\ref{thm:orbit}, so the one remaining party must fail.
Use the times
\[
           L=(-1,0,1,2),\qquad R=(-2,-1,0,1,2).
\]
Let $M$ be the Gram of the common sum vector followed by the vectors
for counts $0,2$ at each time, left then right. These 19 vectors
retain the omitted count by subtraction. For a left and a right group
use the indicated submatrix of
\[
 G_t(i,j)=\binom2i\binom2j\,p_t(1+i+j)/\binom5{1+i+j}.
\]
For a group diagonal use the corresponding row sums of $G_0$.
For entries against the common sum use those same row sums for left
groups and the row sums of $G_{v-1}$ for a right group at time $v$
(sum over the first left group). The top left entry is the sum of all
entries of $G_0$. These conventions specify coefficients even before
imposing the moment equalities.

\lead{Integer certificate.}
The next page gives a symmetric matrix $Y$ and rows $c_t$ indexed
by $-3\le t\le4$. Put $S=10^7$. The certificate has $Y\succ0$ and
zero blocks between distinct groups on the same side. Thus
$\langle Y,M\rangle=\tr(YM)$ uses only the specified entries.
The rows $c_t$ sum to zero. Expand the following linear form:
\[
 S\left[p_0(0)-p_1(0)+\eta\sum_{j=1}^5p_0(j)\right]
 -\langle Y,M\rangle
 -\sum_{t=-3}^4\sum_{j=0}^5 p_t(j)\sum_{i=0}^3 c_{t,i}\binom ji .
\]
Every coefficient at $j=0$ is zero. For $j=1,\ldots,5$ all coefficients
are nonnegative, as checked below. The last sum vanishes by equality
of the first three factorial moments and normalization. Positivity
of the Gram pairing proves $S(\eta b-\delta)\ge0$.
\end{proof}

\lead{Why the conditioning matters.}
Each entry used from $M$ involves a positive count. The certificate
therefore scales with the failure mass even when most observations
pass every local test. No division by a possibly small $b$ is needed.

\clearpage
\subsection{An integer witness for Theorem~\ref{thm:relativefive}}
\label{sec:intwitness}
Index the common sum by $0$, followed by nine groups of size two in
the specified order. Set $Y_{00}=2121414$. Each line below gives the
two entries of row zero for one group followed by the upper triangle
of that group's diagonal block in row order.
\begingroup\footnotesize
\begin{verbatim}
 -1731584 -2022563  1587341  1811584  2127941
        0        0   371448  -581149  1111032
        0        0    73952   -79464   309925
        0        0    61852   -22187   180304
   -17384   -54780    70320    37901    72376
   -81446  -154314   137362   162702   318059
  -142195  -167796   249503   268618   383967
  -162754 -1295414   124265   240926  2342816
 -1299919   259778  1425315  -270548    78419
\end{verbatim}
\endgroup
The left-to-right block has eight rows and ten columns. Fill its
transpose, and set all remaining entries to zero.
\begingroup\footnotesize
\begin{verbatim}
    -4352    21864    -1849    31389     3371    19483    60593  1104076  1202392  -229585
   -13161    -4352     1501    15159    33931    49419   109887  1325098  1378526  -287604
    -8168    11717   -17521    19047  -115975  -119675   108535   656845  -363997    68695
   -24573   -25176   -32080   -53605   147506   215333  -119815 -1224284   682323  -132591
    -8497     7806   -55445   -39222    77705    76769   -23506    44323   -58957      322
    -2892   -18461    79063   152569  -151840  -255695    19870  -183613   138936   -35053
   -46151    -5191    41660    37266    -4630     5420   -21312    -6140   -21423    -5011
    40364    75346   -54602  -135178   -36364   -75929    27420   -45216    47856   -21423
\end{verbatim}
\endgroup
The rows of $c$ follow in increasing time order, with columns $0,1,2,3$.
\begingroup\footnotesize
\begin{verbatim}
        0     8693   -10435    17914
        0    36583   -40592    55166
        0    65935   -74996    80116
 10000000 -8628212  6640069 -3836100
-10000000  8319476 -6118987  3287845
        0   156851  -313706   313706
        0    32106   -64215    64215
        0     8568   -17138    17138
\end{verbatim}
\endgroup
\lead{Exact verification.}
Starting with $D=Y$, check $D_{11}>0$ at each step (one-based indexing)
and replace $D$ by the smaller matrix
$(D_{11}D_{ij}-D_{i1}D_{1j})_{i,j>1}$ divided by the previous pivot,
initially one. All 19 pivots are positive. This is positive rescaling
of successive Schur complements. For each $t,j$ substitute one unit
at that position and zero elsewhere into the linear form on the previous
page. Multiply the five positive-count coefficients per row by ten.
Their row minima, in order, are
\[
             14,\quad22,\quad18,\quad1488,\quad26,\quad22,\quad16,\quad12.
\]
The witness was found by adding separating eigenvectors to a linear
relaxation and rounding its dual. The checks require only integer
arithmetic and the table above.

\clearpage
\subsection{Conditioning on the excess slots}
\begin{theorem}[Transfer to higher degrees]\label{thm:window}
For $d>2m$, any uniform relative bound $\delta\le\eta b$ at $(2m+1,m+1)$
applies to each of the following pairs of unnormalized laws:
\[
       p'_i(j)=\frac{\binom{2m+1}j}{\binom d{l+j}}p_i(l+j),
       \qquad 0\le j\le2m+1,\qquad 0\le l\le d-2m-1 .
\]
Here $i=0,1$. Apply both orderings, using $b=\sum_{j>0}p'_0(j)$ and
$\delta=p'_1(0)-p'_0(0)$. In particular let $m=2$, $d=2h-1\ge5$,
$l=h-3$, $B_j=\binom dj$, $W=\max_{0\le j\le5}\binom5j/B_{l+j}$,
and $\tau=2500/449-5$. Then
\[
 \frac{b-e}{b}\le
 \left(\Delta_{d,d-2}^{-1}
       +\frac{3\tau}{h W+2\tau l/B_h}\right)^{-1}
 <\Delta_{d,d-2}\qquad(b>0)
\]
for the original harder and easier losses at the same rank. Both classical constants
are therefore strictly too large for odd $d\ge5$ with two slots missing.
\end{theorem}
\begin{proof}
Choose $d-2m-1$ parties and prescribe a pattern with $l$ failures.
Contract these parties against product basis vectors respecting that
pattern. The two remaining vectors have equal squared norms and
identical $(m+1)$-party reductions because at most $d-m$ parties are
involved. Apply the smaller bound after normalization, multiply by the
common mass, sum over basis vectors and average over placements of the
prescribed pattern. This gives the formula, also when some masses vanish.

For the odd case put $z_j=p_1(j)-p_0(j)$ and $\delta=z_0\ge0$.
Moment matching and the vanishing of the $d$th finite difference give
\[
 z_j=(-1)^j B_j[(1-j/h)\delta+(j/h)\gamma],
 \qquad \gamma=(-1)^h z_h/B_h .
\]
Indeed the nullspace has dimension two. Set
$\sigma_j=(-1)^j\operatorname{sign}(h-j)$ for $j>0$. Then
$\sum_{j>0}\sigma_j(-1)^j jB_j=0$ by symmetry of $\binom{d-1}{j-1}$.
The signed law with $\delta=1,\gamma=0$ has negative mass
$1/\Delta_{d,d-2}$: the signs minimize its absolute sum over $\gamma$
by the preceding cancellation, and normalization of its two parts
gives the extremal count laws by Step 1. Thus
\[
 S=b-\delta/\Delta_{d,d-2}
 =\tfrac12\sum_{j>0}(p_0(j)+p_1(j)-\sigma_j z_j).
\]
In the five-slot window swap the two sides for odd $l$. Its signs
at positive counts agree with the original signs after the swap.
Consequently $S'=b'-5\delta'\le WS$ and
$\delta'=(3\delta+l\gamma)/h$. Theorem~\ref{thm:relativefive} gives
$S'\ge\tau\delta'$. Substitute $|\gamma|\le2S/B_h$ and rearrange.
\end{proof}

\clearpage
\subsection{Lower bounds and what is still missing}
\begin{prop}[Optimizing the two amplitudes]\label{prop:biased}
Let $a+b=d-r-1$, $a,b\ge0$ integers and $m=d-r\ge2$.
For $0<x<1$ let $L,R$ be the probabilities of at most $a$ ones and
at least $d-b$ ones in $d$ independent bits of zero probability $x$.
Then
\[
 A_{d,r}\ge2\sqrt{LR},\qquad
 C_{d,r}\ge\frac{1+\xi}{1-\xi},\qquad
 \xi=\sqrt{\frac{LR}{(1-L)(1-R)}} .
\]
For $(5,3)$ this yields
\[
 0.1647859<A_{5,3}\le0.1796,\qquad
 1.19771<C_{5,3}\le2500/2051 .
\]
\end{prop}
\begin{proof}
Use the unit product vector $(\sqrt x,\sqrt{1-x})^{\otimes d}$.
Let $u,v$ be its normalized restrictions to the two sets and take
$\alpha u\pm\beta v$ for nonnegative amplitudes with
$\alpha^2+\beta^2=1$. Every $r$-party reduction agrees by distance.
Test each bit on the same local vector. The losses are
\[
        \alpha^2(1-L)+\beta^2(1-R)\mp2\alpha\beta\sqrt{LR}.
\]
The gap is maximized at equal amplitudes. The ratio increases with
the cross term divided by the mean loss, maximized when
$\alpha^2(1-L)=\beta^2(1-R)$ by the arithmetic-geometric mean
inequality. Since $L+R<1$, the denominator stays positive.
Apply Theorem~\ref{thm:localtest}.

For $a=0,b=1,d=5$ we have $L=x^5$ and $R=(1-x)^4(1+4x)$.
Differentiating $LR$ gives its interior maximum at
$x=(3+\sqrt{41})/16$. The rational choices $x=5877/10000$ for
the gap and $x=2891/5000$ for the ratio already give the displayed
strict lower bounds by squaring. The upper bounds follow from
Theorem~\ref{thm:relativefive}.
\end{proof}

\lead{Computable bounds for the remaining range.}
For any fixed finite lists in Theorem~\ref{thm:orbit}, take a probability
law on $0,\ldots,d$ for each required time, impose common factorial moments
through $r$, and add the indicated Gram constraints for every exterior
count. Theorem~\ref{thm:window} supplies additional linear inequalities
whenever a smaller relative certificate is known. Maximizing
$p_1(0)-p_0(0)$ bounds the additive gap. To test a relative bound
$\rho$, maximize $p_1(0)-p_0(0)-\rho(1-p_0(0))$. A nonpositive
maximum certifies it. These finite tests are semidefinite programs
with rational coefficients for rational inputs. Exact sign tests are
also possible by real quantifier elimination \cite{basu}.

The open step is to control simultaneous realization by one family
of local maps and one vector. The matrix relaxation allows independent
completions across exterior counts. No convergence to the exact
finite-dimensional optimum is assumed, even with longer time lists.

\clearpage
\sect{Realizing orbit data}{Which orbit matrices come from one tensor?}
\label{sec:realization}
We give a characterization in terms of local supports, solve the
two-dimensional local problem with two missing slots, and exhibit
finite count matrices that cannot come from any matched pair.
The local dimension is measured \emph{before} the scalar lift of
Theorem~\ref{thm:localtest}. That lift can substantially increase it.

\lead{What changes along the orbit?}
Each missing set has a local map advancing $X_t$ to $X_{t+1}$.
On the span of these vectors the maps agree. Think of a rotation
written in its eigenbasis. The component lengths stay fixed and
only their phases change. The point to prove is that each missing
set can identify the component using its own sites alone.

\subsection{A simultaneous spectral decomposition}
For a complex vector $z$ write $S_D(z)$ for the support of its reduction
on $D$, equivalently the span of its contractions against arbitrary
vectors on the complement. Use complexification for the spectral
analysis of real orthogonal maps.

\begin{theorem}[Support criterion and stationarity]\label{thm:supportorbit}
Let $m=d-r\ge2$ and $d>2m$. Two real unit vectors are matched
if and only if they have the form
\[
 B=\sum_\lambda z_\lambda,\qquad A=\sum_\lambda\lambda z_\lambda,
 \qquad |\lambda|=1,\quad z_{\bar\lambda}=\overline{z_\lambda},
\]
where the phases are distinct, the sum is finite and, for every $m$-set
$D$, the spaces $S_D(z_\lambda)$ are mutually orthogonal. The common
orbit may be taken as $X_t=\sum_\lambda\lambda^t z_\lambda$.

In the averaged Gram of Theorem~\ref{thm:orbit}, the block between
groups at times $u,v$ on the same side has the form $K_{u-v}$, with
$K_{-j}=K_j^\top$. Both sides use the same sequence at each exterior
count.
\end{theorem}
\begin{proof}
On the span of the common orbit all $W_D$ coincide, including their
inverses. Diagonalize this common orthogonal restriction over $\mathbb C$
and project $B$ to its eigenspaces. Conjugation pairs these projections.
Contraction on the complement of $D$ keeps each projection inside the
corresponding local eigenspace, proving orthogonality.

Conversely, on each $D$ multiply each support by its designated phase
and take the identity on the remaining space. This unitary commutes
with conjugation, hence is real orthogonal. It advances the orbit,
preserving the reduction on the complement. This gives every required
reduction and explicit local maps, even when the supports leave unused
directions.

For stationarity multiply both left vectors by $W_D^u$. The resulting
inner product is
\[
 \langle P_{D,i}H X_u,\ W_D^{u-v}P_{D,j}W_D^{v-u}H X_u\rangle .
\]
It uses only $D$ and the exterior of $D\cup E$, a total of $r$
parties. Their reduction is independent of $u$. Averaging over
ordered pairs identifies the two sides by exchange of $D,E$.
\end{proof}
The support description concerns actual vectors. Stationarity alone
is a necessary test on the smaller count matrices.

\clearpage
\subsection{Two levels per party and two missing parties}
\begin{lemma}[Orthogonal pair supports]\label{lem:binarysupport}
On $d\ge5$ two-dimensional parties, a family of nonzero complex
vectors whose supports are mutually orthogonal on every pair has
at most two members. For two members either one is a product or
both factor into a state on the same two parties and single-site
factors on the rest. In the latter case the single-site factors
are orthogonal at every remaining party.
\end{lemma}
\begin{proof}
Call a party mixed if its reduced rank is two. Suppose $u,v$ are
both nonproduct. If $u$ has rank one at $i$, pair it with any
mixed party $j$ of $u$. Its pair support is a line times the full
space. Thus $v$ has the orthogonal line at $i$. By symmetry the
mixed sets coincide.

Suppose three parties $1,2,3$ are mixed. Neither vector has rank one
on any pair of the three. Otherwise an entangled pure pair factors
out, giving rank four on a crossing pair, which excludes the other
vector. Orthogonality therefore forces rank two on every such pair
for both vectors.

Use the two-qubit subspace classification \cite{lamata}, recalled here.
View $S_{12}(u)$ as a pencil of two-by-two matrices. Its determinant
cannot vanish identically: two independent rank-one matrices spanning
only singular matrices share a factor, contradicting mixedness.
The binary quadratic determinant has two roots counted with multiplicity.
With distinct roots, the two product directions have independent
factors on both sides. In suitable local bases
$u=|00\rangle a+|11\rangle b$. Rank two on $13$ forces $a,b$
each to have rank one at $3$, since the two contributions have
independent first factors. Their third factors are independent.
In these bases each pair support contains $00,11$. Contracting $v$
with the corresponding bras on the three parties gives zero for every
binary triple, since two bits agree.

For a double root put its product direction at $00$. The other matrix
has zero $11$ entry by tangency, and both off-diagonal entries are
nonzero. Subtract its $00$ part and rescale. Thus
$u=|00\rangle a+(|01\rangle+|10\rangle)b$.
The $13$ support contains $|0\rangle\otimes S_3(b)$ and also a
vector with nonzero first-bit-one component. Hence $b=|0\rangle c$
at site three. Write $a=|0\rangle f+|1\rangle g$ there.
Modulo $00$, the $13$ contractions are the contractions of
$|01\rangle g+|10\rangle c$. Rank two forces $g$ proportional to
$c$, with nonzero multiplier by mixedness. Rescale the third basis
so $g=c$. Every pair support now contains $00$ and $01+10$.
The bras of these bases need only be independent. Applied to $v$,
two zeros give zero, and the three single-zero contractions have
pairwise sums zero, so all vanish. Only $111$ survives, contradicting
mixedness. This leaves exactly two mixed parties.

Finally, among three vectors either two are nonproduct or two are
products. In the former case they have opposite factors at $d-2$
sites, in the latter at least $d-1$ by pair orthogonality. On three
such sites any binary word agrees twice with one of them. A third
vector would vanish by contraction on those two sites.
\end{proof}

\clearpage
\subsection{Exact local optima and a real construction}
\begin{theorem}[Binary local dimensions]\label{thm:binaryopt}
Let $d\ge5$, $r=d-2$. Restrict the local tests of
Theorem~\ref{thm:localtest} to real dimensions at most two. Write
$L=x^d$, $R=(1-x)^{d-1}(1+(d-1)x)$ and
$\xi=\sqrt{LR/((1-L)(1-R))}$. The exact gap and ratio in that
class are, respectively,
\[
 \max_{0<x<1}2\sqrt{LR},\qquad
 \max_{0<x<1}\frac{1+\xi}{1-\xi}.
\]
For two spectral components with at least one product, allow arbitrary
local dimensions and any $m=d-r\ge2$ with $d>2m$. The same maxima
are exact with $R=\Pr\{\operatorname{Bin}(d,x)<m\}$.
\end{theorem}
\begin{proof}
Normalize the two components as $u,v$, with coefficients of magnitudes
$\alpha,\beta$ and $\alpha^2+\beta^2=1$. A single component gives
no gap. Let $P$ denote the product test and set
$U=\|Pu\|^2$, $V=\|Pv\|^2$, $c=|\langle Pu,Pv\rangle|$.
For arbitrary phases the pass probabilities lie in
$\alpha^2 U+\beta^2 V\pm2\alpha\beta c$. Thus the gap is at most
$2c$ and the loss ratio is at most $(1+\rho)/(1-\rho)$ when
$\rho=c/\sqrt{(1-U)(1-V)}<1$, by the amplitude inequality of
Proposition~\ref{prop:biased}. If $U$ or $V$ is one, $c=0$.

\lead{One product component.}
Write $u=\bigotimes u_i$ and $x_i=\|P_i u_i\|^2$. Then
$U=\prod x_i$. Orthogonality on every $m$-set puts $v$ in the subspace
with fewer than $m$ factors along the corresponding $u_i$. Project $v$
onto $\bigotimes_i\operatorname{span}(u_i,P_i u_i)$, a reducing
subspace for $P$ that preserves this restriction. Write the projection
as $\gamma v'$ with $\|v'\|=1$. If $U\gamma=0$, the cross term vanishes.
Otherwise $P$ is rank one on this subspace, projecting onto
$\bigotimes_i P_i u_i/\sqrt{U}$, with the denominator applied to the
whole product. Its squared norm in the allowed patterns is the
probability $R_*$ of fewer than $m$ successes for independent probabilities
$x_i$. Thus
\[
 c\le\gamma\sqrt{U R_*},\qquad 1-V\ge\gamma^2(1-R_*).
\]
At fixed $U>0$, replacing two probabilities by their geometric mean
increases $R_*$ weakly. For a fixed product of the two, the conditional
probability increases weakly if the others have $m-1$ successes,
since their two remaining failure probabilities have weakly larger
product. Otherwise it depends only on the fixed product or is constant. Repeatedly average
the extreme logarithms. Their variance decreases by half the squared
range in the unnormalized sum, so they converge to equality.
This gives $R_*\le R$ at $x=U^{1/d}$.

\clearpage
\lead{Two nonproduct components in binary dimensions.}
By Lemma~\ref{lem:binarysupport} there are $n=d-2$ orthogonal
single-site pairs outside the common mixed pair. If any of those
local projectors is zero or identity then $c=0$. Otherwise put
$X=\prod_{i=1}^n x_i$ and $Y=\prod_{i=1}^n(1-x_i)$ for the first
component's local pass probabilities. On the last pair the two
normalized states are orthogonal. The absolute matrix element of
a projector between them is at most $1/2$ by subtracting $I/2$.
Consequently
\[
 2c\le\sqrt{XY}\le 2^{-n},\qquad
 \rho\le\frac{\sqrt{XY}}{2\sqrt{(1-X)(1-Y)}}\le\frac1{2(2^n-1)} .
\]
For the last inequality expand $1-X$ and $1-Y$ in binary patterns
and pair each non-all-pass pattern with its complement by
Cauchy--Schwarz. Both estimates are dominated by the product construction
at $x=1/2$, where $2\sqrt{LR}=2^{1-d}\sqrt{d+1}$ and
$\xi\ge 2^{-d}\sqrt{d+1}$. For the second comparison use
$2/(1-2^{2-d})\le16/7<\sqrt6$.

\lead{Attainment.}
Use $u=|0^d\rangle$ and take $v$ to be the normalized restriction of
$(\sqrt{x},\sqrt{1-x})^{\otimes d}$ to words with fewer than $m$ zeros.
Take the local test onto $(\sqrt{x},\sqrt{1-x})$ at every site.
Each $m$-set uses the real reflection $2|0^m\rangle\langle0^m|-I$
on its own sites. All these maps send $\alpha u-\beta v$ to
$\alpha u+\beta v$. Proposition~\ref{prop:biased} gives equality
with equal amplitudes for the gap and balanced losses of the two
components for the ratio. Both objectives tend to their trivial
values at the endpoints. The scalar lift gives limiting values under
separate optimization of the two observation planes.
\end{proof}

\lead{Evaluating the maxima for $m=2$.}
The gap uses $x=(d-2+\sqrt{d^2+4d-4})/(4(d-1))$ by differentiation.
For the ratio put $t=x/(1-x)$ and
\[
 D(t)=\left(\sum_{i=0}^{d-1}\binom di t^i\right)
      \left(\sum_{i=0}^{d-2}\binom d{i+2}t^i\right).
\]
Then $\xi^2=t^{d-2}(1+dt)/D(t)$. If $D_j=[t^j]D(t)$, setting missing
coefficients to zero, the derivative after positive factors has
coefficients $(d-2-j)D_j+d(d-j)D_{j-1}$. These change sign once,
so there is one positive root. At $d=5$ the two maxima are approximately
$0.1647859369$ and $1.1977148518$. A stronger construction would have
to leave the binary local class and the two-component product class.

\clearpage
\subsection{A longer test in arbitrary dimensions}
\begin{theorem}[A stationary relative certificate]\label{thm:stationary}
For every real scalar pair at $(5,3)$, the larger and smaller optimal
losses obey
\[
 b-e\le0.17683 b,\qquad
 A_{5,3}\le0.17683,\qquad C_{5,3}\le100000/82317.
\]
Theorem~\ref{thm:window} holds with $\tau=100000/17683-5$.
\end{theorem}
\begin{proof}
Use the common local test formulation and exterior failure $a=1$.
Use consecutive times $-4,\ldots,4$ on the left and $-4,\ldots,5$
on the right. As in Theorem~\ref{thm:relativefive}, keep the common
sum followed by counts zero and two in each group. This gives a
$39$-by-$39$ Gram $M$. Use the same coefficient convention as before,
except that \emph{all} entries against the common sum are now computed
from $G_0$. This is valid by the common reductions.

Here are explicit checks for the integer tables at the end of this
appendix. Take $S=10^8$, $\eta=17683/100000$. The first table gives a
positive definite symmetric matrix $Y$ by its lower triangle. Test
positivity by the same 39 successive integer pivots as in
Section~\ref{sec:intwitness}. For each lag $k=1,\ldots,9$ sum the
two-by-two blocks $Y_{ij}$ with group $i$ exactly $k$ times later
than group $j$ on the same side, including both sides in one sum.
All nine sums vanish. By Theorem~\ref{thm:supportorbit} these blocks
and their transposes therefore contribute zero to $\tr(YM)$.

The last table gives $c_t$ for $t=-8,\ldots,9$. Its column sums
vanish. As in Theorem~\ref{thm:relativefive}, form
\[
 S\left[p_0(0)-p_1(0)+\eta\sum_{j=1}^5p_0(j)\right]-\tr(YM)
     -\sum_{t=-8}^{9}\sum_{j=0}^5 p_t(j)\sum_{i=0}^3 c_{t,i}\binom ji .
\]
The zero-count coefficients vanish. The row minima over positive
counts after multiplying by ten are, in increasing time order,
\[
 10,\ 12,\ 12,\ 20,\ 22,\ 10,\ 20,\ 22,\ 2576,\ 40,\ 20,\ 18,\
 12,\ 18,\ 14,\ 18,\ 12,\ 10.
\]
These integer checks prove the inequality by positivity of the trace
and equality of moments. The transfer proof uses only the relative
constant.
\end{proof}
The next example explains why a shorter test can give a misleading
candidate tensor, even with stationary blocks and both exterior counts.

\clearpage
\subsection{A finite feasible family without a common tensor}
\begin{prop}[Failure of extension]\label{prop:noextension}
At $(5,3)$ take the lists of Theorem~\ref{thm:relativefive}, with
both exterior counts and stationary blocks. This finite relaxation
admits a gap of $0.17696877$. Its largest gap and its supremal ratio
strictly exceed the true ones.
\end{prop}
\begin{proof}
The rows are laws $p_t$ in increasing order $-3,\ldots,4$, all
scaled by $10^8$.

\begingroup\footnotesize
\begin{verbatim}
  16372242   4457571  58386309   8717239   2101728   9964911
    205911  59213090   1027543  13923733  25574617     55106
  16932500   2731169  59689337   9563987    603466  10479541
      1562  59976942     15625  14419865  25584444      1562
  17698439      7812  62923375   8542625      7809  10819940
    433228  58682189    877977  15284667  24288466    433473
  17478753    771626  62064979   8731789    247843  10705010
   1374368  55498202   4202525  15003545  22907314   1014046
\end{verbatim}
\endgroup
Their masses and first three binomial moments agree. Construct each
19-dimensional Gram with the common sum first, then counts zero and
two at the left times $-1,0,1,2$ and the right times $-2,-1,0,1,2$.
Use $G_0$ for norms and common-sum entries. Cross blocks use
Theorem~\ref{thm:orbit}. Within each side, for a later row and earlier
column, use the following blocks in row-major order. The first four
lines are for exterior count zero and the last four for count one,
each in lag order $1,\ldots,4$ and scaled by $10^8$.

\begingroup\footnotesize
\begin{verbatim}
   2253242    564168    507756   1930128
  22918555    185354    294743   7309372
   2079181   1175740    883063   1428508
  21441478    711366    401198   6990124
    663335   3964215   3613226    577894
  13010952    250111    -29117  11365169
   1003428   4155310   3428471    824585
  12878513    724562   -254832  10839208
\end{verbatim}
\endgroup
Both matrices are positive definite by the integer pivot test after
multiplication by $10^9$. Restore count one by subtracting the other
two vectors from the common sum in each group. This gives the full
blocks by the common row sums and preserves positive semidefiniteness.
The gap is $(17698439-1562)/10^8$. Its ratio is at least
$1/(1-0.17696877)$ since the larger loss is at most one. Both values
violate Theorem~\ref{thm:stationary}.
\end{proof}
The separation rules out even approximation of these particular laws by
actual tensors. It does not address sufficiency of the infinite system.

\clearpage
\subsection{Reproducible certificate for Theorem~\ref{thm:stationary}}
The following two pages list the lower triangle of $Y$ row by row,
including its diagonal. Line breaks occur every twelve entries and
do not indicate matrix rows. Read the first 39 triangular rows using
lengths $1,2,\ldots,39$, a total of 780 integers.

\begingroup\fontsize{7}{9.4}\selectfont
\begin{verbatim}
  23335949   -353280    734951  -1616526    502500   2045732  -3248646   -285439    606460   3341191  -3453978   -174781
   -292086   2082721   2818529  -5446020    187958    777309     41117    576151   2969883  -5046171     -5787   -320558
    615124    576017   1471712   3106554  -1630281     29685    203023   -712341   -263689    588269    136347   2338609
    372596    -29345   -324957   -650604   -205287    165501   -959533   1162484   2951719  -1402832     59984    578933
    160995    223990    491688    178906    340308   -292455   2018774    -49834     74042     69513    182376    -97252
   -166505   -434433    339017    197789    488116   2515841  -3042882   -244617   -152199     19274    448653    387595
    387902    482852   -201469   -294711    305429   1878497   -453689    -41362   -695174  -1005361   -889277    489305
   1076435    356322    272838   -363760   -492149   -313884   2772480   1834515   -338073   -100607    -43072     76117
    -14496   -774085  -1043791     31971  -1185930  -1391734   -123548   -415378   2994308  -2404181    368475     40660
    302667    177326     90366    556035   -503267   -773339   -587803   -314781    224603    -10645     78003   2565161
  -4987868   -222852   -392594    460440    215910    429080   1629546   -341895   -812086    189404   -540562    757590
    572897   -766628    432148   3774459  -3997203    353933    295231   -193067      4021    403897    690318    385392
    -87698    378548    309023    419115    266931  -1002870    884833   1287525   3029892  -1701258    -67160   -359046
    149268    164698   -189973    229958    -82069   -623361    153407   -261851    435845   -128100    -55355    323369
    784874   -303835   2197326  -1480048     -4603     30271    -21347    -24072     94489    309626   -840726    -48249
   -566448   -260674    217430   -144078    601360    702470    333586    202727   -386944   3041296   -159624     -4495
      5067     10395    -32964     22366     45749   -166003     65957   -138556     -9649     -4944     -3618    119414
    130670     14039     49990   -246104    633692    158412  -1018352      3923     -4495    -14024   -102316     94438
    233264   -650156     33375   -444922   -175110    121980   -102630    517813    490758    235495    121874   -446162
   2416081    545496   2039007  -2022319    -24223   -204715     81017    153954   -122766    234062    -25791   -495538
    150183   -142884    440216   -101651   -157488    469940    674451    268510   1750892    -92164   -164471   -240996
   1535573  -3087953    279360     88488   -107999     -4118    161518    433162    640645   -294388    633005    251981
    407375    146483   -977020    498363   1008322   2048800    951706  -1207053   -300123   -962426   1037224   2553289
  -5256873   -119616   -204596    429937    244060    479224   1657689   -461586   -793764     20787   -441007    743633
    536690   -807813    992606   3476473   1694884    237703   1102992    185289    771526    399622    697708   3684935
  -3140169     50919   -245379    541819    288891     67501   1073524   -485389  -1156706   -229266   -604327    478081
    222005   -323119   1767899   1921197    208684   1298528    -16399   -107777   -176043   1042933    585944   1865840
   2596907   1777349   -151028    -75636   -338710   -179859     97892   -641664   -890991    266428  -1213689  -1195058
   -381186    124498   2635732    368303  -1070623   -403442   -598728    901869    229474    788860   -468504   -869134
   -808354   -633855   2731821   1427677   -501904   -765288   -790127   -640700    275053    423500   -189737    279312
   -606725  -1251865   -394466   2075825   1175873  -1189282    532293  -1070041    288951   -476390   -138268   -433083
        87   -610870      8294   -112607    984220   3323851  -3285356     19090   -101005    -23079    268139    349719
    444283    607021   -103022   -288758   1008822   1718172   -154556   -802221    811170    432117   1005343     52257
    457758    101537    376106    244392    637288    718102    407197   -640622  -1209926   2176843   -542949   -335249
     31931    595240    602107   -216763   -811345    117746    -23266     34025   1868687   1411453  -1756105   -118801
   -707202   -144323   -423044    410870   -285418   -100964   -276492    284265    -40468   -368985   -340561   -712629
  -1082732   1272507   3231443  -1094036    237914    422607   -135646   -141259    482027    222312    485075    322975
   1824179    687632   -737906    356042  -1546788   -317978    -95525    723129   -309138   -341595    -28253   -199572
   -158025    631112    -48739   -453842  -1133902   -592001   -293894   -674024   2213077   -605123   -241464    -21873
   -161195    427792    367612   -717196    688827   1839534    529224   -720564    119569   -557300    513235  -1038415
    -70685   -426727    136137   -329169    -89722   -270739     28119   -131734   -391178   -604228    145064    406195
\end{verbatim}
\endgroup

\clearpage
\lead{Lower triangle, continued.}

\begingroup\fontsize{7}{9.4}\selectfont
\begin{verbatim}
   -511494    174988    307158   2411289  -1677122    136861    -24448   -706549   -491226    519533    583028   2216278
   1211381     76962    742959    254802    913603  -1440029   -176105   -332947    700008   -414157   -511160    -45569
   -328423   -240200    622785   -260151   -490132   -950094   -273395    798414   -212934    645165     41014   2581957
  -5048390   -105604     32902    519006    701625   1308381   2793999    813498  -1626622    815669   -719219    809406
    440556   -931952    223863   1699609    512237    846734   -505699   -205454   -494760    678634    895562   1424623
   1275668  -1196862    227686    452277   -378378    238407   -410296    653025   3761709  -4948953    209443    461111
    113680    730351   2712795   1341861    374225    673589    140922     70932    201746    667063    -10359    198062
    168789    527475   -594103    495022    145450    423522   -388791    -98265    436257   -194241    327071    202907
    403283   -322646    459562    298140    589650    600097   2841415  -4063344    -41807    426897   1178532   2288558
   1639152    135606    488312   -142779    743289   -248331    685008  -1039156    243255   -173107    -30692   -147562
    406272   -615584   -192278   -566907    284159    266697   -232556     91556   -181783   -486048    246919    808893
     81202    963238   -232915    992347   1281473   3146134  -2955612   -235620    642775   3304690   1945068   -157817
    745602   -891530   -578040    -28772    260380   -121365   -796761   -159943    449601    382154     63425   -179258
    333352     80468    166770    -67856   -293025    637152    494611   -267976   -784118    -27673    381845   -142076
   -398909   -683093    323163    125018    670107   3595285  -2338243    295925   2305609   1372008   -204570    966272
   -310349    193302   -529269    736657    127504   -131691   -931124     -1442    -44057   -153516    -78951    -40570
   -334551    -42171   -161969    -89214    184398   -276775    -56285   -196042   -786251   -174149    309168    418415
     32907   -139764    221410    428040    712941   1102606   3215967    -81447    679550    159762   -342198     30036
    -13587     78091    -73780     44034    -92808     75896   -238207     80457   -376856    437360   -229719    436447
   -124104    100008         0         0    -13308    192276     -4010     97399   -135186   -413184     40850   -374957
    140967   -281402    104027   -155580    157670   -121546   -136356   -294992    798179    -16868    104507   -159701
     36950    -16582    -32096     52101    -37948     15830    -49685     54546    -73938     53801    -70954    105730
     88725    -74427    148200   -124104         0         0     46774    131698    -51094    111350    -71827    -69959
     15210    -54349     26163    -78461     41662    -37539    -28202    -52171    -96933     -5112     34413    172309
\end{verbatim}
\endgroup
\lead{Polynomial coefficients.}
Each line gives $c_{t,0},\ldots,c_{t,3}$, in order from $t=-8$ to $9$.

\begingroup\fontsize{7}{9.4}\selectfont
\begin{verbatim}
           0        1797       -3596        3596
           0        5530      -11063       11063
           0        6492      -12986       12986
           0        3942       -7888        7888
           0        1895       -3794        3794
           0        1447       -2897        2897
           0      -16146         774       14983
           0        8623      -17250       17250
   100000000   -79957934    60394639   -33697890
  -100000000    76480051   -52960106    26024001
           0      968748    -2384699     2608298
           0      889115    -1778234     1778234
           0      553640    -1107283     1107283
           0      346645     -693294      693294
           0      257405     -514814      514814
           0      235521     -471044      471044
           0      163589     -327182      327182
           0       49640      -99283       99283
\end{verbatim}
\endgroup
The search used eigenvectors of violated Gram constraints as linear
cuts. Rounding the dual required restoring the zero lag sums,
increasing the diagonal and shifting the linear moment coefficients.
Only the printed integers enter the proof.

\clearpage
\sect{Beyond two local levels}{When higher local dimensions do not help}
\label{sec:families}
In Theorem~\ref{thm:supportorbit} a frequency is the phase $\lambda$
by which a component changes in one step. Any $m$ sites together
can distinguish the components by projecting onto orthogonal
subspaces. Sometimes we can do this just by reading a fixed basis
symbol at each site. We first solve that simpler problem with any
number of frequencies. Throughout, $d>2m$ and $m=d-r\ge2$.

\subsection{Local symbols and one tested direction}
Fix an orthonormal basis at each party. Call the supports
\emph{separated in these bases} if words from different components
have Hamming distance at least $r+1$. This condition implies the
support criterion. For example, at $d=5$ the word $00000$ and any
word with at most one zero disagree in at least four places.
Reading any two positions distinguishes the first word from the
second family. For general tensors the support condition can also
be expressed using the quantum Hamming filtration \cite{kw}, since operators on at most $r$
sites have zero matrix elements between distinct components.

\begin{theorem}[Reduction to two binary families]\label{thm:alphabet}
For supports separated in local bases and rank-one local tests, both
optima over arbitrary finite alphabets and spectra equal the following
maxima. Take two nonempty families $F,G\subset\{0,1\}^d$ at cross
distance at least $r+1$. Let $L,R$ be their masses under one product
law with freely chosen bit probabilities. Maximize, separately,
\[
  2\sqrt{LR},\qquad (1+\xi)/(1-\xi),\qquad
  \xi^2=LR/((1-L)(1-R)),
\]
using positive masses. In particular for $m=2$ both answers are
exactly those of Theorem~\ref{thm:binaryopt}.
\end{theorem}
\begin{proof}
The product test vector gives a product law by squared moduli.
Write $l_j$ for the masses of the distinct component supports,
$S=\sum l_j$. Restrict the test vector to the union of those supports
and call it $p$. Rephase its restrictions by the inverse phases to
obtain $q$. The two pass probabilities are quadratic forms with
matrices $pp^*,qq^*$ on the same unit vector. If only one support has
positive mass the losses agree. Otherwise $S<1$, since a product
support is connected by single-coordinate changes.

Put $D^2=S^2-|p^*q|^2$. The difference of the two matrices has extreme
eigenvalues $\pm D$ when $D>0$. For the ratio the two nontrivial
generalized eigenvalues of $I-pp^*,I-qq^*$ have product one and sum
$2+D^2/(1-S)$, by the determinant and trace on their span. Both
bounds extend to $D=0$. The triangle inequality gives
\[
 D^2\le S^2-(2\max_j l_j-S)_+^2 .
\]

\clearpage
\lead{Eliminating extra frequencies.}
When one mass is at least $S/2$, use that support as $F$ and merge
all others into $G$. The last display gives $D\le2\sqrt{LR}$ and
the trace formula gives the claimed ratio bound.
Otherwise keep $l_j\le S/2$ for every $j$ and vary a single marginal
to maximize $S$. All constraints and the objective are affine in
that marginal. At an extreme maximizer, either a balance constraint
is tight or the marginal has become deterministic. In the latter
case freeze it and continue. Both bounds in this region increase with
$S$. A deterministic product law of positive covered mass cannot be
balanced, so a tight constraint must appear.

\lead{Eliminating extra symbols.}
For the two remaining families, varying a marginal moves $(L,R)$
over the convex hull of the pairs for deterministic symbols. Both
objectives increase in each coordinate. Move to a dominating boundary
point, which needs at most two symbols, including for a segment or
a point. Do this at each site. Restricting the families preserves the
distance. Conversely, normalized restrictions of the real square-root
product vector, with the two choices of sign and amplitudes of
Proposition~\ref{prop:biased}, give the two objectives. The optima
exist by compactness. At a boundary with $L\to1$ we have
$R/(1-L)\to0$. To see this, pass to a convergent subsequence of
marginals and take any word $y\in G$. Every
single-coordinate neighbor of $y$ lies outside $F$. If a symbol of
$y$ has probability tending to zero, freeing that coordinate bounds
$\Pr(y)/(1-L)$ by that probability. Such a symbol exists for each
$y$ when $L\to1$. Sum over the finite $G$ and use symmetry.

For $m=2$ the resulting restrictions are binary tensors. The
attaining families in Theorem~\ref{thm:binaryopt} are separated.
\end{proof}

\begin{cor}[Two local projections]\label{cor:privatebox}
The same reduction applies when each site splits orthogonally into
blocks preserved by its symbol projections and its test, with at most
one tested direction in each block. In particular the binary constants
for $m=2$ hold for arbitrary-rank tests and two components $u,v$ if
$v$ has fewer than $m$ simultaneous matches with the spaces
$S_i(u)$, even when both components are entangled.
\end{cor}
\begin{proof}
Apply the theorem to each product of blocks, refining the symbols to
orthonormal bases. The two vectors have the same squared norm there.
Sum the absolute bounds with those weights and both oriented loss
inequalities. In the last assertion use the projection onto $S_i(u)$
and its complement as symbols. The two-projection lemma
\cite{masanes} gives the blocks: diagonalize the compression of the
test to the first symbol and pair each eigenvector of eigenvalue in
$(0,1)$ with the normalized complementary part of its image. These
orthogonal planes reduce both projections. Split the rest into common
eigenlines. The match condition holds, for example, if
$S_D(u)=\bigotimes_{i\in D}S_i(u)$ for every $m$-set $D$.
\end{proof}

\clearpage
\subsection{Arbitrary tests with separation at individual parties}
The next estimate permits entanglement inside every component. The
exceptional site may depend on the pair of frequencies.

\begin{theorem}[One exceptional party per pair]\label{thm:exception}
Let $m=2$. Suppose for each pair of distinct components their one-site
supports are orthogonal at all but at most one party. For arbitrary
test ranks put $k=\lfloor(d-1)/2\rfloor$ and let $K=61/50$ for
$d=5,6$, $K=7/5$ for $d\ge7$. The gap is at most $2c$ and the ratio
at most $(1+c)/(1-c)$ with $c=2^{1-d}K$. Both are strictly below the
values obtained at $x=1/2$ in Theorem~\ref{thm:binaryopt}.
\end{theorem}
\begin{proof}
Let $P$ be the product test. Write $Q_{ij}$ for the support projection
at site $i$ of component $z_j$, and let $X_{ij}$ be the compression
of $P_i$ to that space. For fixed $j$ these positive contractions
commute across sites. Set
\[
 D=\sum_j\|Pz_j\|^2,\qquad
 H=\sum_{j\ne l}|\langle z_j,Pz_l\rangle|.
\]
Every rephasing has pass probability between $D-H$ and $D+H$.
We prove $H\le c(1-D)$.

For each unordered pair $j,l$ choose an exceptional site $i$, using
any site if there is none. Split the other sites uniformly into ordered
$k$-sets $U,V$ and $s=d-1-2k$ leftovers. At a leftover the cross block
of $P_i$ (with the corresponding site index) has norm at most $1/2$
by centering. At the exceptional site apply $P_i$ to both vectors.
At $U$ project the tested first vector onto the second support, and
at $V$ do the reverse. Cauchy--Schwarz gives
\[
 |\langle z_j,Pz_l\rangle|
 \le 2^{-s-1}\big(\|P_i Q_{Ul}P_U z_j\|^2+
                        \|P_i Q_{Vj}P_V z_l\|^2\big),
 \qquad Q_{Ul}=\bigotimes_{h\in U}Q_{hl}.
\]
Here and below operators on subsets act as the identity elsewhere.
For fixed $j,U$, the projections $Q_{Ul}$ are mutually orthogonal
since $k\ge2$. Their sum over eligible $l$ is bounded by
$\bigotimes_{h\in U}(I-Q_{hj})$. The varying exceptional compression
is bounded by the pointwise maximum of $X_{ij}$ over $i\notin U$.
This operator commutes with the sum on $U$.

\clearpage
Compress back to the first support. At each $h\in U$ this gives
$X_{hj}(I-X_{hj})$. Averaging the splits and summing the ordered pairs
bounds $H$ by the sum of the quadratic forms on $z_j$ of the following
function of the $X_{ij}$:
\[
 F(x)=\frac{2^{-s}}{\binom{d-1}k}
 \sum_{|U|=k}\max_{i\notin U}x_i
              \prod_{h\in U}x_h(1-x_h) .
\]
It remains to bound $F(x)\le c(1-\prod x_i)$. Raising every entry
below $1/2$ to $1/2$ can only make this harder. Let $a$ be the
largest entry, $b$ the mean of the others and $u=4b(1-b)$.
Separate the sets containing the largest entry from the rest.
By the elementary symmetric mean inequality and concavity of $x(1-x)$,
\[
  2^{d-1} F(x)\le a u^{k-1}\left(u+\frac{k}{d-k}\,4a(1-a)\right),
  \qquad \prod x_i\le ab^{d-1}.
\]
For $d=5,6$ use $k=2$ and $k/(d-k)\le2/3$. For $d\ge7$ use
$k\ge3$ and $k/(d-k)\le1$. The two polynomial inequalities needed
on $[1/2,1]^2$ are
\[
  K(1-ab^{2h})-a u^{h-1}(u+4\gamma a(1-a))\ge0,\qquad
  (h,\gamma,K)=(2,2/3,61/50),\ (3,1,7/5).
\]
For reproducibility, the following finite Bernstein check gives
nonnegative coefficients with minimum zero for each polynomial.
Take $n=12,4$ respectively. On each rectangle with lower left corner
$(p/n,q/n)$, $n/2\le p,q<n$, and sides $1/n$, replace each monomial
$a^i b^j$ by $B(i,p,I,3)B(j,q,J,2h)$ for $0\le I\le3$,
$0\le J\le2h$, where
\[
 B(i,p,I,M)=n^{-i}\sum_{\ell=0}^i
   \binom i\ell p^{i-\ell}\binom I\ell/\binom M\ell .
\]
These are the Bernstein coefficients by the binomial factorial
moment identity. The basis is nonnegative and sums to one.
The accompanying integer and rational checks include all 832
coefficients. Finally $2K<\sqrt{d+1}$ in both ranges.
\end{proof}

The one-site condition does not follow from the support criterion.
For instance a nonzero alternating five-tensor and any symmetric
five-tensor have orthogonal pair supports. Their single-site
supports can all coincide.

\clearpage
\subsection{More missing slots}
\begin{cor}[Individual supports in higher degree]\label{cor:manyexception}
Let $m\ge3$, $d\ge3m-1$. Suppose each pair of distinct components has
orthogonal single-site supports except on at most $m-1$ sites, which
may depend on the pair. With $n=d-m+1$, $k=\lfloor n/2\rfloor$, put
\[
 c=\frac{243}{211}\,2^{-n}\binom d k\Big/\binom n k .
\]
Then the gap is at most $2c$ and the ratio at most $(1+c)/(1-c)$.
For $d\ge 9m$ both are strictly below the construction with one
product component at $x=1/2$.
\end{cor}
\begin{proof}
Choose an exceptional set of exactly $m-1$ sites by padding if
necessary. Split the remaining $n$ sites as in
Theorem~\ref{thm:exception}. Discard all exceptional compressions
by bounding each by the identity. For fixed $j,U$, the other
components still have mutually orthogonal supports on $U$, since
$k\ge m$. The same proof gives the pointwise function
\[
 F(x)=\frac{2^{-(n-2k)}}{\binom nk}
          \sum_{|U|=k}\prod_{i\in U}x_i(1-x_i).
\]
With $t$ the mean of the $d$ entries, the elementary symmetric
mean inequality again gives
\[
 \frac{F(x)}{1-\prod_i x_i}
 \le 2^{-n}\frac{\binom dk}{\binom nk}
          \frac{(4t(1-t))^k}{1-t^d}.
\]
At $t=1$ the desired undivided inequality holds directly. For
$t\le2/3$ the last fraction is bounded by $243/211$ since $d\ge5$.
For $t\ge2/3$ its logarithmic derivative is at most
$[k(1-2t)/t+1]/(1-t)\le0$, by $dt^{d-1}(1-t)\le1-t^d$.
This proves the estimate on $H$. The binomial ratio is at most
$2^{m-1}$ by telescoping, so $c<1$.

At $x=1/2$ the product construction has half-gap
$2^{-d}\sqrt{\sum_{i<m}\binom di}$ and ratio coordinate $\xi$
at least as large. For $m\ge3$,
$\binom{9m}{m-1}>(243/211)^2 16^{m-1}$. Check $m=3,4,5,6$ directly.
For $m\ge6$ the ratio of consecutive left sides is at least
$9(1+5/57)^8>16$, by expanding the factorials. The comparison
follows for all $d\ge9m$.
\end{proof}
For fixed $m$, the order here is $O_m(2^{-d})$. The polynomial
factor in the unrestricted lower bound requires more overlap
at individual sites.

\clearpage
\sect{All ten pairs together}{Testing the same tensor on all ten pairs}
\label{sec:wordtest}
Two overlapping pairs can use different local maps. They still act on
one vector, and each map commutes with the three tests outside its pair.
For example, a map on sites $1,2$ commutes with the test at site $3$.
A map on sites $2,3$ need not. Counting failures first loses this
distinction. We instead apply short sequences of maps and tests,
called words, to the same tensor. The squared norm of any linear
combination of the resulting vectors must be nonnegative.

\begin{theorem}[Five-party word bound]\label{thm:wordbound}
For $(5,3)$, let $b\ge e$ be the optimal scalar losses. Then
\[
 b-e\le \eta b,\qquad A_{5,3}\le\eta,\qquad C_{5,3}\le 5000/4157,
 \qquad \eta=843/5000=0.1686 .
\]
There is no constraint on the number of frequencies, local dimensions
or projection ranks.
\end{theorem}
\begin{proof}
The proof has two parts. First we express both losses as sums of
squared distances and bound how large each distance can be. We then
give a finite list of nonnegative squares. Their sum reproduces the
desired inequality up to a small error controlled by the first part.

Work with the common test of Theorem~\ref{thm:localtest}, writing
$b_t$ for the loss on $X_t$ and $b_0=b$. Put $R_i=2P_i-I$ and
$R_S=\prod_{i\in S}R_i$. For a word $w$ in the $R_i$ and the pair
powers $W_D^h$ of Theorem~\ref{thm:orbit}, let $g(w)$ be the sum
of its exponents $h$ and put
\[
 v_t(w)=wX_{t-g(w)},\qquad
 y_t(w,w')=1-\mathop{\rm av}_{\pi\in S_5}
             \langle v_t(\pi w),v_t(\pi w')\rangle.
\]
A permutation relabels all sites of the operators. In particular
$v_t(\varnothing)=X_t$, and expansion of the pass projector gives
\[
    32b_t=\sum_{S\subseteq[5]} y_t(\varnothing,R_S).
\]
Deleting all switches $R_i$ from $v_t(w)$ leaves $X_t$. A run of
successive switches is some $R_S$. At every orbit time $u$,
\[
 \|(R_S-I)X_u\|^2\le4\sum_{i=1}^5\|(I-P_i)X_u\|^2\le20b,
\]
by the common single-site reductions. Delete runs starting at the
right. All words below contain at most two runs, so each vector
is within $2\sqrt{20b}$ of $X_t$. Consequently
$0\le y_t(w,w')\le160b$, by half the squared distance.
This estimate controls rounding even when $b$ tends to zero.

\clearpage
\lead{Finite certificate for Theorem~\ref{thm:wordbound}.}
The integer data in \texttt{word\_witness.json} are part of the
proof. Run \texttt{verify\_words.py} with the Python standard library.
The file \texttt{CERTIFICATES.sha256} identifies the witnesses,
verifiers and expected records for this edition.

Set $L=10^{15}$ and $\eta_0=16859/100000$. In each block take time
$t$ (\texttt{st}), words $w_i$, weights $c_\pi$ in lexicographic
permutation order and rows $f$ (\texttt{factors}). A letter $(a,h)$
uses a five-bit mask $a$. For $h=0$ it is the switch on the designated
site. Otherwise it is $W_a^h$ on a pair. Products are printed in
operator order. For each row form the averaged nonnegative square
\[
 Q_f=L^{-2}\mathop{\rm av}_{\tau\in S_5}
 \left\|\sum_{i,\pi} f_i c_\pi
                 (v_t(\tau\pi w_i)-X_t)\right\|^2 .
\]
Append the empty word with coefficient $-\sum_i f_i$. The coefficients
now sum to zero, so each inner product can be replaced by minus
its deficit. Equivalently use relative permutation $\pi$ with weight
$\sum_\rho c_\rho c_{\rho\pi}$. Expand
\[
     32 L^2\left(b_1-(1-\eta_0)b_0-\sum_f Q_f\right)=\sum_\nu a_\nu y_\nu .
\]

To collect equal deficits, form the inner word $w^*w'$ with its two
endpoint times. Pass disjoint letters through one another, combine
powers on the same pair and cancel equal adjacent switches. A power
exposed on the left subtracts its exponent from the left time. On the
right it adds the exponent to the right time. If the remaining word
uses at most three sites, shift the two times together by any integer,
using a disjoint pair to advance both vectors. Reversal with adjoints
and exchange of endpoints preserves the real inner product. Uniform
relabeling also preserves the average. No commutations on intersecting
pairs are used.

One way to check the collection is to retain the order of pair gates
along each site. Record the switches on each site before its first
gate and after each gate on that site. Sort the five such records in
each admissible gate order, retaining the powers, and minimize over
orders and adjoints. Equal records give an explicit relabeling and
disjoint swaps. The endpoint difference is the total remaining power.

\clearpage
After dropping the zero deficit, the 12 blocks give 234 squares and
3,919 collected classes. The integer check gives
\[
 \sum_\nu |a_\nu|=164774831646601547264,\qquad
 \eta_0+\frac{160\sum_\nu |a_\nu|}{32L^2}<\eta .
\]
Thus $b_1\ge (1-\eta)b_0$. The bound on optimal losses follows by
using the easier optimal plane on both targets.
\end{proof}

The search used symmetry in noncommutative moment matrices
\cite{npa,ioannou}. The certificate only uses the displayed squares.
It makes no assertion about convergence of a relaxation hierarchy.

\subsection{The remaining even degrees}
\begin{cor}[Two adjacent windows]\label{cor:evenwindow}
For every $d\ge5$ with $r=d-2$ the scalar constants satisfy
$A_{d,r}<\Delta_{d,r}$ and $C_{d,r}<H_{d,r}$. For odd $d$ use
Theorem~\ref{thm:window} with $\tau=1/\eta-5$.
For $d=2h\ge6$ put
\[
 W_k=\max_{1\le j\le5}\binom5j\big/\binom d{h-k+j},\qquad
 u=h-2+15\eta,\qquad v=h-3+\frac{15\eta}{10\eta-1}.
\]
Then, whenever $b>0$,
\[
 \frac{b-e}{b}\le
 \left(\Delta_{d,r}^{-1}+
 \frac{v-u}{\eta(vW_2+uW_3/(10\eta-1))}\right)^{-1}.
\]
\end{cor}
\begin{proof}
In the local formulation put $\delta=b-e$,
$z_j=p_1(j)-p_0(j)=(-1)^j\binom dj(\delta-jg)$, using the
two-dimensional moment nullspace as in Theorem~\ref{thm:window}.
Let $\sigma_j=(-1)^j$ through $h$ and its negative thereafter.
The signed sum against the $g$ term vanishes by symmetry of
$\binom{d-1}{j-1}$. The sign pattern agrees with the difference
when $g=\delta/(h+1/2)$. Thus this choice minimizes the absolute
sum at fixed $\delta$, and the excess negative mass is
\[
 S=b-\delta/\Delta_{d,r}
   =\tfrac12\sum_{j>0}(p_0(j)+p_1(j)-\sigma_j z_j)\ge0 .
\]

\clearpage
Use Theorem~\ref{thm:window} at $\ell=h-k$ for $k=2,3$, swapping the
two laws for odd $\ell$. Put $t_k=\delta-(h-k)g$. On this window the
difference is $(-1)^j\binom5j(t_k-jg)$. At positive counts the transported
signs are negative at $1,4$ for $k=2$ and at $1,3,4$ for $k=3$.
The corresponding excesses are at most $W_k S$, term by term. The
first law's positive-count mass is therefore at most $15g+W_2S$
in the first window and $10t_3-15g+W_3S$ in the second.
The oriented bound of Theorem~\ref{thm:wordbound} gives
\[
 t_2\le\eta(15g+W_2S),\qquad
 t_3\le\eta(10t_3-15g+W_3S).
\]
Equivalently $\delta\le ug+\eta W_2S$ and
$vg\le\delta+\eta W_3S/(10\eta-1)$. Eliminate $g$ to obtain the
claim, since $v-u>0$.
\end{proof}

\lead{Why the size of the five-party improvement matters.}
For this argument $v>u$ is equivalent, when $\eta>1/10$, to
\[
               \eta<(1+\sqrt{5/2})/15=0.17207\ldots .
\]
The stationary certificate alone misses this threshold. Each window
constrains a different side of the free slope $g$.

\lead{What the interval measures.}
Combining Theorems~\ref{thm:binaryopt} and~\ref{thm:wordbound} gives
\[
 \begin{array}{rcl}
 0.16478593689 &< A_{5,3}\le&0.1686,\\
 1.19771485183 &< C_{5,3}\le&5000/4157 .
 \end{array}
\]
The two lower bounds come from different tests. The upper bounds use
the same relative certificate. The hypotheses of
Theorem~\ref{thm:alphabet}, Corollary~\ref{cor:privatebox} and
Theorem~\ref{thm:exception} are sufficient to exclude a larger value
in their respective classes. The full support criterion by itself
still permits pairs with entanglement across overlapping parties.

\clearpage
\subsection{Two entangled components with a permutation action}
\begin{theorem}[Local transpositions]\label{thm:transposition}
At $(5,3)$ suppose the local maps $W_{\{i,j\}}$ can be chosen as
the images of the transpositions $(ij)$ under a single orthogonal
representation $U$ of $S_5$. Then $b-e\le0.161b$ and the positive
loss ratio is at most $1000/839$. In particular two components,
one symmetric and one alternating, cannot beat either binary optimum.
This holds even if only a common tensor factor at each party is
permuted and the local tests couple it to arbitrary private factors.
\end{theorem}
\begin{proof}
The orbit has period dividing two. The representation acts on it by
the parity of a permutation. For a switch at site $i$ define
\[
 T_{ji}=U(g)R_iU(g)^*,\qquad g(i)=j .
\]
This is well defined since the stabilizer of $i$ is generated by
transpositions off $i$. Two such switches commute when both row
and column indices differ: choose the same $g$ for both. We do
not require commutation in a common row or column.

Use the proof of Theorem~\ref{thm:wordbound} with the 11 blocks in
\texttt{exchange\_witness.json}, $L=10^{12}$ and
$\eta_0=16073/100000$. Move the permutations in each inner word
to the right. The remaining switches are $T_{ji}$, evaluated between
two copies of the same orbit vector because the total power accounts
for the endpoint difference. Conjugation permutes rows and shifts
the orbit time by the parity of that permutation. Simultaneous
relabeling permutes both indices without a shift in the average.
Together these rules permit independent permutations of rows and
columns, adding their parities to the time.

Cancel identical switches across disjoint ones. Record their order
in each row and column, minimize over relabelings and reversal, and
keep the shifted time modulo two. Equal records imply equal inner
products after averaging: orders on incident switches are fixed and
incomparable switches commute. The 26 squares give 146 classes with
$\sum |a_\nu|=35328287466314240$. The same bound
$\eta_0+160\sum |a_\nu|/(32L^2)$ is below $0.161$.
\end{proof}

For example, take the alternating volume tensor on five levels and
the symmetric sum of $|i\rangle^{\otimes5}$ over those levels.
Both have full one-site support. Swaps act by opposite signs.
The hypothesis is additional: the attaining pair of
Theorem~\ref{thm:binaryopt} has gap greater than $0.161$, so no
extension of its local maps can obey all these permutation relations.

\clearpage
\subsection{Using the positions of the frequencies}
\begin{theorem}[Cubic phases and perturbations]\label{thm:cubic}
At $(5,3)$ let $H$ be the compression of the loss projector $I-P$ to
the orthonormal list of normalized frequency components. Allow complex
coefficients. For a diagonal unitary $D$ let $g(D)$ be the largest
absolute change in loss on unit vectors under $D$, and $c(D)$ the
largest ratio of two positive losses in either order, with value one
for a trivial comparison. Set
\[
   q(D)=\sqrt{c(D)}-1/\sqrt{c(D)},\qquad
   G(t)=t/\sqrt{1-t},\qquad \eta_3=151/1000 .
\]
For every diagonal unitary $V$ with $V^3=I$, the relative gap is
at most $\eta_3$. For arbitrary complex scalars $a,b$ put
$\rho=\|D-aI-bV\|_{\op}$. Then with $\eta=843/5000$,
\[
       g(D)\le |b|\eta_3+\rho\eta,\qquad
       q(D)\le |b|G(\eta_3)+\rho G(\eta).
\]
In particular neither binary optimum can be exceeded if the
frequencies lie in a disk of radius $0.97$, or within $0.08$ of a
rotated set of cube roots of unity, in complex Euclidean distance.
\end{theorem}
\begin{proof}
Orthogonality on every pair persists under arbitrary changes of
coefficients. Any diagonal rephasing extends to a unitary on each
pair, by assigning its phases to the given supports and the identity
to their complement. The proof of Theorem~\ref{thm:wordbound} works
unchanged with the real parts of complex inner products. In particular
it covers every rephasing, including the inverse.

For $V^3=I$ the pair maps have cube equal to the identity. Use the
same identity and collection rules with times and powers reduced
modulo three. Delete a zero power of a pair map. In
\texttt{cubic\_witness.json} take $L=10^{12}$ and $\eta_0=1509/10000$.
The 15 blocks give 58 squares, 775 classes and
$\sum |a_\nu|=46052967962795520$. The error bound
$160\sum |a_\nu|/(32L^2)$ is less than $\eta_3-\eta_0$.
The verifier for all three word certificates is the same.

\clearpage
\lead{From a finite alphabet to arbitrary phases.}
The relative inequality for all rephasings makes $\ker H$ invariant
under every diagonal unitary. Thus it is a coordinate subspace.
Discard it, taking both changes to be trivial if nothing remains.
For any diagonal unitary $D$,
\[
 g(D)=\|HD-DH\|_{\op},\qquad
 q(D)=\|H^{1/2}DH^{-1/2}-H^{-1/2}DH^{1/2}\|_{\op}.
\]
The first equality follows by left multiplication by $D^*$. For the
second, write $T=H^{1/2}DH^{-1/2}$. The squared singular values of
$T$ are the generalized eigenvalues for the two losses. The norm of
$T-(T^*)^{-1}$ is the maximum of $|s-1/s|$ over the singular values
$s$ of $T$, giving the stated equality. Both expressions are norms
of linear maps annihilating scalars. Every diagonal contraction is a
convex combination of diagonal unitaries, by independently averaging
two opposite phases at each entry. Apply the cubic bound to $bV$
and the general bound to $D-aI-bV$ after division by $\rho$ when
positive. In the two stated cases the right sides are respectively
less than $0.16478$ and $0.1803$, below the values of the binary
constructions for $g$ and $q$.
\end{proof}

\begin{cor}[Concentration for rank-one tests]\label{cor:concentration}
Let $l_j$ be the squared overlaps of the product test vector with
the normalized components and let $S=\sum l_j>0$. At $(5,3)$ any
improvement over either binary optimum requires one of two cases:
\begin{enumerate}
\item One mass is at least $S/2$. A comparison of two components
already achieves at least the proposed value.
\item Two masses together exceed $15S/16$, each less than $S/2$.
A comparison of two components achieves at least $\sqrt{255}/16$ of
the proposed value, measured in gap $g$ or ratio coordinate $q$.
\end{enumerate}
The two-component comparisons can be taken real with local test
ranks at most two. No separation in a local basis is assumed.
\end{cor}
\begin{proof}
The restricted rank-one calculation of Theorem~\ref{thm:alphabet}
depends only on the overlaps. For phases $\lambda_j$ put
$D_0^2=S^2-|\sum l_j\lambda_j|^2$. Then $g=D_0$ and
$q=D_0/\sqrt{1-S}$. If $S=1$ the kernel argument forces at most
one positive mass, so the comparison is trivial.

\clearpage
In the first case give the largest mass the opposite sign to all
others. This maximizes $D_0$. In the second case the largest mass
exceeds $15S/32$. Using the same cut leaves a signed sum of modulus
less than $S/16$, proving the factor. Each side needs only the
normalized projection of the test vector onto that group, since
the orthogonal directions do not contribute to the test. The two
resulting vectors still have orthogonal supports on every pair.

It remains to exclude all other cases. Normalize the masses to sum
to one. Repeatedly merge the two smallest until three remain. The
maximum stays at most $1/2$. If the last minimum were below $1/16$,
both larger masses would exceed $7/16$. Neither can have arisen
by a merge: each merged mass is at most twice any other mass surviving
that step, and subsequent unions of the others only increase their
size. Thus two original masses already exceed $15/16$ together,
contrary to the remaining case.

Give these groups the three cube roots of unity. The squared modulus
of their weighted mean is $(3\sum a_i^2-1)/2$ for group masses $a_i$.
It is maximized at a permutation of $(8,7,1)/16$ by convexity on
$1/16\le a_i\le1/2$, $\sum a_i=1$. Hence $D_0^2\ge213 S^2/256$.
Theorem~\ref{thm:cubic} gives
\[
      \frac{S}{\sqrt{1-S}}\le
          \frac{16G(\eta_3)}{\sqrt{213}},
      \qquad S<0.1643 .
\]
Every rephasing then has gap below $0.1643$ and ratio at most
$1/(1-S)<1.197$. The remaining step is to make the comparisons real.

\lead{Real comparison.}
The cuts above use complex unit vectors $u,v$. Their relative sign can
be tested on linear combinations with real coefficients after adjusting
their individual phases so their overlaps with the test vector are
real. To obtain real tensors, use the local isometries
$J_i x=(x,\mathrm i x)/\sqrt2$ and $J=\bigotimes_i J_i$.
Replace each vector $w$ by $(Jw+\overline{Jw})/\sqrt2$.
The two summands use orthogonal spaces at every site, since
$J_i^*\overline{J_i}=0$. Pair supports of the two new vectors are
orthogonal both within and across the two copies. Test the direct
sum of the original local projector transported by $J_i$ and its
conjugate. This is a real projector of rank two. Norms and both
tested losses are unchanged.
\end{proof}

\lead{What this leaves open.}
Several phases can be assigned the same new phase without altering
the local support condition. The argument exploits this freedom
even when the original pair has no period three. It gives a necessary
concentration of tested mass, not a restriction on the number of
nonzero frequency components of the tensor. A high-rank product
test need not have the rank-one formula, and the residual factor in
the second case does not establish exact two-component optimality.

\clearpage
\sect{Strictness beyond two missing slots}{When the classical extremal laws cannot occur}
\label{sec:parity}
Consider $m=d-r\ge2$ with $d>2m$. Imagine that two scalar targets
nearly achieve the count bound. On each positive count almost all
the mass must belong to just one target, after rescaling by the larger
loss. This forces a pattern of even and odd counts. We show how a
third vector in the same orbit can make that pattern impossible.
The argument allows local dimensions to grow.

\subsection{A change of sign at one endpoint}
Write $\mathcal H_{d,m}$ for the minimizers of
\[
       \min_{h(0)=1,\ \deg h<m}\ \sum_{j=0}^d\binom dj |h(j)|.
       \tag{W}\label{eq:polyface}
\]
We use signs of $h$ on the \emph{positive} counts, excluding zero.
A run of length $2m+1$ consists of consecutive counts there on which
$h$ is weakly of one sign. An opposite value is required to be strict.

\begin{theorem}[Parity obstruction]\label{thm:parity}
If every $h\in\mathcal H_{d,m}$ has a run of length $2m+1$ and
an opposite value, then both scalar inequalities are strict:
\[
             A_{d,r}<\Delta_{d,r},\qquad C_{d,r}<H_{d,r}.
\]
More generally, no limiting extremizer of the relative bound can
have such a signed difference polynomial.
\end{theorem}
\begin{proof}
Suppose common local tests approach relative gap $\Delta=\Delta_{d,r}$.
Use the harder vector first. Divide all orbit vectors by $\sqrt{b_0}$
where $b_0$ is the original harder loss. Denote the resulting squared
masses by $p_t(j)$. Now $\sum_{j>0}p_0(j)=1$. The total positive-count
mass at every time is bounded by the common first moment, at most $d$.
Pass to limits for these finitely many entries at times $-2$ through
$3$. The mass at zero can diverge, but all its differences converge.

Equality of moments gives
\[
 p_1(j)-p_0(j)=\Delta(-1)^j\binom dj h(j)
\]
in the limit for a polynomial as in \eqref{eq:polyface}. Indeed these
signed laws span the moment nullspace by finite differences and
dimension. The minimum in \eqref{eq:polyface} is $2/\Delta$ by
normalizing the positive and negative parts as in
Theorem~\ref{thm:diameter}. Here the absolute sum of the differences
is at most $\Delta+1+(1-\Delta)=2$. Thus $h$ minimizes, and at each
positive count the two limiting masses have disjoint supports.
Approach to either classical constant would imply approach to the
relative one by Theorem~\ref{thm:localtest}.

\clearpage
\lead{One run determines the second step.}
Fix disjoint $m$-sets $D,E$. For a window $[a,a+2m]$ with $a\ge1$,
let $H$ prescribe exactly $a$ exterior failures. Average over placements,
or work in the orthogonal sum of the placements with uniform weights.
The squared mass of $i+j$ failures inside the window is the
corresponding count mass multiplied by
$\binom{d-2m}a\binom{2m}{i+j}/\binom d{a+i+j}$. All factors are
positive. Below equalities of vectors with a vanishing error are in
this averaged norm, along the sequence of tests.

Let $R_D,R_E$ be the local parity switches and put
$Z_D=W_D^*R_D H X_1$ and $Z_E=W_E^*R_E H X_1$.
The two sides commute, so
\[
  \langle Z_D,Z_E\rangle=\langle H X_2,R_D R_E H X_2\rangle .
\]
On a run the two laws occupy opposite parities. Thus
$R_D H X_1=sR_E H X_1+o(1)$ for some $s=\pm1$, giving
$Z_D=sR_E H X_0+o(1)$ and $Z_E=sR_D H X_0+o(1)$.
The parity expectation at time two equals that at zero in the limit.
The window masses are identical, so time two has the same definite
parity as time zero. The signed difference between these times
vanishes at the other parity, at least $m$ counts. Its polynomial
of degree less than $m$ is therefore zero everywhere.

\lead{A first opposite entry is impossible.}
Take the closest strict opposite entry on one side of the run. Form
a window ending there, or starting there if it is on the left.
All other entries have the original weak sign. The exception has
inside count $0$ or $2m$, hence even. Orient the two times so that
time one owns this exception. If needed use $X_{1-t}$ and $W_D^{-1}$
throughout, including in the preceding paragraph.
Time zero now has even parity on this window. Time one has odd parity
apart from the corner $V=C_D C_E H X_1$, where both $C$'s prescribe
all passes or both prescribe all failures. Its squared norm has a
strictly positive limit.

Write $Y_D=W_D^*V$, $Y_E=W_E^*V$ and let $\epsilon$ be the common
parity on either corner factor. Then
\[
 Z_D=-R_E H X_0+2\epsilon Y_D+o(1),\qquad
 Z_E=-R_D H X_0+2\epsilon Y_E+o(1).
\]
Since time two has even parity, $\|Z_D-Z_E\|=o(1)$. Thus
$Y_D=Y_E+o(1)$. But $Y_D$ lies in $C_E$ and $Y_E$ in $C_D$.
Hence $Y_D=C_D C_E Y_D+o(1)$, contradicting
$\langle H X_0,Y_D\rangle=\|V\|^2$ since time zero has no corner mass.
\end{proof}

\clearpage
\subsection{A linear range uniform in the number of missing slots}
\begin{theorem}[Strictness for long tensors]\label{thm:longtensor}
The conclusion of Theorem~\ref{thm:parity} holds if $d\ge15m+1$.
It also holds when
\[
 d>2m^2,\qquad 2(m-1)\binom{d-1}{\lfloor(d-1)/2\rfloor}<2^{d-1}.
\]
\end{theorem}
\begin{proof}
Put $n=d-1$ and let $\mu$ be the law of $1+\operatorname{Bin}(n,1/2)$.
For any minimizer $h$, the subgradient condition in directions $j q(j)$
gives numbers $s_j\in[-1,1]$, equal to $\operatorname{sign}h(j)$ off
its zeros, with
\[
               \sum_{j=1}^d \mu_j s_j q(j)=0
                   \quad(\deg q\le m-2).
\]
Indeed the possible slopes form a compact convex set. If it omitted
zero a separating direction would strictly decrease the objective.
If $h$ has only one weak sign $\sigma$ on positive counts, the
probability law $\nu_j=(1-\sigma s_j)\mu_j$ is supported on at most
$m-1$ zeros and satisfies $\nu\le2\mu$. The central-atom condition in
the second assertion rules this out. A polynomial of degree at most
$m-1$ partitions the positive grid into at most $m$ weak sign
intervals, assigning any intervening zeros to a neighbor. For
$d>2m^2$ some interval has length at least $2m+1$.

\lead{Locating a run when $n\ge15m$.}
There is no real root $x$ of $h$ in $[0,2m+1]$. Otherwise write
$h(j)=(j-x)q(j)$. The subgradient identity forces at least half the
$\mu$-weighted mass of $|q|$ into $j\le 2m+1$. On the Boolean cube
$q$ has degree at most $m-2$. Cauchy--Schwarz and the norm estimate
in Theorem~\ref{thm:deficit} bound the fraction there by
\[
  3^{m-2}\sqrt{\Pr\{\operatorname{Bin}(n,1/2)\le2m\}}
   \le 3^{m-2}\sqrt{16^m(5/8)^n}<\tfrac12.
\]
The middle bound uses the moment of $4^{-\operatorname{Bin}(n,1/2)}$.
Thus the first $2m+1$ positive counts form a positive run. It remains
to force a negative entry even when the central-atom test is too weak.

\clearpage
\lead{Too few nodes for the required moments.}
Let $k=\lfloor(m-2)/2\rfloor$. Take the orthonormal polynomials
$f_0,\ldots,f_n$ for $\mu$, ordered by degree. The putative law
$\nu$ integrates their squares correctly through degree $k$, since
$2k\le m-2$. We show for each $j$ that
\[
                \mu_j\sum_{i=0}^k f_i(j)^2<1/4 .
\]
Start from a word with $j-1$ ones and flip each bit independently
with probability $(1-\rho)/2$. The count transition $T_\rho$ is
reversible for $\mu$ in the shifted coordinate. It acts by $\rho^i$
on $f_i$: the conditional expectation of the $i$th elementary
symmetric function of the bits has leading multiplier $\rho^i$,
and self-adjointness removes all lower modes. Thus the displayed
left side is at most $\rho^{-k}T_\rho(j,j)$ by spectral expansion.
Use $\rho^2=k/(k+1)$, taking the prefactor as one for $k=0$.
It is at most $\sqrt{\exp(1)}<5/3$.

For the diagonal probability use Fourier inversion. Each bit has
characteristic function of modulus
$\sqrt{1-(1-\rho^2)\sin^2(t/2)}$. Since
$n(1-\rho^2)\ge30$, the return probability is at most
\[
 \frac2\pi\int_0^{\pi/2}e^{-15\sin^2 u}\,du
 \ \le\ \sum_{\ell=0}^{64}\frac{(-15/4)^\ell}{\ell!}
                      \binom{2\ell}{\ell}
 <\frac3{20}.
\]
The even Taylor truncation is an upper bound and the final comparison
is rational. This proves the claimed estimate. Summing the squares
with weights $\nu_j\le2\mu_j$ over at most $m-1$ nodes gives
$k+1<(m-1)/2$, whereas $k+1=\lfloor m/2\rfloor$. This contradiction
gives the opposite value and proves both assertions.
\end{proof}

The estimate controls a relative loss even for sequences on which
almost all the squared mass passes the test. The run argument uses
positive exterior counts throughout. This is why it remains valid
without any compactness assumption on the all-pass component.

\clearpage
\subsection{Short tensors and a finite test of the extremal face}
\begin{theorem}[Up to nine missing parties]\label{thm:nine}
For every $2\le m\le9$ and $d>2m$,
\[
                     A_{d,d-m}<\Delta_{d,d-m},
 \qquad               C_{d,d-m}<H_{d,d-m}.
\]
\end{theorem}
\begin{proof}
For $m=2$, Theorem~\ref{thm:longtensor} suffices for $d\ge9$
since $2\binom84<2^8$ and the central binomial probability is
nonincreasing. Corollary~\ref{cor:evenwindow} covers smaller degrees.
For $3\le m\le9$ the remaining ranges are in the table.
For $m\le7$ check the central-atom condition at $d=2m^2+1$ and use
monotonicity of the largest atom under further convolution.
The proof for each remaining degree uses the following exact
calculation. The data are in \texttt{window\_witnesses.json} and the
standard-library verifier is \texttt{verify\_windows.py}.

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$m$& Degrees checked & Vertices & By parity & By squares\\
\midrule
3 & 7--18 & 12 & 4 & 8\\
4 & 9--32 & 36 & 11 & 13\\
5 & 11--50 & 40 & 22 & 18\\
6 & 13--72 & 90 & 37 & 23\\
7 & 15--98 & 84 & 56 & 28\\
8 & 17--120 & 156 & 71 & 33\\
9 & 19--135 & 117 & 78 & 39\\
\bottomrule
\end{tabular}
\end{center}

\lead{Recover every minimizing polynomial.}
The set in \eqref{eq:polyface} at the optimum is a compact polytope.
At a vertex $m-1$ distinct positive grid values vanish. Otherwise a
nonzero variation vanishing at zero and at all those roots would keep
the objective affine in a two-sided neighborhood, hence constant there.
Each candidate therefore has the form $h_J(j)=\prod_{t\in J}(1-j/t)$.
For the supplied root set $J$ take the signs outside $J$ and solve
for $s_j$ on $J$ by the subgradient identity in
Theorem~\ref{thm:longtensor}. Lagrange interpolation supplies the
unique solution. Check $|s_j|\le1$. This proves optimality and forces
every other minimizer to vanish wherever $|s_j|<1$. Enumerate all
completions to $m-1$ roots, keeping exactly the candidates with
$s_j h(j)=|h(j)|$ everywhere on the positive grid. On the 279 parity
cases a common run and an opposite strict value work for all vertices,
hence for every mixture.

\clearpage
\lead{Separate the remaining faces.}
For each of the other 162 cases use the indicated positive exterior
count $a$ and orientation. Restrict each vertex to $[a,a+2m]$ and set
\[
    z_j=(-1)^{a+j+\mathrm{swap}}\binom{2m}j h(a+j),\qquad
    y_1(j)=(z_j)_+/M,\quad y_0(j)=(-z_j)_+/M,
 \qquad M=\sum_j(z_j)_+ .
\]
Here $M>0$ since the difference is nonzero and sums to zero. These
are the limiting conditional laws by disjointness and the placement
formula. All vertices agree weakly on signs. Normalizing a mixture
thus gives a mixture of the normalized pairs, with weights reweighted
by their masses. The optional swap reverses the orbit as before.

For $t=-2,\ldots,2$ use conditional probabilities $y_t$ and set
\[
  G_t(i,j)=\frac{\binom mi\binom mj}{\binom{2m}{i+j}}y_t(i+j).
\]
By Theorems~\ref{thm:orbit} and~\ref{thm:supportorbit}, with times
$-1,0,1$ the two matrices
\[
     [K_{u-v}+G_{u+v}]_{u,v=-1}^1,\qquad
     [K_{u-v}-G_{u+v}]_{u,v=-1}^1
\]
must be positive semidefinite. Indeed these are the sum and difference
compressions of the two sides. Here $K_0=\diag(G_0\one)$,
$K_{-u}=K_u^\top$, and every lag entry has modulus at most one.
The matrices are bounded after conditioning, so a subsequence
supplies the same constraints on the limit.

Use the two supplied lists of integer rows, in the order $+,-$.
Add their quadratic forms on the corresponding matrices. Substitute
$K_0$ and transpose the negative lags. Bound the lag contribution by
the sum of the absolute collected coefficients of $K_1,K_2$.
For each unknown $y_{-2},y_{-1},y_2$ take the largest coefficient,
since it is a probability law. Insert each vertex pair for $y_0,y_1$.
The resulting rational upper bound is strictly negative in every
case, contradicting positivity on the whole face. The 64 pairs of
row lists can be reused at different degrees. No floating-point
feasibility decision is required.
\end{proof}

The two strict inequalities exclude the classical values as suprema.
They do not determine the smaller scalar constants. For $m\ge10$
the run criterion and the long-tensor theorem still apply, while a
uniform resolution of the remaining short degrees is open here.

\clearpage
\sect{One exceptional pair}{Allowing two matches on one pair}
\label{sec:pair}
Consider two unit components $u,v$ at $(5,3)$ with orthogonal supports
on every pair. Write $Q_i$ for the projection onto $S_i(u)$. A match
at $i$ means membership in this space. Corollary~\ref{cor:privatebox}
allows $v$ at most one match. What if $v$ can match at both 4 and 5?
On that pair, orthogonality to $S_{45}(u)$ can leave most of
$S_4(u)\otimes S_5(u)$ available.

\begin{theorem}[One exceptional pair]\label{thm:onepair}
Suppose $Q_iQ_jv=0$ on nine of the ten pairs. Both maxima of
Theorem~\ref{thm:binaryopt} remain exact in this class for arbitrary
local dimensions and test ranks. In particular, it suffices for $u$
to factor as three single sites and one arbitrary pair. There is no
factorization requirement on $v$.
\end{theorem}
\begin{proof}
Relabel the exceptional pair as $4,5$. Decompose the first three
sites into common reducing blocks of the two projections $P_i,Q_i$
as in Corollary~\ref{cor:privatebox}. In each product of blocks the
components remain orthogonal, since the first has three matches and
the second at most one there. We can sum the gap with the block
masses and the two oriented ratio inequalities directly. Ignore
blocks with zero cross term. On a remaining block normalize both
components anew. The first is $u=e_1\otimes e_2\otimes e_3\otimes w$,
where $e_i$ spans the matching line. Each initial test is rank one.
A one-dimensional block with a matching line and an identity test
is allowed. The pair vector $w$ lies in the original $S_{45}(u)$.
If the original $u$ factors as stated, every other pair support is
the full product of its two one-site supports, proving sufficiency.

Put $x_i=\|P_i e_i\|^2$ for $i\le3$. Write $X,A,B$ for the
probabilities of three, zero and one successes under the independent
probabilities $x_i$. On the last pair put $P'=P_4\otimes P_5$,
$h=P'w$, $s=\|h\|^2$ and, on the range of $P'$, put
\[
 R=P'((I-Q_4)\otimes(I-Q_5))P'.
\]
With zero initial matches $v$ must be perpendicular to $w$ on the
pair. With one it must miss both sites. Thus the allowed subspace
is contained in the orthogonal sum of these two pattern spaces.
Compress its enlarged projection to the test range, identifying the
three initial tested lines with scalars. The result is
\[
 M=A(I-hh^*)+BR,\qquad 0\le R\le I-hh^* .
\]

\clearpage
\lead{Optimizing the second component.}
Write $c=|\langle u,Pv\rangle|$ and
$\rho=c/\sqrt{(1-Xs)(1-\|Pv\|^2)}$ for positive losses.
If $L$ sends the enlarged space to the test range by projection,
then $LL^*=M$. Cauchy--Schwarz in the ordinary norm and then in the
norm induced by $I-L^*L$ gives
\[
 c^2\le X h^*Mh,\qquad
 \rho^2\le\frac{X}{1-Xs}\left(h^*(I-M)^{-1}h-s\right).
\]
Indeed $L(I-L^*L)^{-1}L^*=(I-M)^{-1}-I$. We work first with interior
probabilities, so $A+B<1$. Endpoints follow by continuity of the
original, cross-multiplied inequalities, adjoining an unused
direction if necessary. As in Theorem~\ref{thm:binaryopt}, it suffices
to bound $2c$ and $(1+\rho)/(1-\rho)$.

At fixed $X$, equalizing the three $x_i$ increases both $A$ and $A+B$
weakly by the same two-variable argument as in
Theorem~\ref{thm:binaryopt}. Since $M=A(I-hh^*-R)+(A+B)R$, both
upper bounds increase weakly. Hence take
$X=x^3$, $A=(1-x)^3$, $B=3x(1-x)^2$.

\lead{What the last pair can contribute.}
On $S_i(u)$ diagonalize $Q_iP_iQ_i$ for $i=4,5$, with eigenvalues
$a,b$ respectively. Distinct basis directions have orthogonal tested
images. The nonzero normalized images diagonalize $P_i(I-Q_i)P_i$
on their span with eigenvalues $1-a,1-b$. Give each pair of basis
indices the squared coefficient of $w$ as probability. Then
$z=ab$ has mean $s$ and the corresponding eigenvalue of $R$ is
$r=(1-a)(1-b)\le(1-\sqrt z)^2$. Terms with $z=0$ carry zero tested
weight. Consequently
\[
 h^*Rh=\E[zr],\qquad
 h^*(I-M)^{-1}h=\frac{F}{1-A+AF},\quad
 F=\E\frac{z}{1-kr},\quad k=\frac B{1-A}.
\]
The second formula follows by inverting $(1-A)I-BR+Ahh^*$ along
$h$. Keeping the denominator is essential for the ratio.

\clearpage
\lead{A scalar envelope.}
For $0\le k<1$ define
\[
 f_k(z)=\frac{z(1-\sqrt z)^2}{1-k(1-\sqrt z)^2},\quad
 y=\frac{2k-1+\sqrt{5-4k}}{2(1+k)},\qquad
 M_k=\frac{y(1-y)}{(1+y)^2}.
\]
Then $1/2\le y\le(\sqrt5-1)/2$ and
\[
 \E f_k(z)\le
 \begin{cases} f_k(s)& s\le y^2,\\ M_k(1-s)& s\ge y^2.\end{cases}
\]
Indeed $f_k(t^2)/(1-t^2)$ has derivative of sign
$1-t-t^2-k(1-t)^2$, with unique interior zero $y$ and maximum $M_k$.
The second derivative $f_k''(t^2)$ has sign $4t-3+3k(1-t)^2$.
This convex quadratic is nonpositive at $0$ and at $y$, where it
equals $y-3y^2$. Thus the curve followed by the tangent to $(1,0)$
is a concave majorant. Apply Jensen's inequality.

For the gap use $h^*Rh\le\E f_0(z)$ and take $k=0$ in the envelope.
For the ratio use $F\le s+k\E f_k(z)$ with $k=B/(1-A)$. On the
curved part of each envelope both calculations reduce to the
corresponding product bound. Explicitly put
\[
 U=Xs,\qquad V=A(1-s)+B(1-\sqrt s)^2 .
\]
Then $c^2\le UV$ for the gap and
$\rho^2\le UV/((1-U)(1-V))$ for the ratio, each on its own curved
part. These are the probabilities of five and at most one successes
with probabilities $x,x,x,\sqrt s,\sqrt s$. Equalizing all five at
fixed $U$ gives the required binary bounds.

On the straight parts we obtain, respectively, with $m=kM_k$,
\[
 4c^2\le 4X(1-s)(As+BM_0),\qquad
 \rho^2\le\frac{X(1-s)[As+m(1-As)]}
 {(1-Xs)[1-A(1-m)(1-s)]}.
\]
The following finite check bounds each expression strictly below
the square of its binary optimum in the corresponding coordinate.

\clearpage
\lead{Certificate for the two straight parts.}
Use targets $2715/10^5$ and $809/10^5$, respectively. Substitution
of $x=588/1000$ and $578/1000$ into the five equal probabilities
exceeds the respective targets for $4UV$ and $UV/((1-U)(1-V))$.
Here are reproducible instructions for the rational check in
\texttt{verify\_pair.py}.

Divide $[0,1]$ into $16384$ equal intervals $[a,b]$. Use
$X=b^3$, $A=(1-a)^3$, $B=3b(1-a)^2$ as upper bounds.
For the gap take $k=0$. For the ratio bound $k$ above by
$3(1-a)^2/(3-3a+a^2)$, since the corresponding function decreases.
The ratio expression increases weakly in $X,A,m$ separately.
The root $y$ decreases with $k$, and $M_k$ increases by its
maximization formula. Use the continuous limits at $k=1$.
Round the square root in $y$ down to a multiple of $10^{-9}$
by integer square root. This lowers $y$ and raises the bound for
$M_k$ since $y(1-y)/(1+y)^2$ decreases for $y>1/3$.

With these replacements form $p(s)$ as target times denominator
minus numerator, taking denominator one for the gap. For every
interval the three rational numbers
\[
 p(l),\qquad 2p((l+1)/2)-(p(l)+p(1))/2,\qquad p(1),
 \qquad l=y^2
\]
are nonnegative. These are the Bernstein coefficients of a quadratic
on $[l,1]$. This proves both inequalities, including by limits where
a substituted denominator vanishes. The product examples attain
both maxima separately.
\end{proof}

\lead{Why the extra pair matters.}
Take $u=|000\rangle\otimes(|00\rangle+|11\rangle)/\sqrt2$ and
$v=|111\rangle\otimes(|00\rangle-|11\rangle)/\sqrt2$. Both components
are entangled. They satisfy the theorem, yet $Q_4Q_5v=v$.
The proof uses the distribution of the last two local test angles
rather than forcing the second component to miss either site.

\clearpage
\begin{cor}[Two entangled pairs]\label{cor:twopair}
For the absolute gap the binary maximum remains exact if one
component is a product of blocks of size at most two. The other
can be arbitrary subject to pair orthogonality. All test ranks
are allowed.
\end{cor}
\begin{proof}
Write $u$ as a single site of pass probability $x$ and two pairs
of pass probabilities $s,t$. For each pair let $D$ project onto
the space missing both local supports. Let $E$ project onto the
orthogonal complement of the pair vector. Then $D\le E$.
The other component must lie in both $E$ spaces. Between different
blocks all pair supports of $u$ are full products. Hence either
the single site matches and both pairs lie in their $D$ spaces,
or it misses and at least one pair lies in its $D$ space.
Project $Pu$ onto this allowed space. By inclusion and exclusion,
\[
 c^2\le x(1-x)\{p\,t(1-t)+q\,s(1-s)\}+x(2x-1)pq ,
\]
where $p,q$ are the squared norms after applying $D$ to the tested
pair vectors. For instance the squared norm for $E$ on the first
pair is $s(1-s)$. The expression increases weakly in each of $p,q$
on $[0,s(1-s)]\times[0,t(1-t)]$, even for $2x<1$.

Use the envelope for $k=0$, writing $a=y^2$, $M=M_0$. If $t\le a$,
replace $q$ by $t(1-\sqrt t)^2$. The resulting expression equals
$X\{As(1-s)+Bp\}$ for the initial probabilities
$x,\sqrt t,\sqrt t$. The previous proof bounds it, and exchanging
the pairs covers $s\le a$. If both are at least $a$, substitute
$p=M(1-s)$, $q=M(1-t)$ and put $h=s+t$. Maximizing the resulting
quadratic in $x$ gives
\[
 4c^2\le M(1-h/2)^2\frac{(h-M)^2}{h-2M}.
\]
Here $h\ge2a>2/3$ and $h>3M$. The logarithmic derivative on
$[2a,2)$ is less than $-2/(2-h)+1/h<0$. At $h=2a$ the bound is
exactly the maximized expression at $s=t=a$, already covered.
\end{proof}

The block hypothesis is the pure-state notion of two-producibility
used in entanglement depth studies \cite{hyllus}. The ratio proof
above inverts one pair operator. Two such operators can interact
with the two rank-one subtractions, so the last argument gives
only a gap estimate.

\clearpage
\subsection{When several phases reduce to two}
For the compression $H$ of Theorem~\ref{thm:cubic}, join $i,j$
when $i\ne j$ and $H_{ij}\ne0$. These edges record interference
after the product test. Delete zero-loss coordinates as before.

\begin{prop}[Bipartite interference]\label{prop:cut}
If the graph is bipartite, the same sign change between its two
parts maximizes both $g$ and $q$ over all diagonal unitaries.
For each objective two components suffice, one linear combination
from each part. If the spans of the parts meet the nine-pair
condition below, the two binary bounds hold for every rephasing.
\end{prop}
\begin{proof}
Order the parts so that
$H=\left(\begin{smallmatrix}A&B\\ B^*&C\end{smallmatrix}\right)$
with $A,C$ diagonal. For any rephasing the off-diagonal block
changes by at most $2\|B\|_{\op}$ in operator norm. A sign change
attains this and leaves the diagonal unchanged. For the ratio,
rescale by $A^{-1/2},C^{-1/2}$, which commute with every phase.
Put $r=\|A^{-1/2}BC^{-1/2}\|_{\op}<1$. All rescaled losses on unit
vectors lie in $[1-r,1+r]$. A pair of leading singular vectors
with equal norms realizes both endpoints by a sign change.
Isolated vertices are immaterial.

Group the coefficients of the optimizing vector by the two parts
and normalize the resulting tensors separately. Pair supports of
these combinations are still orthogonal. For the stated sufficient
condition let $Q_i$ project onto the sum of all first-part one-site
supports at $i$. Require $Q_iQ_j$ to annihilate the second part on
nine fixed pairs. Theorem~\ref{thm:onepair} applies to the grouped
vectors. For the gap it also suffices that a single central vertex
of a star represents a product of blocks of size at most two,
by Corollary~\ref{cor:twopair}. Disconnected blocks can be treated
individually by taking the maximum.
\end{proof}

\lead{Why the graph matters.}
Take three components $e_j^{\otimes5}$ and at each site test onto
the normalized sum of the three basis vectors. Then $I-H$ has all
entries $3^{-5}$. The three cube roots attain $g=3^{-4}$, whereas
the best sign change gives only $2\sqrt2\,3^{-5}$. Adding tested
orthogonal private directions in direct sum at every site and
mixing each component with its own private product vector in equal
proportion preserves this strict comparison, halving all losses
and making the compressed pass matrix full rank. The values are
far below the binary maxima.

\clearpage
\subsection{The first cycle}
A three-vertex graph is small enough to keep the phase around its
cycle. The next test for a given compression uses no rank condition.
It treats the relative and absolute objectives separately.

\begin{prop}[Three frequencies]\label{prop:triangle}
Let $H>0$ have order three. Write $h=H_{12}H_{23}H_{31}$,
$s_{ij}=|D_{ii}-D_{jj}|$ and $p=s_{12}s_{23}s_{31}$. Then $g,q$
are the largest nonnegative roots in their respective equations
\begin{align*}
 g^3&=g\sum_{i<j}|H_{ij}|^2 s_{ij}^2+2|\Im h|p,\\
 q^3\det H&=q\sum_{i<j}(H_{kk}|H_{ij}|^2-\Re h)s_{ij}^2
       +\sqrt{q^2+4}\,|\Im h|p ,
\end{align*}
where $k$ is the remaining index in each summand. At $(5,3)$ if
$h$ is real and either objective exceeds its binary maximum, a sign
change achieves at least $\sqrt{9951}/100$ of that objective in
the corresponding coordinate $g$ or $q$.
\end{prop}
\begin{proof}
The traceless difference $H-D^*HD$ has off-diagonal entries
$H_{ij}(1-z_{ij})$, with $z_{ij}=\overline{D_{ii}}D_{jj}$.
The three cyclic factors $1-z_{ij}$ multiply to a purely imaginary
number of modulus $p$. Expanding the characteristic polynomial
and taking the worse sign gives the first equation.

For the ratio use $aH-a^{-1}D^*HD$ with $a\ge1$, $q=a-a^{-1}$.
This pencil increases strictly with $a$. The last zero of its
determinant or that for the reverse comparison gives the required
threshold. Its edge factors have squared moduli $q^2+s_{ij}^2$,
and their cyclic product is
\[
 q^3+\tfrac q2\sum_{i<j}s_{ij}^2
       -\mathrm i(a+a^{-1})\Im(z_{12}+z_{23}+z_{31}).
\]
Twice the absolute imaginary part of the cyclic sum is $p$.
The two orientations interchange its sign. Expanding the smaller
determinant gives the second equation, since at the last zero the
other determinant is nonnegative.

\clearpage
\lead{Real cycle product.}
When $h$ is real the squared score in either coordinate is
$\sum w_{ij}s_{ij}^2$, with weights read from its equation
(divide by $\det H$ for $q$). Every incident sum is nonnegative by
testing a sign change at that vertex. If an edge has nonpositive
weight, the other two weights are nonnegative and the opposite
vertex cut is optimal. Otherwise factor $w_{ij}=b_i b_j$ by taking
$b_i=\sqrt{w_{ij}w_{ik}/w_{jk}}$. With $S=\sum b_i$, $a_i=b_i/S$,
the score is
\[
 S\sqrt{1-|\textstyle\sum a_i D_{ii}|^2}.
\]
If a mass is at least half, its cut is optimal. If the smallest
mass is below $7/100$ and all are below half, the largest exceeds
$93/200$. Its cut gives at least $S\sqrt{9951}/100$.

In the remaining case the three cube roots give a score at least
$S\sqrt{8403}/100$. Indeed the sum of squared masses is maximized
at a permutation of $(50,43,7)/100$. Theorem~\ref{thm:cubic}
therefore gives
\[
 S\le\frac{100}{\sqrt{8403}}
 \begin{cases}
  0.151 &\text{for }g,\\
  0.151/\sqrt{0.849}&\text{for }q .
 \end{cases}
\]
These bounds are below $0.16473$ and $0.17878$, respectively.
The binary examples exceed both thresholds. As in the preceding
proposition each cut gives two components.
\end{proof}

\lead{Scope.}
For complex components one can double the local spaces as in
Corollary~\ref{cor:concentration}, transporting the entire local
test and its conjugate. This preserves the two losses for a given
comparison. A real cycle product is automatic for a real compression,
but the frequency basis of a real pair may be complex.
The triangle estimate controls a fraction of a putative improvement,
not the improvement itself. The example on page~\pageref{prop:cut}
rules out a lossless replacement by signs for every compression.
Neither the general two-component problem nor general spectra are
settled by these reductions.

\clearpage
\begin{cor}[One factor off the diagonal]\label{cor:onefactor}
For any number of components, suppose
$H=\diag(a_i)+\epsilon vv^*>0$, $\epsilon\in\{-1,1\}$.
No rank condition is imposed on the test or on $I-H$.
If $g$ or $q$ exceeds its binary threshold, a cut achieves at least
$\sqrt{9951}/100$ of that score. Unless a cut is already optimal,
two masses together exceed $93\%$ of the total, using $|v_i|^2$
for $g$ and $|v_i|^2/a_i$ for $q$ in the positive diagonal case.
\end{cor}
\begin{proof}
For $g^2$ the difference has rank at most two and trace zero, so
half its squared Frobenius norm gives
$\sum_{i<j}|v_iv_j|^2 s_{ij}^2$. For $q^2$ the generalized
eigenvalues are all one apart from at most two, whose product is
one. Therefore, for $n$ components,
\[
 q^2=\tr(H^{-1}D^*HD)-n
 =\sum_{i<j}\frac{|v_iv_j|^2\prod_{k\ne i,j}a_k}{\det H}
                  s_{ij}^2 .
\]
Indeed the off-diagonal inverse entry $(j,i)$ is
$-\epsilon v_j\bar v_i\prod_{k\ne i,j}a_k/\det H$ by rank-one
inversion and continuity. If some $a_i\le0$, positivity forces the
plus sign and all other $a_j>0$ by restriction to $v^\perp$.
Only edges at $i$ can have positive ratio weight, so cutting there
is optimal for $q$.

Otherwise the weights for each score factor, up to a positive
constant, as products of the stated masses. Normalize the masses
to sum to one and ignore zero masses. A mass at least half gives an
optimal cut. Otherwise merge the two smallest until three remain,
keeping every mass at most half. If the last minimum is below
$0.07$, the other two exceed $0.43$ each and must be original:
a merged mass is at most twice any other group surviving that step,
including an ancestor of the final minimum. Now use the largest
mass cut. In all other cases the cubic comparison on
page~\pageref{prop:triangle} and the following page applies to
the three groups.
\end{proof}
The diagonal freedom is familiar from factor analysis \cite{tetrads}.
It includes the full-rank example on page~\pageref{prop:cut}.
It does not follow from orthogonality on every pair.

\lead{A test outside this class.}
Use $e_i^{\otimes5}$ again. At the first two sites project onto the plane perpendicular to
$(1,1,1)/\sqrt3$. At the third site compress a projector to
\[
 K=\tfrac12 I+\tfrac14(e_1e_2^*+e_2e_1^*+e_2e_3^*+e_3e_2^*).
\]
This is possible since $0<K<I$: stack $\sqrt K$ over $\sqrt{I-K}$
and project onto the columns of this isometry in a doubled space.
Test the normalized sum at the remaining sites. Entrywise
multiplication gives nonzero edges $12,23$ and zero edge $13$,
which no single off-diagonal factor can produce.

\clearpage
\markboth{Choosing a measurement budget}{Choosing a measurement budget}
\section*{Buying measurements from partial information}
Suppose the buyer sees all the matrices $R_1,\ldots,R_r$ and
chooses a rank $k$. After the purchase, allow an expert who knows
the target to fit the best possible rank-$k$ predictor. The buyer
pays its squared loss plus $3k/(10n)$. Regret is the excess over
the best purchase for the actual target.

\lead{An exact two-target game.}
At every $r\ge1$, take $d=17(r+1)r^2$ and $n\ge25d$. There are
two scalar targets of degree $d$ in dimension $n+1$ with identical
observed matrices for which the minimax regrets are
\[
 \boxed{\quad
 \text{randomized}\ =\frac1{10},\qquad
 \text{deterministic}\ =\frac{\lceil n/2\rceil}{5n}.\quad}
\]
The buyer may know the entire pair and the price. Only the
identity of the target is hidden.

\lead{Constructing the two targets.}
Take the two normalized laws from Proposition~\ref{prop:uniformsep}
after spacing the nodes by $r+1$, before its final mixture. Write
$u\ge4/5$ for the first mass at zero. The second mass there is zero.
Multiply both laws by $a=2/(5u)\le1/2$ and add the same measure
\[
                  \tfrac12\delta_0+(\tfrac12-a)\delta_{r+1}.
\]
The laws still match through order $r$ and now have zero masses
$9/10$ and $1/2$. The node spacing is unchanged. With uniform
tail weights, Lemma~\ref{lem:countlift} gives equality of the full
matrices, and $v\le d/n\le1/25$ gives $v+2\sqrt v<1/2$.
By Theorem~\ref{thm:tilt}, at rank $1+j$, $0\le j\le n$, the two
losses are $(1-j/n)/10$ and $(1-j/n)/2$.

Rank zero costs one and is dominated by rank one on both targets.
After adding the price, the two optima occur at $j=0$ and $j=n$.
The regrets are $j/(5n)$ and $(n-j)/(5n)$. Their sum is $1/5$
on every decision, and the observed matrices force the same
decision law on both targets. Equalize the expected regrets with
mean $n/2$, or take a nearest integer for a deterministic decision.
\hfill$\square$

The separation survives optimal fitting after the purchase. It is
the information available at the time of the budget decision that
limits performance. This calculation concerns the displayed pair
and does not give a universal worst-case upper bound.

\clearpage
\markboth{References}{References}
\begingroup\small
\newcommand{\arx}[2]{\href{https://arxiv.org/abs/#1}{#2}. \texttt{arXiv:#1}.}

\endgroup

\end{document}